\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Integral Tate classes, cyclotomic descent and the obstruction on powers of a supersingular fourfold}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Mixed cyclotomic Tate classes]{Integral Tate classes, cyclotomic descent and the obstruction on powers of a supersingular fourfold}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
For supersingular abelian varieties of dimension at most four over finite fields, we obtain integral Tate surjectivity over every finite extension at all invertible odd primes. The exceptional lattice at three requires an Albanese surface of self-intersection eight, constructed using an order-nine symmetry and descended without dividing by three. More generally, for a fixed square field and normalized Frobenius order dividing $\ell^2$ with $\ell$ odd and invertible, a bounded collection of cycle maps on one abelian variety tests all powers and gluings. For the exceptional fourfold, assuming a one-cycle input, surjectivity on all powers at three reduces to a single residue on the cube. Failure would force the total cokernel dimension on the $n$th power to grow at least as fast as a positive multiple of $16^n$. We prove that even the full integral Hodge lattice of the equivariant complex model misses both residual directions in six tensor positions. With the same one-cycle input, all transported integral Hodge classes through five copies are algebraic over the finite field at three.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
An integral splitting of normalized Frobenius into cyclotomic summands can fail even when every rational summand has multiplicity one. We keep the full lattice and replace long tensors by compositions through abelian varieties. We also compute which classes survive a restricted collection of descent operations. In dimension four we follow the extension parameter explicitly.

Let $k$ be a finite field of characteristic $p$, and let $\ell\ne p$ be odd. For an abelian variety $X/k$, write $\mathrm{CH}^c(X)$ for
cycles of codimension $c$ modulo rational equivalence. We use
geometric \'etale cohomology with the indicated Tate twists.
Write $T_c(X)$ for the assertion of surjectivity of
\[
 \mathrm{CH}^c(X)\otimes\mathbb Z_\ell\longrightarrow
 H^{2c}(X_{\bar k},\mathbb Z_\ell(c))^{\mathrm{Gal}(\bar k/k)}.
\]
We use the integral homomorphism theorem of Tate \cite{fer21:tate}. The field of definition is part of the question. Over an
extension $L/k$ the notation $T_c(X_L)$ uses the cycles over
$L$ and the invariants under $\operatorname{Gal}(\bar k/L)$.
A class is called algebraic at $\ell$ when it lies in the
image with $\mathbb Z_\ell$ coefficients. On a product a
pure class here means a class supported in just the indicated
K\"unneth multidegree. By a cubic transfer we mean the sum of
the three Galois translates of a class fixed over the cubic
extension, equivalently the cohomological pushforward along
the corresponding finite projection.

\subsection{Main results}
Write $q=|k|$ and suppose for the next statement that $q$ is a square. Put $U=F/\sqrt q$ on first geometric cohomology, with $F$ geometric Frobenius. We first consider every abelian variety over this fixed field with $U^{\ell^2}=1$. Integral indecomposables are allowed to mix different rational orders.

\begin{introtheorem}[A universal test for order dividing $\ell^2$]\label{bridge27:main}
For each such $k,\ell$ there is one abelian variety $B/k$ with $U^{\ell^2}=1$ such that the following are equivalent.
\begin{enumerate}
\item For every abelian variety with $U^{\ell^2}=1$, every power and every finite extension, $T_c$ holds for every $c$.
\item Over $k$ the one-cycle map on $B^2$ is surjective and $T_c(B^4)$ holds for
\[
             c\in\{2,(\ell+1)/2\}.
\]
\end{enumerate}
In particular at three only codimension two on $B^4$ and one-cycles on $B^2$ remain.
\prooflink{bridge27:sec}
\end{introtheorem}

Theorem~\ref{bridge27:any} gives a related reduction at every
height. At three its first two tests suffice through codimension
four when imposed throughout the family. The auxiliary list can
be made finite in bounded dimension and degree by
Corollary~\ref{bridge27:bounded}.

A separate result in small dimension requires neither of these tests. Here we no longer require $q$ to be a square.

\begin{introtheorem}[Odd primes in dimension at most four]\label{glueintro}
For every supersingular abelian variety $A/k$ of dimension at most four,
\[
               T_c(A_L)\quad\text{holds for all }c,\quad [L:k]<\infty
\]
at every odd prime different from $p$. The assertion applies to the variety itself. For the exceptional integral type in dimension four there is an integral surface over $k$ of self-intersection prime to three.
\prooflink{main28sec}
\end{introtheorem}

Theorem~\ref{glued27transport} shows why a direct transport
from products of the other small types cannot finish this
argument. Even granting all their invariant classes, the image
misses the direction of nonzero self-intersection.
Theorem~\ref{glued27main} isolates this direction. We obtain it
from an order-nine action on a surface over $\mathbb Q$.
The integral square of the complex cycle is computed in
\cite[Theorem A]{Alb30}. We recall its exact use below. The final
specialization uses the Albanese cycle, including at $p=2$.
For powers of this fourfold the two initial tests in
Theorem~\ref{fusion28powers} concern a single pairing and
a single codimension-three class.

For split lattices there is a different reduction, organized
by the distances between cyclotomic indices. For an integer
$m>0$, $\zeta_m$ denotes a primitive $m$th root of unity. A
permutation orbit of length $m$ means a free module on $m$
basis elements cyclically permuted by normalized Frobenius.
In this reduction the input from \cite{series2} is confined
to its conjugate products, unequal-orbit construction and
prime-order calculation in Sections~4--7. The later application
there to factorizations through Jacobians is not an input.

\begin{introtheorem}[Cyclotomic summands of arbitrary order]\label{cyc24:main}
Let $A/k$ be supersingular over a finite field of characteristic
$p$, and let $\ell\ne p$ be an odd prime. Suppose that over
a finite extension $K/k$ of degree prime to $\ell$, with $|K|$
a square, the integral first cohomology over $R=\Z_\ell$ is
a direct sum for $U=F_K/\sqrt{|K|}$ of the following lattices:
\begin{enumerate}
\item permutation orbits of length $\ell^a$ for $a\ge0$,
\item $D_j=R[\zeta_{\ell^j}]$ for $j\ge1$, with $U$ acting by
multiplication by the indicated primitive root.
\end{enumerate}
Let $\delta$ be the least distance between distinct indices
$j$ occurring in the second list. Put $\delta=\infty$ if
there are fewer than two such indices. On every power $A^n$ over
every finite extension of $k$, the integral cycle map of
Theorem~E~\cite{series2} is surjective in the range
\[
             \min\{2c,\,2\dim(A^n)-2c\}<1+\ell^\delta ,
\]
with no restriction on $c$ if $\delta=\infty$. This always
includes one-cycles. In particular it is surjective in all
codimensions if the orders of all normalized eigenvalues have
the same $\ell$-part.
\prooflink{cyc24:sec}
\end{introtheorem}

The mixed tests in Proposition~\ref{cyc24:mixed} can be
performed over one field. The key point is that a generator
survives restriction to a smaller cyclic group, although
restriction need not preserve the subspace of transfers.

We recall the construction of the test class to specify the
choices in the statement. For $n=\ell^r$ and $h=\ell^a$ with
$r>a\ge1$, let $s$ generate the cyclic group of order $n$
and let $u$ be its image in the quotient of order $h$.
Write $I_n,I_h$ for the kernels of augmentation on the two
group rings over $R$. In a summand $D_j$ take the exterior
component with one entry from each of the $\ell^{j-1}$
translates of $R[\zeta_\ell]$ in the power basis. Choose a
split equivariant inclusion $\iota_j$ of $I_{\ell^j}$ into
that component, as justified in Proposition~\ref{cyc24:constant}.
Then $\gamma_{r,a}$ is the image under
$\iota_r\otimes\iota_a$ of
$\sum_{i=0}^{n-1}s^i\otimes u^i(u-1)$, inserted by exterior
product into distinct summands, with the twist by half the
total degree. The sum lies in $I_n\otimes I_h$ since the
augmentation in each slot gives zero. Simultaneous translation
permutes its terms.

\begin{introtheorem}[Composition and restriction of mixed Tate classes]\label{mix25:main}
Under the hypotheses of Theorem~\ref{cyc24:main}, let
$j_1<\cdots<j_d$ be the distinct cyclotomic indices on $A$.
Surjectivity in all codimensions on all powers over all finite
extensions is equivalent to algebraicity on $A_K$ of the
$\max(d-1,0)$ classes
\[
                \gamma_{j_{i+1},j_i},\qquad 1\le i<d,
\]
for one choice of summands and splittings as in
Proposition~\ref{cyc24:mixed}. Uniformly over a fixed square field $K$, the family
with indices at most $N\ge2$ and arbitrary permutation
orbits requires at most $N-1$ tests on one variety.
The test degrees are $\ell^{j-1}+\ell^{j-2}$ for
$2\le j\le N$.
In addition, if the orders of the normalized eigenvalues
over $K$ lie in $\{1,\ell^j\}$ for a single $j\ge1$,
surjectivity for $2c<\ell$ holds on all powers over all
finite extensions without any integral splitting hypothesis.
\prooflink{mix25:sec}
\end{introtheorem}

At the lowest pair of distinct heights the needed invariant can be realized on a surface.

\begin{introtheorem}[The first mixed class at three]\label{mix26:main}
Let $p\equiv2\pmod3$ and $\ell=3$. In the setting of
Theorem~\ref{cyc24:main} the class $\gamma_{2,1}$ is
algebraic over the field of the decomposition whenever both
indices occur. On all powers over every finite extension
the integral cycle map to geometric invariants is surjective
in all codimensions if the only cyclotomic indices belong
to $\{1,2\}$. With arbitrary cyclotomic indices this holds
at least for
\[
               \min\{2c,\,2\dim(A^n)-2c\}<10 .
\]
In particular the last assertion includes codimension two
and codimension four. Permutation summands of arbitrary
$3$-power lengths are allowed throughout.
\prooflink{mix26:sec}
\end{introtheorem}

We now specialize to $\ell=3$ and $p\ne3$. For a supersingular
fourfold $A$ choose a normalizing extension $K/k$ of degree
prime to three with $|K|=p^{2h}$, $h$ even, and
$s=F_K/p^h$ of $3$-power order. Section~\ref{glued27sec}
justifies this choice. Type $E$ means that the first
cohomology lattice over $\mathbb Z_3$ has basis
$e,se,\ldots,s^5e,u,su$ with
\[
 (s^6+s^3+1)e=0,\qquad (s^2+s+1)u=(s-1)e.
\]
Here $E$ denotes the full lattice, including the indicated
extension between the two cyclotomic pieces. In a tensor
power a position is a copy of this first cohomology module.
In the following results \textup{(P1)} requires an algebraic
one-cycle inducing the perfect symmetric invariant pairing
on two copies of the first cohomology lattice, as specified in
Theorem~\ref{fusion28powers}. Its
precise dependence on the geometric part of Chen's argument
and the divisor theorem of OpenAI is in
Corollary~\ref{p1input29}. A separate result on simultaneous
Jacobians appears in Theorem~\ref{p1singleall29}. Section~\ref{p1app29} details
the geometric step for odd primes in the torsion-free case.
Independently of this input, Proposition~\ref{p2other29}
settles every power of type $E$ at all other invertible
primes, including two.

The remaining condition \textup{(P2)} asks for algebraicity
of a pure class on six copies. To specify it choose a perfect
invariant symmetric form $P$ on $E$, its inverse tensor $C_P$
and a split equivariant inclusion $i:E\to E\otimes E$.
Existence is proved in Theorem~\ref{aux28:universal} and
Lemma~\ref{fusion28table}. Put $t=(i\otimes1)C_P$.
The class in \textup{(P2)} is $t\otimes t$ in degree six,
with twist three. No assertion of algebraicity is made for
the odd tensor $t$. The cube test below encodes this condition
on three copies by an intersection functional defined in
Section~\ref{scalar29}.

\begin{introtheorem}[One test on three copies]\label{cubeintro29}
Suppose \textup{(P1)} holds. At three all cycle maps on
the square are surjective. On the cube only the middle
codimension six can remain, and there only multidegree
$(4,4,4)$. Surjectivity in that degree over $K$ is equivalent
to surjectivity on every power over every finite extension.
It suffices to find one six-dimensional subvariety of the cube
with nonzero residue in Theorem~\ref{p2cube29}. Before assuming
\textup{(P1)}, products of divisors in six distinct degree-one
positions span exactly twenty of the twenty-two dimensions
modulo cubic transfers.
\prooflink{scalar29}
\end{introtheorem}

The residue on the cube has consequences for the full ring.
A pair below consists of two positions in the relative exterior
description, of degrees one or three.

\begin{introtheorem}[Generators and transport]\label{powersintro30}
Over the normalized square field $K$ in type $E$, let
$\mathcal Q_n$ be the positive even invariant algebra of $n$
copies over $\mathbb Z_3$, modulo cubic transfers and products
of positive even invariants. Its dimension over $\mathbb F_3$ is
\[
                     4n^2+2\binom{2n}{6}.
\]
The first term counts pairs. The second survives multiplicative
norms from proper extensions. For any abelian variety $B/K$,
a homomorphism $j:A_K^3\to B$ over $K$ pulls back some invariant
class of codimension six with nonzero cube residue if
and only if $rj=[m]$ for a homomorphism $r:B\to A_K^3$ and
an integer $m$ prime to three.
\prooflink{p2all30}
\end{introtheorem}

We next determine how a failure on the cube would
propagate. This requires distinguishing the span of actual
cycles from the algebra generated by arbitrary invariant
classes. For $n\ge1$ let $d_n$ be the sum over all
codimensions of the dimensions of the cokernels on $A_K^n$
at three. These are dimensions over $\mathbb F_3$ since
cubic transfers are algebraic.

\begin{introtheorem}[Growth or surjectivity]\label{gapintro31}
Suppose \textup{(P1)} holds for the normalized fourfold of
type $E$. There are coefficients $\gamma_j\in\{0,1,2\}$,
independent of $n$, such that
\[
 d_n=\sum_{j=1}^{\lfloor n/3\rfloor}
                         \gamma_j\binom{4n}{2n-6j}.
\]
Either all $d_n$ vanish, or $e=d_3\in\{1,2\}$ and
\[
            \liminf_{n\to\infty}16^{-n}d_n\ \ge\ e/24 .
\]
The first alternative holds precisely when a sixfold on
the cube enlarges a nonsingular intersection matrix modulo
three of $94$ product classes of codimension six to a
nonsingular matrix of order $95$.
\prooflink{propagate31}
\end{introtheorem}

The complex surface that settles the fourfold problem suggests
looking for the missing class on higher powers of its Albanese
variety $J$. We can test even the saturated integral Hodge
lattice before addressing algebraicity over $\C$. Transport
here uses the exterior powers of an identification of the
$3$-adic Betti lattice of $J$ with the lattice of $A_K$ matching
the order-nine action with normalized Frobenius.

\begin{introtheorem}[The limit of the Hodge image]\label{hodgeintr32}
On the cube, the full integral Hodge lattice has zero residue
in the sixfold test of Theorem~\ref{cubeintro29}. In six separate
degree-one positions its image modulo cubic transfers consists
exactly of the $20$ dimensions generated by pairings out of
$22$ invariant dimensions. Under \textup{(P1)} every transported
integral Hodge class of codimension $c$ on $J^n$ is algebraic
over $K$ at three for $\min(n,c,4n-c)\le5$.
\prooflink{hodgeimage32}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Cyclic classification};
\node[box] (b0) at (5.15,-0.0){Exterior retractions};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{bridge27:main}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Orbit descent};
\node[box] (b1) at (5.15,-1.15){Cyclotomic blocks};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{cyc24:main}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Weighted surface};
\node[box] (b2) at (5.15,-2.3){Mixed generator};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{mix26:main}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\node[box,draw=citeblue,dashed] (a3) at (0,-3.4499999999999997){Order-nine surface};
\node[box] (b3) at (5.15,-3.4499999999999997){Gluing and descent};
\node[box,thick,text width=28mm,fill=black!6] (c3) at (9.7,-3.4499999999999997){Theorem~\ref{glueintro}};
\draw[link] (a3) -- (b3);\draw[link] (b3) -- (c3);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Four positions\\\ref{fusion28four}};
\node[stepbox] (N01) at (5,-0.0){Six positions\\\ref{p2defect29}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Cube criterion\\\ref{p2cube29}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\node[stepbox] (N10) at (0,-1.4){Two degrees\\\ref{p2letters30}};
\node[stepbox] (N11) at (5,-1.4){Pair and triple blocks\\\ref{p2blocks30}};
\node[stepbox,very thick,fill=black!6] (N12) at (10,-1.4){All powers\\\ref{p2allgen30}};
\draw[-Stealth] (N10)--(N11); \draw[-Stealth] (N11)--(N12);
\node[stepbox] (N20) at (0,-2.8){Generators\\\ref{p2allgen30}};
\node[stepbox] (N21) at (5,-2.8){Section test\\\ref{p2section30}};
\node[stepbox,very thick,fill=black!6] (N22) at (10,-2.8){Transport\\\ref{p2transport30}};
\draw[-Stealth] (N20)--(N21); \draw[-Stealth] (N21)--(N22);
\node[stepbox] (N30) at (0,-4.2){Cube criterion\\\ref{p2cube29}};
\node[stepbox] (N31) at (5,-4.2){Albanese bound\\\ref{p2alb30}};
\node[stepbox,very thick,fill=black!6] (N32) at (10,-4.2){Smooth sources\\\ref{smooth30}};
\draw[-Stealth] (N30)--(N31); \draw[-Stealth] (N31)--(N32);
\node[stepbox] (N40) at (0,-5.6){Trace pairing\\\ref{binary31}};
\node[stepbox] (N41) at (5,-5.6){Algebraic layers\\\ref{layers31}};
\node[stepbox,very thick,fill=black!6] (N42) at (10,-5.6){Growth and rank\\\ref{gap31}, \ref{gram31}};
\draw[-Stealth] (N40)--(N41); \draw[-Stealth] (N41)--(N42);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{The cyclotomic reduction}}
{\centering\small\scshape The cyclotomic reduction\par}\nopagebreak
\section{Integral tensor factorizations and a universal test}\label{bridge27:sec}
The proof uses the local restriction and composition operations of categorical arithmetic tensor geometry. The relevant question is whether a tensor assembled by contraction in the category of lattices can be assembled by algebraic correspondences with the same coefficients. We prove a sufficient lifting criterion and make its tests necessary by varying the abelian variety. It uses ordinary integral tensor operations. It does not assume reconstruction of a crossing from an asymptotic spectrum.

\subsection{Realizing the intermediate lattices}
Let $R=\mathbb Z_\ell$, $G=C_{\ell^r}$, and $q$ a square, where $\ell$ is odd and different from $p$. A lattice is a finite free $R$-module with a $G$-action. The generator acts on $M_X=H^1(X_{\bar k},R)$ by $U$. Throughout this section it has order dividing $\ell^r$. An invariant tensor in exterior degrees of even total $d$ is understood with twist $d/2$. Indeed the factors of $\sqrt q$ cancel the twist. We will keep track of the parity on individual factors without choosing any half Tate twist.

\begin{lem}[Auxiliary varieties]\label{bridge27:real}
Every lattice is an equivariant direct summand of some $M_X$ of this kind. One $X$ works simultaneously for each member of a given finite list.
\end{lem}
\begin{proof}
Choose an elliptic curve over $k$ with Frobenius $\sqrt q$ by Honda--Tate. The real Weil number has division algebra of index two and the dimension is one. Restrict scalars from the extension of degree $\ell^r$ after base change to that extension. The resulting normalized representation is the sum of two regular representations, by the cyclic permutation of the factors. Take enough copies that the given rational representations embed simultaneously. Averaging over the fraction field provides a rational complement. It contains a stable lattice by summing translates of any lattice. The prescribed direct sum with this complement, after multiplying by a common $\ell$-power, is a full stable sublattice of the original $H^1$.

For clarity, such a sublattice comes from an isogeny over $k$. Dualizing with the Tate module yields an overlattice of the Tate module, whose quotient is a finite Galois-stable subgroup of the $\ell$-primary torsion. Take the quotient by that finite \'etale subgroup. Under the rational identification its Tate module is exactly the overlattice, by the description of torsion as the rational Tate module modulo the integral one. Dualizing back proves the claim. The common scaling was an isomorphism onto its image as a lattice. No cycle is divided by the isogeny degree.
\end{proof}

\subsection{The contraction argument}
Set $H=M_B$, $b=\dim B$. In this subsection assume that every indecomposable required in a calculation, including duals and intermediate tensor products decomposed into summands, occurs as a summand of $H$. Repetitions are allowed by using finite direct sums of $H$. We use the following three types of classes.
\begin{enumerate}
\item An invariant bilinear functional on $H\otimes H$ is represented by a pure one-cycle class on $B^2$ if $T_{2b-1}(B^2)$ holds. Indeed integral Poincar\'e duality puts it in bidegree $(2b-1,2b-1)$ with twist $2b-1$. Specifying zero on the other K\"unneth components gives an invariant of the full target.
\item The hypothesis $T_2(B^4)$ represents every invariant tensor in $H^{\otimes4}$ as a pure class. Every invariant two-tensor is represented by a divisor on $B^2$ by Tate and Kummer. The integral assertion follows because the geometric Kummer cokernel is torsion free and invariant divisor classes over a finite field descend by Lang's theorem and the vanishing of the Brauer group of the field.
\item For odd $d$ an invariant of $\bigwedge^d H\otimes H$ is a pure class on $B^2$ under $T_{(d+1)/2}(B^4)$. Pull back along insertion of two origins after pulling the desired class back by projection on two factors.
\end{enumerate}

In each instance the entire class is prescribed before invoking surjectivity. We never apply an unproved algebraic K\"unneth projector to a cycle. To contract two degree-one entries, multiply on the two corresponding copies of $B$ by the first type of class and push forward along $B^2$. The cohomological degree falls by two and the twist by one. The graded permutation signs are those of the tensor calculation and can also be absorbed by negating a cycle.

\begin{lem}[Factorization through degree one]\label{bridge27:factor}
Under the first two tests every invariant of an even tensor product of copies of $H$ is algebraic in its separate degree-one positions. Suppose further that for each of a list of odd degrees $d$ and summands $L$ of $H$ the invariants of $\bigwedge^d L\otimes H$ in those positions are algebraic. Then the same conclusion holds for products of an even number of the indicated exterior blocks.
\end{lem}
\begin{proof}
For each intermediate lattice $W$ take a split inclusion $i:W\to H^{\oplus t}$ and an inclusion $j:W^\vee\to H^{\oplus u}$ with chosen retractions. Evaluation extends to an equivariant functional on the two sums by precomposing with the retractions. Expand over the summand labels. Each matrix entry of the functional is implemented by the first class above.

For a word of even length $m\ge6$ group its first three entries as $W=H^{\otimes3}$. Transport that block by $i$. The resulting entries have length $m-2$, hence are available by induction, starting with length two or four. The identity tensor of $W$ in $H^{\otimes3}\otimes W^\vee$, transported by $j$ on its last entry, has length four. Contract the matching entries as just described and sum over the labels. Evaluation and the two retractions restore the original word. Length zero uses the unit.

For each desired exterior block take $W=\bigwedge^d L$. Encode all blocks by their inclusions into sums of $H$. Decode a block by its identity tensor in $\bigwedge^d L\otimes W^\vee$, with the last entry transported by $j$. These are precisely classes in the extra tests. Repeated contraction restores every block. The maps $i,j$ were used to specify invariant tensors and functionals. They need not have geometric lifts in isolation.
\end{proof}

To move from copies of $B$ to the desired varieties, any equivariant map $H\to M_A$ is a limit of pullbacks of homomorphisms $A\to B$ by Tate's theorem. Its exterior powers preserve algebraicity by continuity. The integral cycle image is closed since it is an $R$-submodule of a finite free $R$-module. Apply the maps on separate copies and then pull back along diagonals to multiply exterior blocks. This also explains why a split inclusion of lattices alone would have been insufficient without the preceding cycle tests.

\subsection{The exterior degrees that require a test}
For a lattice $L$ split an exterior degree $e$ into blocks of sizes $\ell^a$ repeated according to the digits $e_a$ of $e$ in base $\ell$. The signed shuffle coproduct followed by exterior multiplication is the multinomial coefficient
\[
                      e!\big/\prod_a(\ell^a!)^{e_a}.
\]
Its valuation is zero by the digit formula for factorials. Thus multiplication has an integral equivariant section. All block sizes are odd and their number has the parity of $e$. Decomposing $M_A$ into indecomposables, and then applying this operation separately to each exterior multidegree, reduces the problem to Lemma~\ref{bridge27:factor}. This argument works for every $r$ for any prescribed finite collection of target words, since only finitely many intermediate lattices are needed. It gives a uniform test if a finite list of indecomposables suffices for all those words. For $r\ge3$ we impose no such finiteness on the general category.

\subsection{An equivalence without a bound on the order}
A single auxiliary variety need not contain the intermediate
lattices for an unbounded family. For a degree bound there is a
different way to keep track of the tests. One can choose the
auxiliaries after fixing a word of exterior powers. This permits
arbitrary integral extensions between the cyclotomic pieces.

\begin{thm}[All heights, with a degree cutoff]\label{bridge27:any}
Fix the characteristic $p$, an odd prime $\ell\ne p$ and
$C\ge2$. In the following tests let $X$ vary over supersingular
abelian varieties over square finite fields of characteristic $p$
with normalized Frobenius of $\ell$-power order. Suppose that
one-cycles give all geometric invariants on these $X$, and that
$T_c(X)$ holds for
\[
 c\in\{2\}\ \cup\
 \{(\ell^a+1)/2:a\ge1,\ \ell^a\le 2C-1\}.
\]
Then $T_c$ holds for $0\le c\le C$ on all powers of all
supersingular abelian varieties in this characteristic over
every finite field and every finite extension. On any finite
product of supersingular abelian varieties of individual
dimension at most $C$, the same tests imply the assertion
in every codimension, including on all powers of the product.
In particular
if $2C\le\ell^2-1$, only $2$ and possibly $(\ell+1)/2$ occur.
At three, one-cycles and codimension two suffice through
codimension four. With no cutoff, the indicated infinite list
together with one-cycles is equivalent to the assertion in every
codimension.
\end{thm}
\begin{proof}
Start with the desired power over the desired extension.
A further extension of degree prime to $\ell$ makes the field
square and kills the prime-to-$\ell$ part of the normalized
order. Frobenius is semisimple and the normalized eigenvalues
are roots of unity. Transfer back divides only by a unit.
Work over this further field. For an exterior degree $2c$
the digit splitting above gives a word of odd blocks, each of
size at most $2c-1$. Write their lattices as $W_1,\ldots,W_m$.
For $c=0$ use the unit.

Choose a finite list consisting of the input degree-one lattices,
the $W_i$, all successive initial tensor products
$W_1\otimes\cdots\otimes W_{2j+1}$ required to shorten the word
to length four, and their duals. Realize this list inside $H$
by Lemma~\ref{bridge27:real}. In the proof of
Lemma~\ref{bridge27:factor}, group the first three specified
lattices before embedding, then group the resulting lattice
with the next two, and so on. Each decoding identity has
four entries after inclusion, and each final block decoder
has bidegree $(\ell^a,1)$ or $(1,1)$. These and the
contraction classes are precisely covered by the hypotheses,
using divisors for $(1,1)$. Thus no closure of the list under
tensor products of the entire auxiliary cohomology is required.
The pullbacks and diagonals recover the required class.
For a product of factors of dimension at most $C$, first use
the integral K\"unneth decomposition. In each position the exterior
degree is at most $2C$. Its largest possible odd digit size is
therefore at most $2C-1$. The argument applies to each resulting
word, whose length is finite but need not be bounded uniformly.
For the unbounded equivalence apply the assertion at each
cutoff. Necessity follows by taking the tested varieties
themselves.
\end{proof}

Bounding the dimension and the field degree gives a finite version of the auxiliary construction.

\begin{cor}[Finite auxiliary list in bounded dimension and degree]\label{bridge27:bounded}
Fix a square field $k$ and integers $g,r,C\ge1$ with $C\ge2$.
For varieties of dimension at most $g$ over $k$ with
$U^{\ell^r}=1$, a sufficient list for the conclusion through
codimension $C$ on all powers over all extensions consists of
the preceding tests on $B_j^4$ and the one-cycle test on $B_j^2$,
for at most $r+1$ auxiliary varieties $B_j$ defined over
$k_j/k$ of degree $\ell^j$, $0\le j\le r$.
\end{cor}
\begin{proof}
In any fixed rank there are finitely many lattice types here.
Indeed if two actions of a cyclic group of order $\ell^r$
are isomorphic modulo $\ell^{r+1}$, lift the isomorphism
as a linear map and average its translates. The average is
integral and agrees with the original lift modulo $\ell$,
since every translate differs by a multiple of $\ell^{r+1}$.
It is therefore an equivariant isomorphism. There are only
finitely many matrices of bounded size modulo $\ell^{r+1}$.

For each $j$, restrict the first cohomology types to the
subgroup generated by the $\ell^j$-th power. In a product
of any number of copies use the exterior direct sum formula
and discard the degree-zero positions. At most $2C$
nonzero positions remain. Thus the preceding proof needs
only a finite union of lists and we may choose one $B_j$
over each $k_j$. For an extension of degree $e$ use
$j=\min(v_\ell(e),r)$. The invariants are exactly those
over $k_j$ since the two powers generate the same subgroup.
Base change of the cycles proves the result.
\end{proof}

A conditional simplification is worth distinguishing from these
reductions. Scavia and Suzuki \cite{arb24jac:ss} study the
relation of one-cycles to Jacobian factors. If one accepts the
arithmetic surjectivity announced in \cite[Theorem~1.1]{fer22:chen},
the one-cycle hypothesis above is automatic. Indeed the
Hochschild--Serre sequence over a finite field maps arithmetic
cohomology onto geometric invariants. Even a class obtained from
a completed cycle group is sufficient, by reduction modulo all
powers of $\ell$ and closedness of the integral image. This
optional input does not give the required codimension-two
classes on a general fourth power.

\subsection{The finite list at order dividing $\ell^2$}
For $r=2$ the local classification \cite[Theorem~3]{class27} gives precisely $4\ell+1$ indecomposables, of ranks at most $\ell^2+1$. Thus the only exterior digits needed are $1,\ell,\ell^2$. Choose $B$ by Lemma~\ref{bridge27:real} for the full list. This already proves sufficiency with the extra test $T_{(\ell^2+1)/2}(B^4)$. We will remove this test.

\subsection{Eliminating the top digit}
We give the lattice argument separately since the top digit is exactly where ordinary polarization can introduce an inadmissible denominator. We use $l$ for the coefficient prime in the next lemma to keep it distinct from the block lengths.
\begin{lem}[Retraction at the square of an odd prime]\label{trim27:all}
Let $l$ be an odd prime, $n=l^2$, $G=\langle s\rangle$ cyclic of
order $n$, and $L$ an indecomposable $\mathbb Z_l[G]$-lattice
other than the regular lattice. If $\bigwedge^n L\ne0$,
it is an equivariant retract of
$\bigwedge^aL\otimes\bigwedge^{n-a}L$ with $a=l$ for
$\operatorname{rank}L=n$ and $a=2$ for
$\operatorname{rank}L=n+1$. These exhaust the possibilities.
\end{lem}
\begin{proof}
Write $k=\mathbb F_l$, $x=s-1$ and $J_d=k[x]/x^d$.
We use Estanislau, MacQuarrie and Porto,
\emph{The profinite genus of the groups
$\mathbb Z^n\rtimes C_{p^2}$},
\href{https://doi.org/10.1007/s10231-026-01761-6}{Theorem~3}.
In the notation of that local classification the large types
are $B_i$ with $0\le i\le l-1$, $F_i$ with $0\le i\le l-2$
and $C_i$ with $1\le i\le l-2$. Their reductions are
\[
\begin{array}{c|c}
 B_0&J_n\\
 B_r,\ F_{r-1}\quad(1\le r\le l-1)&J_r\oplus J_{n-r}\\
 C_r\quad(1\le r\le l-2)&J_{r+1}\oplus J_{n-r}.
\end{array}
\]
Indeed the quotient in each extension is the top cyclotomic
lattice. Its generator lifts to $w$ with $\Phi_n(s)w$ equal
to the extension parameter modulo $l$ in the sublattice on
which $s^l=1$. This description follows by adjoining a
generator with that relation, since $\Phi_n(s)$ acts by $l$
on the sublattice. Thus $x^{n-l}w$ in the reduction equals
$x^rv$ on $J_l$ in type $B_r$, equals $u+x^{r-1}v$ on
$J_1\oplus J_{l-1}$ in type $F_{r-1}$ and equals $u+x^rv$
on $J_1\oplus J_l$ in type $C_r$. Eliminating $u$ when present
and taking the elementary divisors gives the table.
Type $B_0$ is regular by lifting a cyclic generator.
The only further indecomposables of rank divisible by $l$
reduce to $J_l$ and $J_{n-l}$.
Consequently a reduction built entirely from integral
indecomposables of rank divisible by $l$ must have equal
multiplicities of $J_i$ and $J_{n-i}$ for $1\le i<l$.

We show that $X=\bigwedge^a L$ violates this equality.
We work up to free summands over either cyclic group of
order $d=l$ or $d=n$, always specifying the group.
For that group $\Omega$ denotes the kernel of a free
surjection up to free summands. Thus $\Omega J_i=J_{d-i}$
for $i<d$ and $\Omega^2$ is the identity up to free summands.
Free summands stay free on tensoring with any module by
the diagonal action. In particular tensoring one factor
with $\Omega$ shifts the product by $\Omega$, by tensoring
a free presentation. We use the exterior--symmetric Koszul
sequence for $0\to A\to P\to V\to0$,
\[
 0\to\bigwedge^b A\to\bigwedge^b P\to
 \bigwedge^{b-1}P\otimes V\to\cdots\to S^bV\to0 .
\]
Here $S^b$ is the symmetric power. Exactness follows by
splitting as vector spaces and taking the homogeneous
strands of the polynomial Koszul complex. For $P=J_d$,
all $\bigwedge^jP$ with $0<j<l$ are free by the free
orbits on subsets of a regular basis. Hence for $0<b<l$
one has $\bigwedge^b J_{d-r}\simeq\Omega^b S^b J_r$
up to free summands. At $d=l$ this shows that $S^bJ_r$
is free if $b>l-r$, and for $b=l-r$ it is stably
$\Omega^b J_1$ because the top exterior power is trivial.

First suppose $L$ has rank $n$. In the expansion of
$\bigwedge^l(J_r\oplus J_{n-r})$, the terms with
$i$ entries from $J_r$, $1\le i<r$, consist up to free
$k[G]$-summands only of blocks $J_l$ or $J_{n-l}$.
Indeed $S^{l-i}J_r$ is free at order $l$ and tensoring
with $\bigwedge^iJ_r$ can be done before applying
$\Omega^{l-i}$ at order $n$. At $i=r$ the top exterior
power of $J_r$ is trivial. The same calculation gives
one extra block $J_1$ for $r$ odd and $J_{n-l+1}$ for
$r$ even.

We compute the remaining term $\bigwedge^l J_{n-r}$
more explicitly. For $P=J_n$, the lattice of subsets in
$\bigwedge^lP$ gives one $J_l$ from the cosets of the
subgroup $H=\langle s^l\rangle$ and otherwise free
summands. In the Koszul sequence the next $l-1$ middle
terms are free. Thus the image of $\bigwedge^lP$
is stably $\Omega^{l-1} S^lJ_r\simeq S^lJ_r$ at order
$n$. At order $l$ we have
$S^lJ_r\simeq J_1\oplus J_l^h$ for some $h$.
Indeed use the quotient $J_l\to J_r$ and the Koszul
resolution of its symmetric algebra by the generators
in $J_{l-r}$. The terms preceding $S^lJ_l$ in degree $l$
are $\bigwedge^i J_{l-r}\otimes S^{l-i}J_l$,
$1\le i\le l-r$, free by the orbits on monomials of
degree strictly between zero and $l$. Their exact complex
splits successively since free modules over the cyclic
group algebra are injective, by the coefficient pairing.
In $S^lJ_l$ the only fixed monomial is the product of the
whole orbit, and all other orbits are free.

For clarity we determine the map from the $J_l$ in
$\bigwedge^lP$ to $S^lJ_r$ under the stable identification.
On restriction to $H$ both are trivial modules. Passing
to $H$-invariants modulo $H$-norms therefore retains the
whole map between these summands and kills the free terms.
The resulting map sends the coset indexed by $s^i$ to
$(s^iv)^l$ up to a common nonzero scalar, with $v$ the
image of the first basis element of $P$ in $J_r$.
To check this, apply the natural connecting isomorphisms
through the $l-1$ free middle terms of the sequence.
Explicitly they alternate between invariants modulo norms
and the kernel of the norm modulo $(s^l-1)$, by the cyclic
two-periodic resolution. On each coset use the inclusion
of its regular $k[H]$-module into $P$ and the map on
quotients $k\to J_r$ sending one to $s^iv$.
For that regular module mapping onto $k$, its kernel has
dimension $l-1$, so in degree $l$ the first exterior term
of the kernel is zero. The connecting map between the top
wedge and $S^l k$ is consequently an isomorphism.
Naturality gives the asserted formula with compatible
coset orientations. Both connecting identifications and
the chosen stable identification are equivariant on
$H$-invariants modulo norms, so the formula determines
the map up to an automorphism of the target.

Its image has dimension $r$ by the linear Frobenius power
map over $k$. Projection via $S^l(J_r\to J_1)$ is nonzero
there. The projection splits by sending $1$ to
$\prod_{g\in C_l}gv$ with $v$ chosen to have image $1$.
Hence after a change of coordinates the map has
value $1$ in the trivial summand on the generator, and
for $r>1$ the other coordinates can be reduced to a single
$x^{l-r}$ in $J_l^h$ by elementary operations. Indeed
one such coordinate must generate a submodule of length
$r$, and one may first choose the trivial coordinate
using the split quotient just described. For $r=1$ the
target is just $J_1$.

To compute the kernel up to free summands we can adjoin any
free cover of the target. This does not change the original
kernel stably, by lifting the added maps through the original
surjection. Conversely, in the presence of this cover all
maps from free source summands can be eliminated. A free
summand of the target may first be split off with its
section. These changes preserve the map seen on $H$-invariants
modulo norms. Thus for $r=1$ the remaining kernel is $J_{l-1}$.
For $r>1$ use the map
\[
 J_l\oplus J_n\longrightarrow J_1\oplus J_l,
 \qquad (y,z)\longmapsto(y\bmod x,\ x^{l-r}y+z\bmod x^l).
\]
Its kernel has generators $(x,-x^{l-r+1})$ and $(0,x^l)$,
with relations $x^{l-1}$ times the first equal to
$-x^{l-r}$ times the second and $x^{n-l}$ times the second
zero. The elementary divisors give
$J_{l-r}\oplus J_{n-l+r-1}$. Unused copies in $J_l^h$
contribute $J_{n-l}$. For odd $r$ the earlier $J_1$ has
no matching $J_{n-1}$. For even $r$ the earlier
$J_{n-l+1}$ has no matching $J_{l-1}$. This proves
the required mismatch in rank $n$.

In rank $n+1$ consider instead the second exterior power.
Up to free modules at order $n$ the three terms are
\[
 \bigwedge^2 J_{r+1},\qquad
 \Omega(J_{r+1}\otimes J_r),\qquad S^2 J_r .
\]
At order $l$, replacing $r$ by $l-1-r$ exchanges the
first and third terms up to free modules and preserves
the tensor product in the middle up to free modules.
This follows from the same Koszul formula and periodicity.
Those free modules only give $J_l$ and $J_{n-l}$ at
order $n$. We may therefore assume $r\le(l-1)/2$.
For $b+c\le l+1$ the tensor product $J_b\otimes J_c$
has sizes $b+c-1,b+c-3,\ldots,|b-c|+1$.
Indeed realize each block as the indicated symmetric power
of the two-dimensional unipotent module. In bidegrees
$b-1,c-1$, multiplication onto degree $b+c-2$ splits by
polarization, since the binomial coefficient is a unit.
The kernel is multiplication by the two-variable determinant
from the bidegree reduced by one on both sides, as follows
by the dimension count. Iterating proves the formula, since
the unipotent operator on binary forms of degree less
than $l$ has just one block by finite differences.
Thus the first and last terms have only odd block sizes,
and the middle before applying $\Omega$ only even sizes.
The first has dimension $r(r+1)/2$ prime to $l$, so at
least one of its odd sizes is strictly below $l$.
It cannot be matched by the complement of an even size.
This also proves the mismatch in rank $n+1$.

Choose an integral projection $P_X$ on $X$ onto an
indecomposable summand of rank prime to $l$, which exists
by this mismatch. For the signed shuffle coproduct $\Delta$
of bidegree $(a,n-a)$ and exterior multiplication $m$ put
$T=m(P_X\otimes1)\Delta$. Its trace on $\bigwedge^n L$ is
\[
 \binom{\operatorname{rank}L-a}{n-a}\operatorname{tr}P_X ,
\]
since each diagonal entry occurs once for every containing
$n$-subset, with signs cancelling. The coefficient is
$1$ or $n-1$, a unit. The lattice $\bigwedge^n L$ is a
line or $L^\vee\otimes\det L$, hence indecomposable.
An equivariant endomorphism of unit trace on it is invertible.
Indeed a positive power modulo $l$ is idempotent by finiteness.
An intermediate idempotent would lift equivariantly by
iterating $z\mapsto3z^2-2z^3$ on that power, contradicting
indecomposability. The zero idempotent would imply nilpotence
modulo $l$ and zero trace there. Thus the reduction is
invertible. The left inverse $T^{-1}m(P_X\otimes1)$ now
proves the assertion.
\end{proof}

For geometric use in Lemma~\ref{trim27:all} we require a section of multiplication itself. With the notation there it is $(P_X\otimes1)\Delta T^{-1}$. It produces an invariant in the smaller tensor product before any cycle is chosen. Its image under ordinary cup product is the required class. Split both smaller degrees by the digit argument. This treats all nonregular cases. For $\ell=3$ the independent computation of the following lemma gives the same retraction without the stable Koszul argument.
\begin{lem}[A retraction in exterior degree nine]\label{trim27:main}
Let $G=\langle s\rangle$ be cyclic of order nine and let $L$ be an
indecomposable $\mathbb Z_3[G]$-lattice other than the regular
lattice. If $\bigwedge^9 L\ne0$, this exterior power is an
equivariant direct summand of
\[
       \bigwedge^a L\otimes\bigwedge^{9-a}L ,
       \qquad
       a=\begin{cases}
          3 & \operatorname{rank}L=9,\\
          2 & \operatorname{rank}L=10.
       \end{cases}
\]
These exhaust the possibilities. In particular, it is a retract
of a tensor product of exterior powers of degrees one and three.
\end{lem}
\begin{proof}
We use the local classification in M.~Estanislau,
J.~W.~MacQuarrie and A.~Porto,
\emph{The profinite genus of the groups
$\mathbb Z^n\rtimes C_{p^2}$},
\href{https://doi.org/10.1007/s10231-026-01761-6}{Theorem~3},
at $p=3$. Write $x=s-1$. The only indecomposables of rank at
least nine are the types $B_r$ for $0\le r\le2$, $F_r$ for
$0\le r\le1$ and $C$ (the local type $C=D$).
The other indecomposables whose ranks are divisible by three
are the inflated regular lattice of order three and
$\mathbb Z_3[\zeta_9]$.

Here are details of the reduction of the extension notation.
In each of the large types the quotient is
$\mathbb Z_3[\zeta_9]$. If $U$ is the sublattice, then $s^3$
acts trivially on $U$. A lift $w$ of the cyclic generator of
the quotient specifies the extension through
$\Phi_9(s)w$ modulo $3U$, since $\Phi_9(s)$ acts by three
on $U$. Conversely adjoining $w$ with that relation gives
the extension, as $(s^3-1)\Phi_9(s)=s^9-1$.
Modulo three this is the relation $x^6 w$ equal to the
specified extension parameter. For $B_r$ the submodule has
one chain of length three generated by $v$, with parameter
$x^rv$. For $F_r$ it has generators $u,v$ of lengths one
and two with parameter $u+x^rv$. For $C$ the lengths are one
and three and the parameter is $u+xv$. In particular $B_0$
is regular, since it is cyclic modulo three and has rank nine.
The remaining Jordan sizes for $x$ follow by following the
chain starting at $w$ and taking the remaining elementary
divisors. They appear in the second column below.

For $X=\bigwedge^a L$, the last column gives the Jordan sizes
of $s-1$ on $X/3X$, with exponents indicating multiplicity.
\[
\begin{array}{c|c|c|c}
 \text{type}&L/3L&a&X/3X\\ \hline
 B_1,F_0 &(1,8)&3 &(1,2,9^{[9]})\\
 B_2,F_1 &(2,7)&3 &(1,3,3,7,7,9^{[7]})\\
 C       &(2,8)&2 &(1,1,7,9^{[4]})
\end{array}
\]
We detail a finite elimination for the last column. On each
chain put $s e_i=e_i+e_{i-1}$, with predecessor zero at the
bottom. For an increasing $a$-tuple take the exterior product
of these sums and subtract the original tuple. This gives
a matrix $D$ over $\mathbb F_3$ in at most 84 rows.
The ranks of $D^j$, $0\le j\le9$, in table order are
\[
\begin{array}{rrrrrrrrrr}
84&73&63&54&45&36&27&18&9&0\\
84&72&61&50&41&32&23&14&7&0\\
45&38&33&28&23&18&13&8&4&0 .
\end{array}
\]
To reproduce the elimination, start each power with the
columns of the preceding power multiplied by $D$, starting
at the identity. In a fresh list of pivots reduce each column
by its first nonzero coordinate, subtracting that coordinate
times the stored normalized column with the same pivot. If
no such pivot exists, normalize the column at that coordinate,
store it and proceed to the next column. The pivot count gives
the displayed rank. Consecutive second differences give the
block counts, adjoining a further zero at the end.
The script \texttt{trim27.py} checks these computations directly
from the extension relations.

Every row contains a block of size one and no block of size
eight. Among all integral indecomposables of rank divisible by
three, a size-one block can occur only together with an
eight. Indeed the two smaller lattices above have single
blocks of sizes three and six. Thus an integral direct
summand of $X$ has rank prime to three. Choose the projection
$P$ onto such a summand. Its trace is a unit.

Write $\Delta$ for the signed shuffle coproduct of bidegree
$(a,9-a)$ on exterior degree nine and $m$ for exterior
multiplication. The equivariant endomorphism
$T=m(P\otimes1)\Delta$ satisfies
\[
 \operatorname{tr}T
 =\binom{\operatorname{rank}L-a}{9-a}\operatorname{tr}P .
\]
Indeed each diagonal entry of $P$ occurs once for every
nine-element set containing its indexing $a$-subset, with
the two shuffle signs cancelling. The binomial factor is
one or eight. The lattice $\bigwedge^9 L$ is indecomposable,
being a line in rank nine and $L^\vee\otimes\det L$ in rank
ten. On an indecomposable lattice over this complete local
coefficient ring, an equivariant endomorphism of unit trace
is invertible. To see this, a sufficiently large power
modulo three is idempotent by finiteness of the matrix
semigroup. A nontrivial idempotent of this form would lift
to an equivariant idempotent by iterating
$z\mapsto3z^2-2z^3$ on the chosen power, which at least doubles the
order of the idempotence error in the adic filtration.
This would decompose the lattice. The zero idempotent would
make the reduction nilpotent, contradicting unit trace.
Hence the reduction is invertible and so is $T$.
The map $T^{-1}m(P\otimes1)$ splits $\Delta$.

Finally, splitting exterior degrees six as $3+3$, seven as
$1+6$ and two as $1+1$ costs respectively the binomial
coefficients $20,7,2$, all units at three. This proves the
last assertion.
\end{proof}

To apply the retraction in the direction needed for cycles, use
$(P_X\otimes1)\Delta T^{-1}$ as a section of multiplication
in the proof of Lemma~\ref{trim27:all}. Its two smaller
degrees split into blocks of sizes $1,\ell$ by the digit
argument. We apply these sections to the desired invariant
before representing its pieces. Only multiplication has to be
realized by a diagonal.

For the regular lattice the top exterior power is a trivial line with generator the volume of an orbit. Its test tensor pairs this volume with a fixed vector of $H$. This is the unequal orbit construction of Proposition~6.3~\cite{series2}, with lengths one and $\ell^2$. In detail, pass to the compositum with $\mathbb F_{p^{4\operatorname{ord}_\ell(p)}}$, of degree prime to $\ell$ over $k$. A generator of the regular summand still has its $\ell^2$ translates as a basis in a permuted order. Apply the proposition to that generator and the fixed vector, then pull back along the two diagonals. Correct the ordering sign and descend by divided trace. This works even when the fixed vector spans no direct summand.

\begin{proof}[Completion of Theorem~\ref{bridge27:main}]
The factorization and exterior sections give the assertion over $k$ for every target, including products. If the extension degree is prime to $\ell$ the normalized cyclic action has the same invariant lattices. If the extension degree is divisible by $\ell$, the remaining order divides $\ell$, so the prime-order result, Theorem~E~\cite{series2}, applies. Conversely $B$ itself belongs to the family under consideration. Each of the tests is therefore necessary. The choice of $B$ depends on the field and the prime and is made before the tests. No bound on the degree of a representing subvariety is implied.
\end{proof}

For the one-cycle condition one pairing can serve throughout the comparison.

\begin{cor}[A single pairing]\label{bridge27:one}
One may choose $B$ so that the one-cycle test in Theorem~\ref{bridge27:main} can be replaced by algebraicity of a single prescribed pure invariant class.
\end{cor}
\begin{proof}
Replace the chosen variety by its product with its dual. Its normalized first cohomology carries a perfect invariant form $P$ by the Poincar\'e pairing. Ask for the pure class representing $P$ in bidegree $(2b-1,2b-1)$, with $b$ now the enlarged dimension. Any invariant bilinear form is $P(f-, -)$ for an equivariant endomorphism $f$. By Tate's theorem approximate $f$ by pullbacks of endomorphisms. Pushforward on complementary cohomology is their transpose by the projection formula, and closedness gives the desired class. Only these pure classes were used in the proof. The converse is part of the assertion for all powers.
\end{proof}

The contraction test isolates a geometric input even when all lattice maps in the construction are written explicitly. In particular a rank calculation cannot supply the one-cycle or the codimension-two classes. The argument does not establish the general integral Tate conjecture.

\section{Integral descent at higher cyclotomic orders}\label{cyc24:sec}
A cyclotomic lattice of order $\ell^j$ splits into
$\ell^{j-1}$ translates of a prime order lattice. The relevant
exterior powers can have degree much larger than $\ell$.
We alternate only inside the smaller lattices. To descend the
result, we need to distinguish a free summand from a summand
whose restriction to the subgroup of order $\ell$ contains
one copy of the augmentation ideal.

\subsection{The contribution of one cyclotomic order}
Write $R=\Z_\ell$, $\kappa=R/\ell R$, $n=\ell^j$,
$t=n/\ell$ and $G=\langle s\rangle$ of order $n$, with
$H=\langle s^t\rangle$. Put $I_n=\ker(R[G]\to R)$ for the
augmentation ideal. Use $S$ for the augmentation ideal of
$R[H]$. We first record the integral consequence of a
calculation on the subgroup $H$.

\begin{lem}[Lifting the single exceptional block]\label{cyc24:lift}
Let $B$ be an $R[G]$-lattice.
\begin{enumerate}
\item If $B$ is free over $R[H]$, it is free over $R[G]$.
\item If $B$ restricts to a sum of $S$ and free $R[H]$-modules,
with $S$ occurring once, and the trace of each nonidentity
element of $G$ on $B$ is $-1$, then $B$ is a direct sum of
$I_n$ and a free $R[G]$-module.
\end{enumerate}
\end{lem}
\begin{proof}
Modulo $\ell$, write $X=s-1$. The indecomposable blocks are
$\kappa[X]/X^b$, $1\le b\le n$, by Jordan form. Restriction
replaces $X$ by $X^t$. For $b=at+u$, $0\le u<t$, its chains
have lengths $a+1$ with multiplicity $u$ and $a$ with
multiplicity $t-u$, omitting zeros. Thus only $b=n$ gives
all chains of length $\ell$. In the second case there is
exactly one chain of length $\ell-1$ and all others have
length $\ell$. Since $\ell-1>1$, the only additional block
has $b=n-1$.

Lift generators for the blocks of length $n$ and take all
their translates. They form part of an $R$-basis, giving
an $R[G]$-free submodule $E$ with $R$-free quotient. It
splits off equivariantly. Indeed in each free coordinate
extend the identity-coefficient functional from $E$ to an
$R$-linear functional $f$ on $B$ and use
$x\mapsto\sum_{g\in G}f(g^{-1}x)g$ to obtain that coordinate
of a retraction. This proves the first assertion. In the
second the complement has rank $n-1$ and no invariants,
by the character average over $\Q_\ell$. Its reduction is
cyclic, so a lift of a generator and its translates generate
the complement by Nakayama's lemma over $R$. The group norm
acts as zero, hence the complement is a quotient of
$R[G]/R\sum_{g\in G}g$. Equality of ranks gives an
isomorphism. Multiplication by $s-1$ identifies the last
module with $I_n$.
\end{proof}

On $D_j$ put $\zeta=\zeta_{\ell^j}$. The powers
$1,\zeta,\ldots,\zeta^{t-1}$ form a basis over $R[\zeta^t]$
by the degrees of the cyclotomic polynomials and generation
by these powers. In particular
\[
             D_j=\bigoplus_{i=0}^{t-1}s^i S,
\]
using the isomorphism of $R[\zeta^t]$ with $S$ from
Section~7~\cite{series2}. The action shifts the summands,
with the last step acting by $s^t$ on $S$.

In a sum of $b$ copies of $D_j$, choose degrees
$e_1,\ldots,e_b$ between $0$ and $\ell-1$. Use degree $e_a$
in \emph{each} translate of $S$ in copy $a$. The corresponding
exterior multidegree is a $G$-lattice $B(\mathbf e)$, of
cohomological degree $tm$ where $m=\sum_a e_a$.
It is the tensor product of the $t$ translates of
\[
             D=\bigotimes_{a=1}^b\bigwedge^{e_a}S .
\]
The sign in cycling the blocks is $(-1)^{m^2(t-1)}=1$.

\begin{prop}[Constant multidegrees]\label{cyc24:constant}
If $m$ is even, $B(\mathbf e)$ is the sum of a trivial line
and a free $R[G]$-module. One may take the line generated by
\[
                     w=\prod_{i=0}^{t-1} s^i z,
\]
where $z\in D^H$ is a product of $H$-invariant degree-two
classes on the initial summands. For $m$ odd,
$B(\mathbf e)$ is the sum of $I_n$ and a free $R[G]$-module.
\end{prop}
\begin{proof}
In the quotient by maps through free $R[H]$-modules,
Lemma~7.1~\cite{series2} identifies $D$ with the unit for
$m$ even and with $S$ for $m$ odd. The same assertion holds
for $B(\mathbf e)$ restricted to $H$ since $t$ is odd.
These statements determine the actual nonfree summands.
Indeed the order-$\ell$ classification in
Section~7~\cite{series2} leaves only the trivial module and
$S$. The dimension of invariants modulo norms counts the
first, and the same dimension after tensoring with $S$
counts the second by Lemma~7.1~\cite{series2}.

For $m$ even, pair the entries in $D$ as in
Proposition~7.2~\cite{series2}. The resulting $z$ gives an
isomorphism from the unit in the quotient for $H$.
The product $w$ is $G$-invariant since $s^t z=z$ and
the degree is even. On restriction to $H$ the tensor
product of these isomorphisms is still an isomorphism in
the quotient. Thus the projection of $w$ onto the trivial
summand over $H$ is a unit, and $B(\mathbf e)/Rw$ is free
over $R[H]$. It is free over $R[G]$ by
Lemma~\ref{cyc24:lift}, so the sequence splits over $G$.

For odd $m$ take $0<k<n$ and put $d=\gcd(k,t)$. The shift
by $k$ on the $t$ positions has $d$ cycles, each of odd
length $t/d$. Around each cycle the composite acts on $D$
by $(s^t)^{k/d}$, a nonidentity element of $H$. Its trace
on $\bigwedge^e S$ is $(-1)^e$, by the coefficients of
$(1+x^\ell)/(1+x)$. The trace on $D$ is therefore $-1$.
For a tensor product around a cycle the trace equals the
trace of the composite, by summing the matrix entries in a
product basis. The permutation sign is positive. Hence
the trace on $B(\mathbf e)$ is $(-1)^d=-1$.
Lemma~\ref{cyc24:lift} now applies.
\end{proof}

\subsection{Transfer and the degree range}
For a cyclic group $G_0$ of $\ell$-power order let
a transfer from $J<G_0$ mean the sum of translates over
$G_0/J$ of a $J$-invariant element. A free module for a
nontrivial quotient $G_0/J$, inflated to $G_0$, remains a
sum of modules induced from $J$ after tensoring with any
$G_0$-lattice $L$. Indeed on the regular module the map
$g\otimes x\mapsto [gJ]\otimes gx$ identifies
$R[G_0]\otimes_{R[J]}L$ with $R[G_0/J]\otimes_R L$.
Every invariant of this module is a transfer, as is seen by
taking the component at $J$.

\begin{proof}[Proof of Theorem~\ref{cyc24:main}]
Fix a power and a finite ground field extension. We may pass
to its compositum with $K$ and then adjoin $\mathbb F_{Q^4}$
as in Section~6~\cite{series2}. These additional degrees are
prime to $\ell$, so the divided trace will suffice at the end.
The decomposition is preserved under taking copies and
restricting to powers of $U$. More precisely, if the exponent
of the power of $U$ has $\ell$-adic valuation $v$, then for
$j>v$ a copy of $D_j$ becomes $\ell^v$ copies of $D_{j-v}$
by the cyclotomic basis above. For $j\le v$ it becomes
trivial. Distinct surviving indices retain their distance.
Permutation orbits simply split into shorter orbits.

Over this field write $G_0$ for the cyclic group generated
by normalized Frobenius on first cohomology. On degree $2c$
the action incorporates the twist by $c$. We induct on
$|G_0|$ for the asserted range. For the trivial group
every basis wedge is a product of divisor classes, by
Section~4~\cite{series2}. For a proper subgroup $J$ every
transfer of an invariant is algebraic by induction over the
extension of degree $[G_0:J]$ and pushforward. The degree
range is preserved by the preceding restriction calculation.

Decompose the exterior power using separate degrees for
each basis line in every permutation orbit and each copy
of $s^iS$ in every cyclotomic summand. A nonconstant orbit
of multidegrees has invariant part given by transfers from
its stabilizer, by projection onto one component. In a
fixed multidegree each permutation orbit is either empty
or fully occupied. Its volume has positive sign. For every
cyclotomic index $j$ there is a factor $B(\mathbf e_j)$
of Proposition~\ref{cyc24:constant}, inflated from the
quotient of order $\ell^j$. Every term containing a free
summand from such a quotient is accounted for by transfers.

It remains to treat the lines and augmentation ideals in
that proposition. An odd value of $m_j=\sum_a e_{j,a}$
requires at least $\ell^{j-1}$ entries. In each translate
the available rank is a multiple of $\ell-1$ and hence even.
Thus the unused rank in each translate is also odd and
positive. Two distinct indices with odd values would require
at least $1+\ell^\delta$ occupied entries and at least
$1+\ell^\delta$ unused entries. Hence at most one occurs in the asserted range.
One augmentation ideal tensored with trivial modules has
no invariants. When all values are even, each line generator
$w$ is algebraic. Indeed $z$ is a product of divisors over
the extension of degree $\ell^{j-1}$, where its component
is stable and fixed as a class. Apply
Lemma~4.1~\cite{series2} to this even class. There are evenly
many occupied permutation orbits since they have odd lengths
and all the other contributions have even degree. Pair their
volumes by Proposition~6.3~\cite{series2} and multiply
by the classes $w$. This gives the required generator
over the current field and completes the induction.

Finally suppose that the normalized eigenvalues all have
orders with the same $\ell$-part $\ell^j$. Passing to a
square field and removing the prime-to-$\ell$ parts of
the orders costs degree prime to $\ell$. For $j=0$ the
action becomes trivial. For $j>0$ semisimplicity gives
$\Phi_{\ell^j}(U)=0$. The lattice is a finite torsion-free
module over $R[x]/(\Phi_{\ell^j})$, since over $\Q_\ell$
this ring becomes a field. The integral ring is a discrete
valuation ring by the Eisenstein polynomial
$\Phi_{\ell^j}(1+x)$. Thus the module is free over it.
This proves the required decomposition without an integral
splitting assumption in this case.
\end{proof}

We next realize the cyclic orders by actual Frobenius actions.

\begin{ex}[Realization in every order]\label{cyc24:real}
For any $j\ge1$ take $q=p^2$ and put
$f=\operatorname{ord}_{\ell^j}(p)$. Let $\mu=1$ for $f$
even and $\mu=2$ for $f$ odd. The polynomial
\[
       \bigl(p^{\varphi(\ell^j)}\Phi_{\ell^j}(T/p)\bigr)^\mu
\]
is realized by a supersingular abelian variety over $\mathbb F_q$.
Indeed each local factor at $p$ has degree $f$, and the
valuation test in Section~5~\cite{series2} asks for
$\mu f/2$ to be integral. There are no real roots and
all slopes are $1/2$. The first cohomology is $D_j^\mu$
by the final paragraph of the proof. For $j>1$ the
normalized orders retain a factor $\ell^2$ after any field
extension of degree prime to $\ell$. There is also no
permuted basis of lines over an unramified coefficient ring
with the action of order $\ell^j$. The stabilizer of each
line would act through a root of unity of $\ell$-power
order, necessarily trivial in that ring. Each orbit would
then contain a trivial subrepresentation, whereas $D_j$
has no fixed vector.
\end{ex}

\subsection{A single class for each pair of distinct indices}
We now compute the obstruction left by this proof outside
its degree range. It is an obstruction to generation by
the specified operations. Algebraicity of the remaining
classes is a separate question.

For a nontrivial cyclic $\ell$-group $G=\langle s\rangle$,
let $H_0=\langle s^\ell\rangle$ and define
\[
 \Lambda_G(M)=M^G/\operatorname{Tr}_{H_0}^{G}M^{H_0}.
\]
Transfers from all proper subgroups give the same denominator
by transitivity. The quotient is a $\kappa$-space. For an
action inflated from a nontrivial quotient the computation
can be made in that quotient without changing $\Lambda_G$,
since the maximal subgroup maps onto its maximal subgroup
and both traces use the same $\ell$ terms.

\begin{lem}[Removing a pair of augmentation ideals]\label{cyc24:remove}
Let $G$ have order $n=\ell^r$ and let $G'$ be its quotient
of order $h=\ell^a$, $1\le a<r$. Write $u$ for the image
of $s$ in $G'$. For any $R[G']$-lattice $L$, tensoring with
\[
             C_{n,h}=\sum_{i=0}^{n-1}s^i\otimes u^i(u-1)
                \ \in\ (I_n\otimes I_h)^G
\]
induces an isomorphism
\[
       \Lambda_{G'}(L)
          \xrightarrow{\ \sim\ }\Lambda_G(I_n\otimes I_h\otimes L).
\]
\end{lem}
\begin{proof}
Set $B=I_h\otimes L$ and write $N_D$ for the sum of the
elements of a group $D$. In the ambient $R[G]\otimes B$,
all invariant elements are
$\sum_i s^i\otimes s^i b$ for $b\in B$. Belonging to
$I_n\otimes B$ says exactly that $N_G b=0$. An $H_0$-fixed
element in the ambient module is a sum of $H_0$-norms
of $s^i\otimes b_i$ for $0\le i<\ell$. It belongs to
$I_n\otimes B$ if $N_{H_0}\sum_i b_i=0$. Its transfer has
parameter $\sum_i s^{-i}b_i$. These parameters run through
$\ker N_{H_0}+(s-1)B$, using just $i=0,1$ for differences.
Since $B$ is torsion free and both actions factor through
$G'$, the desired quotient is therefore
\[
 \ker(N_{G'}:B\to B)\big/
 \bigl(\ker(N_{\langle u^\ell\rangle}:B\to B)+(u-1)B\bigr).
\]

Let $Y=R[G']\otimes L$ with diagonal action and let
$\pi:Y\to L$ be augmentation on the first factor.
Its kernel is $B$. Since $Y$ is free over $R[G']$, any
$b\in\ker N_{G'}$ in $B$ can be written $(u-1)y$ with
$y\in Y$. This follows on a regular module by the
augmentation sequence. Send $b$ to the class of
$\pi(y)$ in $\Lambda_{G'}(L)$. The element $\pi(y)$
is invariant, and choices differ by the projection of
a norm. Terms in $(u-1)B$ map to zero. Moreover if
$N_{\langle u^\ell\rangle} b=0$ then
$b=(u^\ell-1)y_0$ by freeness over $\langle u^\ell\rangle$.
Here $\pi(y_0)$ is fixed by $u^\ell$ and $\pi(y)$ can be
taken to be its transfer. Conversely if $\pi(y)$ is
such a transfer, lift the transferred input to $y_0\in Y$
and subtract $(1+u+\cdots+u^{\ell-1})y_0$ from $y$.
The difference lies in $B$ and the subtracted contribution
to $b$ is killed by $N_{\langle u^\ell\rangle}$.
This proves injectivity for the displayed quotient.
For every $x\in L^{G'}$ take $y=1\otimes x$. This gives
the inverse map, which on the original tensors is precisely
$x\mapsto C_{n,h}\otimes x$.
\end{proof}

For each $j$ write $E_j$ for the constant multidegree
with degree one in every translate of $S$ in a single
$D_j$. By Proposition~\ref{cyc24:constant} choose a split
equivariant inclusion $\iota_j:I_{\ell^j}\to E_j$ with
free complement over the quotient of order $\ell^j$.
For $r>a\ge1$ define the class
\[
   \gamma_{r,a}=(\iota_r\otimes\iota_a)C_{\ell^r,\ell^a}
         \ \in\ (E_r\otimes E_a)^G .
\]
We use the exterior product in the indicated distinct
summands of first cohomology, with the twist by
$(\ell^{r-1}+\ell^{a-1})/2$. The splittings are choices of
lattice maps. No algebraic correspondence realizing either
splitting is assumed.

\begin{prop}[The remaining mixed classes]\label{cyc24:mixed}
With the integral decomposition of Theorem~\ref{cyc24:main},
work over a field where it holds and which contains
$\mathbb F_{Q^4}$. For a fixed multidegree as in that proof,
let $b$ count the indices $j$ for which $m_j$ is odd.
The dimension of its invariants modulo proper subgroup transfers
is one for even $b$ and zero for odd $b$, for nontrivial
normalized group. If $b$ is even, pair the odd indices in
decreasing order, largest with second largest and so on.
The contribution is generated by products of the corresponding
$\gamma_{r,a}$, the even conjugate products above and the
paired permutation volumes.

In consequence, surjectivity in all codimensions on all powers
over all finite extensions reduces to the algebraicity of the
individual $\gamma_{r,a}$ on $A$ itself over the successive
extensions of $\ell$-power degree. It suffices to test one
choice of the two summands and of the splittings per pair of
surviving indices at each step. For the original set $J$ of
distinct indices this takes at most
$\sum_{r,a\in J,\ r>a}a$ tests.
\end{prop}
\begin{proof}
For $m_j$ odd choose one occupied copy $d$ at index $j$ and
reduce $e_d$ by one in each translate. Multiply $E_j$ by the
even class $w$ for this smaller multidegree. We verify that
the map to $B(\mathbf e)$ so obtained is invertible modulo
maps through free modules over the cyclic quotient $G_j$ of
order $\ell^j$. On restriction to its subgroup $H$ of order
$\ell$ this follows from Lemma~7.1~\cite{series2}. In each
translate all final exterior degrees are less than $\ell$,
and we multiply by a product representing the unit in that
quotient, up to a permutation of tensor factors.

For clarity, let $f:X\to Y$ be this multiplication and
adjoin to it the embedding
$i:X\to R[G_j]\otimes_R X$ given by
$x\mapsto\sum_g g\otimes x$, with diagonal action on the
target. It has an $R$-linear retraction. The cokernel $D'$
of $(f,i)$ is free over $R$ and is free over $R[H]$ as
follows. Both $X,Y$ restrict to $S$ plus free modules.
The component $S\to S$ of $f$ is an isomorphism since
$\operatorname{End}_H(S)=R[\zeta_\ell]$ is local and the
ideal of maps through free modules is proper. Eliminate
this component by row and column operations. The remaining
inclusion is between free $R[H]$-modules with $R$-free
cokernel. It splits by the retraction argument in
Lemma~\ref{cyc24:lift}, so its cokernel is projective
and hence free over the local ring $R[H]$. The lemma now
makes $D'$ free over $R[G_j]$. Splitting the sequence proves
the assertion about $f$. All discarded maps still give zero
on $\Lambda$ after inflation and tensoring by other factors,
by the induced module calculation above.

Consequently each odd index can be replaced in the
calculation by $I_{\ell^j}$, and each even one by the unit.
Apply Lemma~\ref{cyc24:remove} to the two largest remaining
indices, the other factors acting through the smaller
of these two quotients. Iterate. A single augmentation
ideal has no invariants, whereas the unit contributes
$\kappa$. For even $b$ the number of occupied permutation
orbits is even in even total degree. Undoing the reductions
gives exactly the asserted products. In the case of a
single pair of indices with one entry per translate,
$\gamma_{r,a}$ generates a one-dimensional quotient.
Changing the splittings only changes this generator by
a unit and a transfer.

Finally use induction on the normalized group as in
Theorem~\ref{cyc24:main}. Only the residual generators need
to be tested at each step. Two distinct indices
already occur together on a single copy. Their class on $A$
can be transported to the chosen summands on any power.
Indeed a map on first cohomology carrying one source summand
to the indicated target and killing its complement commutes
with Frobenius. By Tate's homomorphism theorem it is a limit
of pullbacks of actual homomorphisms, obtained by approximating
each $\Z_\ell$ coefficient by integers. Its exterior powers
therefore preserve algebraicity by the closedness used in
Section~5~\cite{series2}. This applies also to two summands
in the same target copy. Extensions of degree prime to
$\ell$ preserve the invariant lattice when the action has
$\ell$-power order, so the tower indicated in the statement
suffices. After $v$ steps a pair $r>a$ has survived as
$r-v,a-v$ precisely when $v<a$. This gives the stated
bound. Necessity follows by taking the first power over the
same fields.
\end{proof}

For instance the first mixed class for $\ell=3$ and indices
$2,1$ has degree four. On $D_2\oplus D_1$ its multidegree
cannot be obtained by multiplying invariant divisors, even
modulo proper transfers. A fixed multidegree of a divisor
cannot occupy every one of the three translates in $D_2$.
A nonfixed orbit contribution is a transfer, and transfers
form an ideal among invariants by the projection formula.
This is a generation obstruction. The weighted surface below addresses the algebraicity of $\gamma_{2,1}$.

\section{Composition and restriction of mixed tests}\label{mix25:sec}
The number of classes in Proposition~\ref{cyc24:mixed}
grows with the distances down a tower of finite fields.
We use two operations to eliminate that dependence.
Contraction composes two classes through an intermediate
index. Restriction followed by integration lowers both
indices at once. Both procedures must preserve a generator
integrally. A factor of $\ell$ would erase the information
needed for descent.

\subsection{The integral contraction}
Retain the notation of Section~\ref{cyc24:sec}. For each
power $n>1$ of $\ell$ write $P_n=R[C_n]$ for the group
ring, $s_n$ for the compatible generator of the cyclic
quotient, $N_n=\sum_{i=0}^{n-1}s_n^i$ and
$V_n=P_n/RN_n$. The coefficient pairing identifies
$I_n^\vee$ with $V_n$. Write
\[
    J_n:V_n\xrightarrow{\sim} I_n,\qquad
    \bar x\longmapsto (s_n-1)x .
\]
For $h\mid n$ with $h>1$ the quotient induces
$q_{n,h}:V_n\to V_h$, since $N_n$ maps to $(n/h)N_h$.
As a tensor in $\operatorname{Hom}_R(I_n^\vee,I_h)$ the
class $C_{n,h}$ is precisely $J_h q_{n,h}$. This follows
by evaluating its first factor against each coordinate
functional in $P_n$.

Call a map of $C_h$-lattices a stable isomorphism if it is
invertible modulo maps through free $P_h$-modules. On $V_h$
such an endomorphism is multiplication by a unit of $V_h$.
Indeed its equivariant endomorphism ring is $V_h$, a local
ring with maximal ideal generated by $\ell$ and $s_h-1$,
as is seen by reduction modulo $\ell$. The maps through
free modules form a proper ideal. Otherwise $V_h$ would be
projective over the local ring $P_h$ and free, contrary
to its $R$-rank $h-1$. Thus a stable inverse gives a unit
already before passage to the quotient.

\begin{lem}[Pairing the intermediate copy]\label{mix25:pair}
Put $h=\ell^j$, $t=h/\ell$. On a single copy of $D_j$ the
pairing of two copies of $E_j$ by exterior multiplication
against an algebraic class of degree $(\ell-3)t$ induces a
stable isomorphism $I_h\to I_h^\vee$ on the chosen summands.
\end{lem}
\begin{proof}
Work after the prime-to-$\ell$ enlargement used in
Theorem~\ref{cyc24:main}. Take the even class $w$ of
Proposition~\ref{cyc24:constant} with degree $\ell-3$
in every translate, taking $w=1$ for $\ell=3$.
Multiplication by $w$ maps $E_j$ to the constant component
of degree $\ell-2$ per translate and is a stable isomorphism
by the multiplication argument of
Proposition~\ref{cyc24:mixed}. The latter component is
perfectly dual to $E_j$ by exterior multiplication into the
determinant of $D_j$. This determinant has trivial action.
Choose a generator to identify it with $R$. Restricting to
the split $I_h$ on both sides discards only free summands,
also on taking duals. The class $w$ is algebraic by the
norm construction of Theorem~\ref{cyc24:main}.
\end{proof}

We detail how to integrate in this argument. On a product of
varieties with the stated decomposition, maps between chosen
copies of $D_j$ and projections killing their complements can
be applied on first cohomology, contravariantly, by Tate's
theorem and closedness as in Proposition~\ref{cyc24:mixed}.
This includes sending two distinct summands to two different
factors of a product. To contract a common summand, send both
copies of it to the same summand on an auxiliary copy of the
variety and keep the two outer summands on the target.
Multiply the two pulled-back classes and $w$, filling every
unused summand of the auxiliary copy to its top degree.
The required complementary volume is algebraic. For each
unused cyclotomic summand take the even class of degree
$\ell-1$ per translate. All permutation orbits on the
auxiliary copy occur in pairs since its rank is even and
each cyclotomic rank is even. Use
Proposition~6.3~\cite{series2} for their volumes.
Push forward over the auxiliary copy. The integral of a
basis volume is a unit by integral Poincar\'e duality.
All twists in these operations are half the even degrees
of the cycle classes, and integration subtracts the
dimension of the auxiliary variety from the twist.

\begin{prop}[Transitivity of the tests]\label{mix25:compose}
Let $r>j>a\ge1$. Algebraicity of $\gamma_{r,j}$ and
$\gamma_{j,a}$ implies algebraicity of $\gamma_{r,a}$ for
the same choices of outer splittings, using a common
splitting at $j$.
\end{prop}
\begin{proof}
Set $n=\ell^r$, $h=\ell^j$, $m=\ell^a$.
Let $B:I_h\to V_h$ be the pairing of
Lemma~\ref{mix25:pair}. The contracted tensor, up to an
orientation sign and a unit of $R$, has map
\[
       J_m q_{h,m} B J_h q_{n,h}
        =J_m\,q_{h,m}(b)\,q_{n,m},
        \qquad B J_h=b\in V_h^\times .
\]
Here an element between maps denotes multiplication. To
obtain exactly $J_m q_{n,m}$ one can correct the middle
pairing before contraction. In fact the action of $s_h$
on $E_j$ comes from applying $s_h$ on each entry of $D_j$.
Each power of this action on the first intermediate
summand is thus available by the pullbacks just described.
Write $b^{-1}$ as an $R$-linear combination of powers of
$s_h$ and sum the corresponding classes, acting on the
first intermediate tensor before integrating. Since $J_h$
is equivariant this replaces $B J_h$ by the identity.
The remaining scalar is invertible. This procedure uses
linear combinations of exterior powers of maps, with no
assumption that the exterior power of a sum is additive.
\end{proof}

\subsection{Restriction without losing the generator}
An arbitrary representative modulo transfers need not
restrict to a useful class. We restrict the specified
tensor itself. For $b=\ell^v$ and $n=\ell^r$, $r>v$, write
$n'=n/b$. On passage to the subgroup generated by $s_n^b$
the $b$ cosets give $P_n=P_{n'}^{\,b}$. Use as new first
basis vector the sum of the $b$ generators and keep all
except the first of the old generators. The norm relation
is now confined to the first component, giving
\[
                 V_n=V_{n'}\oplus P_{n'}^{\,b-1}.
\]
For $h=\ell^a$ with $r>a>v$, use the same cosets in $P_h$
and put $h'=h/b$. Then $q_{n,h}$ is block diagonal, with
first block $q_{n',h'}$ and the remaining blocks ordinary
group ring projections. In particular no division by $b$
has been used.

\begin{lem}[Lowering two indices]\label{mix25:lower}
Suppose $\gamma_{r,a}$ is algebraic. Over the extension
of degree $b=\ell^v$, $0\le v<a$, there is an algebraic
class in $E_{r-v}\otimes E_{a-v}$ with nonzero image in
$\Lambda$ for the smaller group. It can be placed on any
specified pair of these summands over that field.
\end{lem}
\begin{proof}
Under restriction the translates of $S$ split by their
indices modulo $b$. Thus the old $E_j$, for $j=r,a$,
becomes $E_{j-v}^{\otimes b}$ on the $b$ resulting
cyclotomic copies, up to the fixed sign of reordering.
Keep the first copy and denote the product of the other
$b-1$ factors by $Y$. On those remaining copies choose the
even class of Proposition~\ref{cyc24:constant} of degree
$\ell-2$ in every translate of each copy. This is possible
since $b-1$ is even. Pairing with this class gives a stable
isomorphism $Y\to R$ over the quotient of order $\ell^{j-v}$.
Indeed the complementary multidegree identifies with
$Y^\vee$ by the perfect exterior pairing, and the chosen
class spans a split line with free complement there.
The empty product gives the identity when $b=1$.

Send the retained copies to the target by maps on first
cohomology, and the other copies to an auxiliary factor
where these two pairings are performed. Complete the
auxiliary volume and integrate as above. These are
operations on algebraic classes. The resulting maps
\[
     F_j:\operatorname{Res} I_{\ell^j}
                \longrightarrow E_{j-v}
\]
on the two inputs are stable isomorphisms for their
respective quotients. Indeed the initial split inclusions
have free complement even after restriction, and tensoring
with a lattice preserves maps through free modules.
No algebraic projector onto an augmentation ideal is needed.

To compute the resulting tensor, project each $E_{j-v}$
onto its augmentation summand just for this calculation,
writing $f_j$ for the projection composed with $F_j$.
Its map is
\[
              f_a J_h q_{n,h} f_r^\vee:V_{n'}\to I_{h'} .
\]
In the coset bases the first component of $f_r^\vee$
and the first restriction of $J_{h'}^{-1} f_a J_h$ are
stable automorphisms of $V_{n'}$ and $V_{h'}$ respectively.
They are units by the local ring argument above.
The remaining blocks factor through free modules over
$P_{n'}$ and give transfers, since a map through a regular
lattice corresponds to an invariant tensor factoring
through a norm. Explicitly one can insert the identity
$\sum_g g^\vee\otimes g$ of the regular lattice, a norm,
between the two equivariant maps. Consequently the class
modulo transfers is obtained from $C_{n',h'}$ by equivariant
automorphisms. It is nonzero by Lemma~\ref{cyc24:remove}.
The omitted free factors of $E_{j-v}$ likewise contribute
only transfers by Section~\ref{cyc24:sec}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mix25:main}]
Work first over the field of the decomposition, adjoining
$\mathbb F_{Q^4}$ if necessary. This extra degree is prime
to $\ell$. One may use the original cyclic generator for
the calculations, since replacing it by a prime-to-$\ell$
power preserves its group, its subgroups and the invariant
lattices. Equivariant maps between copies still commute
with normalized Frobenius. Take the same choices for a
given index in all tests. Proposition~\ref{mix25:compose}
then gives the actual tensors for every pair of indices,
by induction on the number of intervening indices.
If different copies were used they may first be identified
by the pullbacks on first cohomology.

At each extension of $\ell$-power degree,
Lemma~\ref{mix25:lower} gives a representative of every
surviving pair generator modulo transfers. Apply the
induction on the order of normalized Frobenius in
Proposition~\ref{cyc24:mixed}. At the inductive step all
transfers in the current degree are algebraic by the
result for the proper subgroup. Each representative now
suffices since the quotient for its pair is one-dimensional
and transfers form an ideal among invariants. This proves
the assertion on all powers. Additional prime-to-$\ell$
extensions preserve the invariant lattices, and divided
trace descends along the initial prime-to-$\ell$ extension.
Necessity follows by taking the first power over $K$.

For the uniform assertion take the product of the varieties
of Example~\ref{cyc24:real} for all indices $1,\ldots,N$,
replacing $p$ as the scale of the roots by $\sqrt{|K|}$.
The local degree at $p$ is unchanged and the slope remains
$1/2$, so the same multiplicities suffice. The $N-1$ tests
give all classes on this product. Transport any chosen pair
to the target by the maps on first cohomology used above
and apply the first assertion to the target.
\end{proof}

For indices $1,\ldots,N$, the old count
$\binom{N+1}{3}$ is thus replaced by $N-1$. For the two
indices $r>a$ the count drops from $a$ to one. This is an
upper bound on the number of tests, with no assertion of
minimality. In particular the degree-four test for
$\ell=3$ and indices $2,1$ is still required by this method.
Restriction lowers the indices over a larger field and does
not give the lower-index classes over the original field.

\subsection{An unconditional range without splitting off the fixed part}
The same calculation also handles an integral extension that
is invisible in the rational decomposition. Write
\[
    W_j=R[x]/\bigl((x-1)\Phi_{\ell^j}(x)\bigr),
       \qquad j\ge2 ,
\]
with normalized Frobenius acting by $x$. Its rationalization
is the sum of a fixed line and a cyclotomic space. Separating
them integrally can cost a factor of $\ell$.

\begin{prop}[Glued fixed lines]\label{mix25:glue}
Allow arbitrary copies of the $W_j$ in addition to all the
summands of Theorem~\ref{cyc24:main}. The integral cycle map
there is surjective for $2c<\ell$ on all powers over all
finite extensions. In particular this conclusion requires
no integral decomposition hypothesis if the normalized
eigenvalues over $K$ have orders in $\{1,\ell^j\}$ for a
single $j\ge1$.
\end{prop}
\begin{proof}
First we explain the last assertion and stability under
restriction. For $n=\ell^j$ the evaluations at $1$ and
$\zeta_n$ identify the order defining $W_j$ with
\[
   \{(u,y)\in R\oplus D_j:\ u\bmod\ell
                 =y\bmod(\zeta_n-1)\}.
\]
Indeed the sum of the two polynomial ideals has quotient
$\kappa$, and their intersection is their product by monic
division. For any lattice with these two rational orders
project it onto the two rational summands, writing $U_0$
and $U_1$ for its images. They are free over $R$ and $D_j$
respectively. In $U_0\oplus U_1$ the lattice contains
$\ell U_0\oplus(\zeta_n-1)U_1$ by the displayed order.
Modulo this submodule it is a subspace projecting onto
both factors. After taking out the two intersections with
the coordinate spaces, this subspace is the graph of an
isomorphism of the two quotients. Adapt bases and lift
them over the two local rings. The graph coordinates give
copies of $W_j$, and the other coordinates give fixed and
cyclotomic copies. For $j=1$ the same order is the regular
module. This proves the classification needed here.

For $b=\ell^v$ with $v<j$ use the basis
$1,\zeta_n^i-1$ for $1\le i<b$ of $D_j$ over $D_{j-v}$.
Only the first coordinate enters the residue condition.
Consequently restriction gives one copy of the corresponding
order for $j-v$ and $b-1$ copies of $D_{j-v}$. For $v\ge j$
the action becomes trivial. A further power prime to $\ell$
just changes the primitive root. Hence we can induct on
the group order for every power, treating transfers as in
Theorem~\ref{cyc24:main}.

To compute modulo transfers, identify maps whose difference
factors through a finite sum of lattices induced from proper
subgroups. These maps form a tensor ideal by the tensor
identity for induction. They vanish on $\Lambda$ since
invariants of an induced module are transfers from its
defining subgroup. This quotient also kills free modules
inflated from every nontrivial quotient group.

For $n=\ell^j$, $t=n/\ell>1$, mapping $1$ to $s_t-1$
gives an exact sequence
\[
              0\longrightarrow W_j\longrightarrow
                 P_n\longrightarrow I_t\longrightarrow0 .
\]
Indeed the kernel is generated by $1+x+\cdots+x^{t-1}$
in $P_n$, with annihilator generated by
$(x-1)\Phi_n(x)$. Compare with the augmentation sequence
for $P_n$ tensored by $I_t$. The two middle terms are
free over $P_n$, so taking their fiber product as in
Lemma~7.1~\cite{series2} gives a stable isomorphism
\[
                        W_j\simeq I_n\otimes I_t .
\]
For any nontrivial order $h$ that is a power of $\ell$,
the same fiber product argument as in that lemma gives
$I_h^{\otimes 2}\simeq R$ modulo free $P_h$-modules.
The flip is $-1$. Indeed the endomorphism ring of the
unit is now $R/hR$, and an involutive scalar is $1$ or
$-1$ since $\ell$ is odd. Ordinary trace modulo $\ell$
selects $-1$ as in that lemma. These identities remain
valid after inflation in the quotient by induced modules.
Thus $W_j^{\otimes 2}$ is the unit there, with positive
flip since the two negative signs multiply. The inverse
isomorphism from $R$ is represented by an actual invariant
in $W_j\otimes W_j$, so in two distinct copies it is
algebraic by the divisor theorem.

At total degree less than $\ell$ all exterior powers are
summands of tensor powers by the normalized alternator.
It follows from the positive flip that a single $W_j$
contributes only degrees zero and one in this quotient.
The same is true of a fixed line. Nontrivial regular
orbits, and $D_j$ for $j>1$, contribute only degree zero
since they are induced from proper subgroups. For $D_j$
use its translates of $S$. The remaining $D_1$ factors
reduce by Lemma~7.1~\cite{series2} to the unit or to $I_\ell$,
using divisor pairs whenever possible.

Pair equal $W_j$ entries using the preceding degree-two
isomorphisms. For each remaining singleton, in decreasing
order of $j$, the other unprocessed factors form a lattice
$L$ acting through the quotient of order $t$. Tensoring
with a primitive fixed vector of $W_j$ induces
\[
            \Lambda_{C_t}(L)\xrightarrow{\sim}
                  \Lambda_{C_n}(W_j\otimes L).
\]
Indeed choose a representative
$I_n\otimes I_t\to W_j$ of the stable isomorphism above
and apply Lemma~\ref{cyc24:remove}. The image of $C_{n,t}$
generates $\Lambda_{C_n}(W_j)$, so it is a unit multiple
of a primitive fixed vector. Here the fixed line is
unchanged on the maximal subgroup because $j>1$.
Inflation to the actual group preserves the calculation.

A leftover $I_\ell$ has no invariants. Otherwise the
singletons and fixed entries occur in even total number,
and their primitive vectors can be paired arbitrarily.
Each pair is an invariant divisor class. Their product
and the previous divisor pairs therefore give the required
generator modulo transfers. Induction supplies the transfers
themselves, with the trivial group as in
Theorem~\ref{cyc24:main}. Divided trace returns to the
original field.
\end{proof}

A nonsplit lattice can already change the integral calculation in codimension two.

\begin{ex}[A nonsplit family in codimension two]\label{mix25:example}
Take $\ell\ge5$, $j\ge2$ and $K=\mathbb F_{p^2}$.
Multiply the variety of Example~\ref{cyc24:real} by a
supersingular elliptic curve with Frobenius $p$ over $K$
(the real root $p$ has multiplicity two). In
$R^2\oplus D_j^\mu$ impose the single residue condition
above on the first fixed coordinate and first cyclotomic
copy. This stable sublattice of index $\ell$ occurs as the
pullback of first cohomology from a quotient of the product.
Indeed its reduction inside cohomology modulo $\ell$ has
annihilator a Galois-stable line in the $\ell$-torsion,
by duality with the Tate module. Quotient by that subgroup.
Pullback annihilates the line modulo $\ell$ and its image
has index $\ell$ by the degree of the isogeny, giving equality.

The resulting lattice has summands $R,W_j,D_j^{\mu-1}$,
where the exponent indicates the number of copies.
Its fixed lattice and the lattice in the rational
cyclotomic component together have index $\ell$. A
nontrivial permutation summand would introduce eigenvalues
of order $\ell$, which are absent. Thus the earlier split
hypothesis fails, even after a prime-to-$\ell$ extension.
Proposition~\ref{mix25:glue} gives integral surjectivity
in codimension two on every power over every finite
extension of this example.
\end{ex}

\section{A weighted surface for the first mixed class at three}\label{mix26:sec}
We construct a cycle that survives the transfer quotient in
Proposition~\ref{cyc24:mixed}. Three of the curves in the
construction have exponent nine and one has exponent three.
The unequal exponents allow the required tensor to be invariant
under a common scaling as well as under twisted Frobenius.
First we give the integral geometric argument producing all
tensors satisfying these two conditions.

\subsection{The four curves and the quotient by common scaling}
Suppose $p\equiv2\pmod3$. We work over a field $K$ of size
$q=p^{2h}$ with $h$ even. An extra quadratic extension can
always be removed by divided trace at three. Write $h=2^e h_0$
with $h_0$ odd and put $Q=p^{3h_0}$. Then $9\mid Q+1$ and
$\mathbb F_{Q^2}\subset K_3$, where $K_3/K$ has degree three.
Choose $0\ne\eta\in\mathbb F_{p^2}$ with $\eta^p=-\eta$.
For $m=3,9$ let $C_m$ be the smooth completion of
\[
                 y^Q-y=\eta x^m .
\]
This curve has a unique point over infinity, since $m$
is prime to $p$. It is a quotient of the Hermitian curve of
Section~6~\cite{series2} via the power $(Q+1)/m$ in the
$x$ coordinate, with $Q$ as chosen here. In particular its
geometric Frobenius over $\mathbb F_{Q^2}$ on rational first
cohomology is $-Q$. The pullback proving this is injective
over the fraction field by push-pull. Thus the identity holds
also on the integral lattice. The normalized Frobenius
$\nu=F_K/p^h$ on its first cohomology has cube one since
$[K_3:\mathbb F_{Q^2}]=2^e$ is even.

Let $W$ be the ring of integers of a finite unramified extension
of $\Q_3$ containing the $p$-th roots of unity. Fix a nontrivial
character $\psi$ of $\mathbb F_Q$ obtained by absolute trace
from $\mathbb F_p$. Use the $\psi$-part for translation in
$y$. The projector with denominator $Q$ is defined over $K$
as a correspondence with $W$ coefficients since $\psi$ is
Frobenius invariant. On the affine $x$-line this part of the
direct image for the cover is a rank-one Artin--Schreier
sheaf, written $\mathcal L(\eta x^m)$. We use a consistent
character convention, so tensor products correspond to sums
of the arguments. Write $V_m$ for the $\psi$-part in
$H^1(\bar C_m,W)$. The same summand of cohomology of the
affine curve equals $V_m$ in degree one and vanishes in
all other degrees, by localization at the unique fixed point.

\begin{lem}[An integral scaling module]\label{mix26:module}
Under $x\mapsto\xi x$ with $\xi$ a primitive $m$-th root
the lattice $V_m$ is isomorphic to the augmentation ideal
$I_m$ over $W$.
\end{lem}
\begin{proof}
The genus of $C_m$ is $(Q-1)(m-1)/2$ by the
Artin--Schreier genus formula. All nontrivial translation
characters occur with equal multiplicity, by scaling $y$
by an element of $\mathbb F_Q^\times$ and $x$ by an
$m$-th root of that element. The trivial part vanishes
by the quotient onto the line. Thus $V_m$ is free of
rank $m-1$. Removing $x=0$ gives a degree-one cohomology
module $B$ which is an extension of a trivial scaling line
by $V_m$, by purity. Formation of these free modules
commutes with reduction modulo three by the same localization
sequence. Over $\mathbb G_m$ the cover $x\mapsto x^m$
is finite \'etale. The Cartan--Leray sequence identifies
the scaling invariants of $B/3B$ with first cohomology on
the base with the sheaf $\mathcal L(\eta x)$ reduced
modulo three. Indeed degree zero vanishes on the cover.
The latter first cohomology has dimension one by removing
the origin from the affine line, since a nonconstant
linear Artin--Schreier sheaf has zero cohomology on the
line. This vanishing also follows directly by taking
the nontrivial translation part of the affine line cover.
The cyclic $3$-group therefore acts by a single Jordan
block of length $m$ on $B/3B$. Lifting a cyclic generator
gives $B\simeq W[G_m]$ by Nakayama and equality
of ranks, where $G_m$ denotes the cyclic scaling group.
The kernel of the surjection onto a trivial line
is its augmentation ideal.
\end{proof}

Consider the product of one $C_3$ and three $C_9$'s, with
a descent datum over $K$ allowed to permute the last three
curves cyclically and multiply the $x$ coordinates by roots
of unity of the respective orders. We always mean a twist
of the ordinary Frobenius datum by such automorphisms.
These are effective twists. The group of automorphisms in
question is finite and stable under Galois, and a chosen
value at the procyclic generator defines a continuous
cocycle by taking a power on which both the action and the
cocycle are trivial. Put $f=x_0^3+x_1^9+x_2^9+x_3^9$.
The scaling group $\mu_9$ acts with weights $(3,1,1,1)$.

\begin{prop}[Integral descent from a weighted surface]\label{mix26:cone}
Every tensor in
\[
               (V_3\otimes V_9^{\otimes3})(2)
\]
fixed by the scaling group and the twisted Frobenius has a
cycle representative over $K$ on the twisted product with
coefficients in $W$.
\end{prop}
\begin{proof}
We work first over the algebraic closure and keep all maps
equivariant for the specified descent. Put
$U=\mathbb A^4\setminus\{x_1=x_2=x_3=0\}$. The complement
has codimension three, so restriction in degrees at most
four with the sheaf $\mathcal L(\eta f)$ is an isomorphism
by purity. On affine four-space the cohomology is concentrated
in degree four, where it is the indicated tensor before
twisting, by the preceding curve calculation and K\"unneth.
The action of $\mu_9$ on $U$ is free. For $Z=U/\mu_9$
the sheaf descends by the polynomial $f$. Cartan--Leray gives
\[
             H^4(Z,\mathcal L(\eta f)(2))
         \simeq H^4(U,\mathcal L(\eta f)(2))^{\mu_9}.
\]
All smaller rows vanish, so this needs no averaging. One
may apply the argument with finite coefficients first and
take inverse limits, since the cohomology groups are finite
at each finite level and the same vanishing holds there.

Let $P$ be the open in $\mathbb P(3,1,1,1)$ obtained by
deleting the point where the last three coordinates vanish.
This is the total space of a line bundle on $\mathbb P^2$.
The open $Z$ is the complement of the zero section in the
line bundle $B=\mathcal O_P(-9)$. Indeed one divides the
nonzero weighted frame by the ninth roots by taking its
ninth tensor power. In a local trivialization the descended
function on $B$ is $t f_P$, with fiber coordinate $t$ and
$f_P$ the local equation of the surface $S$ cut out by $f$
in $P$. This surface is smooth by the partial derivatives
and projective since it misses the deleted point.

On $B$ away from the preimage of $S$ the sheaf
$\mathcal L(\eta t f_P)$ has zero cohomology. In fact $f_P$
trivializes the line bundle there and the function becomes
the affine coordinate, so K\"unneth applies. Purity at
the inverse image of $S$ and homotopy invariance now give
a Gysin isomorphism
\[
       H^2(S,W(1))\xrightarrow{\sim}
            H^4(B,\mathcal L(\eta t f_P)(2)).
\]
On the zero locus we use the trivialization of the character
sheaf at zero provided by $y=0$. Deleting the zero section
of $B$ yields a surjection onto the group for $Z$, since
$H^3(P,W(1))=0$. Its kernel is an image of $H^2(P,W(1))$,
a trivial Frobenius line generated by the hyperplane
class on the base. The same equations hold with all the
indicated twists of descent.

The group $H^2(S,W(1))$ is generated by geometric divisors
and its Frobenius has finite order. Indeed the Fermat surface
of degree nine maps onto $S$ by cubing the first coordinate.
That surface is unirational by Shioda--Katsura
\cite[Theorem~II]{fer21:sk}, since $Q\equiv-1\bmod9$.
Resolving a dominant rational map from the plane and using
push-pull over the fraction field gives rational generation
by divisors. The geometric Kummer sequence upgrades this to
integral generation since the Tate module of the Brauer
group is torsion-free. For precision, any torsion in
$H^2(S,W(1))$ maps into the kernel above, as the target for
$Z$ is free. The image of $H^2(P,W(1))$ has rank one:
the zero-section class multiplied by the pullback of the
hyperplane is nonzero, since restriction back to the zero
section is $-9$ times the square of the hyperplane by
self-intersection. It is therefore a free line, so the
source has no torsion. In particular an invariant in the
quotient lifts to an invariant in $H^2(S,W(1))$. The
difference between a lift and its Frobenius translate is
in this fixed free line, and summing over a period kills
the difference. Invariant divisor classes are represented
over $K$ on the twist by Lang's theorem and the vanishing
of the Brauer group of the finite field. Here the integral
N\'eron--Severi group is tensored with $W$, and taking
invariants commutes with that flat extension.

Finally the Gysin construction on such a divisor is algebraic
on the curves. Pull it up the line bundle over $S$, remove
the zero section, and pull back along $U\to Z$. Over this
cone in the $x$ coordinates impose the four curve equations
and $\sum_{i=0}^3 y_i=0$. The last equation picks a component
condition of the finite \'etale cover since $f=0$. Project
to the chosen character in each variable. On the sheets the
indicator of the sum-zero condition has coefficient $1/Q$
at the common character by finite Fourier inversion. Thus
it represents the Gysin class up to a unit of $W$. The
condition and the product of the projectors descend for the
twisted datum. Take closure on the complete twisted product
and apply the same projectors. Removing points at infinity
does not change the simultaneous character component, and
the excised coordinate axis had codimension three. This
proves the assertion.
\end{proof}

\subsection{A common invariant with primitive mixed projection}
Take a primitive ninth root $\xi$ for the common scaling.
Use the generator $\xi^3$ on the first variable. Since
$q\equiv1\bmod3$, the action of $\nu$ on $V_3$ commutes
with the scaling. By Lemma~\ref{mix26:module} this lattice
is a rank-one module over $W[\zeta_3]$. Its commuting
operator $\nu$ of cube one is therefore a power of the
scaling generator. By a twist in this variable we can and
do arrange that the normalized action is the generator
itself.

For the remaining three variables use the cyclic permutation
and a scaling by $\xi^3$ on crossing back from the last to
the first, with the directions chosen on cohomology. Identify
the three lattices with the first one by carrying its basis
forward by $\nu$ and $\nu^2$, respectively. Since
$\nu^3=1$, going around the cycle acts by the cube of
the ninth-root generator. In these coordinates common
scaling acts on the last three factors by the generator,
its $d$-th power and its $d^2$-th power, where
$d\in\{1,4,7\}$ by Frobenius conjugation modulo nine.
The permutation of three odd entries has positive sign.
On the four entries the twist by two cancels the four
normalizing factors.

Concretely write the tensor of augmentation ideals as
arrays in permutation coordinates
\[
 (a,i,j,k)\in(\Z/3)\times(\Z/9)^3
\]
with zero sums along every axis. The letters $i,j,k$ in
this calculation denote indices only. Twisted Frobenius
$s$ and common scaling $z$ permute indices by
\[
 \begin{split}
 s(a,i,j,k)&=(a+1,k+3,i,j),\\
 z(a,i,j,k)&=(a+1,i+1,j+d,k+d^2).
 \end{split}
\]
On the last three slots project $I_9$ to $I_3$ by the
linear map on permutation coordinates
$i\mapsto\lfloor i/3\rfloor$ with representatives
$0,\ldots,8$. It sends a sum to the corresponding sum,
preserves augmentation, and intertwines addition by
three with addition by one. Denote this projection by $P_0$.
On the target $I_3^{\otimes4}$ the operator $s$ thus acts by
\[
                    (a,i,j,k)\longmapsto(a+1,k+1,i,j).
\]

\begin{lem}[A certificate of mixed projection]\label{mix26:array}
For each $d$ there is an integral array fixed by $s$ and
$z$ whose projection under $1\otimes P_0^{\otimes3}$ is
nonzero modulo transfers for the cyclic action generated by
$s$.
\end{lem}
\begin{proof}
Let $u_d(a,j,k)$ be given by the following table. A string
$ajk$ contributes the indicated sign and all omitted entries
are zero.
\begin{center}\small
\begin{tabular}{ccl}
\toprule
$d$ & Sign & Strings\\
\midrule
1 & $+$ & 005 012 024 115 146 151 204 211 222 245 256\\
  & $-$ & 004 015 022 111 145 156 205 212 224 246 251\\
4 & $+$ & 006 058 067 100 114 186 208 210 257 266 284\\
  & $-$ & 008 057 066 106 110 184 200 214 258 267 286\\
7 & $+$ & 013 027 075 115 123 134 152 177 235 254 272\\
  & $-$ & 015 023 077 113 127 135 154 172 234 252 275\\
\bottomrule
\end{tabular}
\end{center}
Set
\[
          T_d(a,i,j,k)=u_d(a-i,j-di,k-d^2 i).
\]
It is $z$-fixed by construction. Here are the finite
checks of the table, with all indices reduced in their
respective groups. In the slice $i=0$ write $(a,j,k)$
for its coordinates. The permutation induced by $s$
followed by return to this slice is
\[
       (a,j,k)\longmapsto
       (a+1-k-3,-d(k+3),j-d^2(k+3)).
\]
It permutes each row of strings for the given $d$ with
signs preserved. This suffices since $s$ normalizes
$\langle z\rangle$. In each table pair, deleting any one
digit gives equal multisets for the two signs. The multisets
of pairs $(j-da,k-d^2 a)$ with $a$ lifted in all three
ways modulo nine are also equal: equivalently compare
$(j-da\bmod3,k-dj\bmod9)$ for the two rows. These four
checks give zero sums along $a,j,k,i$, respectively.

For the transfer test, any $s^3$-fixed array in
$I_3^{\otimes4}$ has the form $B(a,i+j+k)$ with zero
row and column sums. Indeed in characteristic zero each
of the last three characters is $1$ or $-1$ in additive
notation modulo three, and their sum vanishes precisely
when all three agree. Dependence only on the sum then
holds for the integral coefficients as well. An $s$-fixed
array is consequently $F(a-i-j-k)$, where the three
values of $F$ sum to zero. For a transfer its values are
the three diagonal sums of $B$. Modulo three the difference
$F(1)-F(2)$ is
$\sum_{a,b}(a-b)B(a,b)=0$, so all three values coincide
modulo three. For our arrays compute the three values by
\[
 F(a)=\sum_{i,j,k=0}^2 u_d(a-i,j-di,k-d^2i).
\]
They are $(1,-1,0)$ for $d=1,4$ and $(2,0,-2)$ for
$d=7$. This proves the lemma.
\end{proof}

\subsection{Transport to the cyclotomic summands}
It remains to pass from the four curves to the abelian variety.
In particular a projection on the tensor lattice alone would
not establish the required algebraicity.

\begin{proof}[Proof of Theorem~\ref{mix26:main}]
Over the field of the stated decomposition choose one
$D_1$ and one $D_2$, and extend by degree prime to three
as needed for the construction and for
Section~\ref{cyc24:sec}. Keep the notation $K$ for this
field. Write $D_2=S_0\oplus sS_0\oplus s^2 S_0$, where
$s$ denotes the normalized Frobenius and $s^3$ acts on
$S_0$ as on $I_3$. These are the translates used in
defining $E_2$ in Proposition~\ref{cyc24:mixed}. After
extension to $W$, identify $D_1$ with the first $I_3$
of Lemma~\ref{mix26:array} and $S_0$ with the second one.
The product of the three remaining twisted curve factors
is the Weil restriction of a curve over $K_3$, since
the descent permutes them transitively and restricts on
the initial factor to the third power of the datum.

On the initial curve the map $P_0$ to $S_0$ commutes
with the normalized third power, hence with Frobenius
over $K_3$. Extend it by zero on the other translation
characters. By the integral homomorphism theorem of Tate
\cite{fer21:tate} and the Jacobian construction in
Proposition~6.3~\cite{series2}, a divisor correspondence
over $K_3$ with $W$ coefficients induces this map on
degree one. Take the exterior product of its three
conjugates over $K$ on the Weil restrictions, as in
Lemma~6.2~\cite{series2}. This is a product of actual
correspondences with descent of the orbit sums. It sends
the three entries by $P_0$ into the three translates, in
the bases transported by normalized Frobenius. The factors
of $p^h$ cancel between input and output. On the first
curve use the analogous correspondence over $K$ to $D_1$.
Apply these correspondences to the class of
Proposition~\ref{mix26:cone} for $T_d$ and pull back
along the diagonals from the abelian variety. The
resulting wedge is the projected tensor of
Lemma~\ref{mix26:array} in $E_1\otimes E_2$, up to a
fixed ordering sign. No division by a factorial
occurs, since the three translates are distinct
direct summands.

In this multidegree the invariant quotient by transfers
is one-dimensional by Proposition~\ref{cyc24:mixed}.
By Lemma~\ref{mix26:array} the constructed class generates
it. All transfers needed here are algebraic: on restricting
to the index-three subgroup acting on these two summands
the remaining orders divide three. Apply the proof of
Theorem~E~\cite{series2} just on their exterior components.
It uses products of invariant pairs and transfers of
invariant classes over the next extension, where the two
summands become trivial for the normalized action. This
argument is unaffected by any other summands on the
variety. Thus $\gamma_{2,1}$ itself is algebraic. Faithful
flatness removes $W$ and divided trace removes any extra
prime-to-three extension. In the latter step the original
class is invariant, and replacing a cyclic generator by
a prime-to-three power leaves both the invariant lattice
and the subgroup of transfers unchanged.

For the assertion in all codimensions with indices at most
two use Theorem~\ref{mix25:main}. For the stated degree
range with any number of indices repeat the induction in
Theorem~\ref{cyc24:main}. An odd contribution at an index
$j\ge3$ requires at least nine occupied and nine omitted
positions. A second odd contribution would raise both
counts to at least ten. A single odd contribution gives
no invariants after the transfers have been accounted for.
Consequently the only pair that can be needed in this
range is $(2,1)$. The same reasoning holds over every
extension, using the indices over the current field.
The cycle just constructed supplies that pair, as required.
\end{proof}

The use of $p\equiv2\bmod3$ enters in the scalar action
obtained from the Hermitian curve. The argument does not
give this action at $p\equiv1\bmod3$. Also, higher pairs
have not been produced merely by solving the lowest test.
In particular restriction from a higher pair to the pair
constructed here does not reverse the field extension.

\begin{cor}[Small dimension and a fourfold in all powers]\label{mix26:four}
Suppose the hypotheses of Theorem~\ref{cyc24:main} hold
at three. If $\dim A\le7$, its integral conclusion at
three holds in all codimensions on every power over every
finite extension, for any $p\ne3$.

In particular take $p\equiv2\bmod3$, $k=\mathbb F_{p^2}$.
There is a product $A$ of an elliptic curve and a simple
abelian threefold over $k$ with Frobenius polynomial
\[
                p^8\Phi_3(T/p)\Phi_9(T/p).
\]
On this product the same conclusion holds simultaneously
for every coefficient prime different from $p$.
\end{cor}
\begin{proof}
A summand of index at least three would have rank at
least eighteen. Thus if $p\equiv2\bmod3$
the first assertion follows from Theorem~\ref{mix26:main}.
If $p\equiv1\bmod3$, a primitive normalized order $3^j$
has odd local degree at $p$, since the order of $p$
modulo $3^j$ divides $3^{j-1}$. Over the square field
of the decomposition the multiplicity of every such
cyclotomic polynomial is even by the slope-$1/2$ local
condition of Example~\ref{cyc24:real}. The simultaneous
presence of indices one and two would require rank at
least $2(2+6)=16$. With at most one index the conclusion
follows from Theorem~\ref{cyc24:main}.

For the displayed product use Example~\ref{cyc24:real}
at both indices. The local degrees are even, so the
two polynomials occur with multiplicity one. They are
irreducible and the integral lattice at three is
$D_1\oplus D_2$. For any other coefficient prime
$\lambda\ne p,3$, pass to an extension of degree dividing
nine on which normalized Frobenius is trivial. Integral
divisor classes then give the entire twisted second
cohomology by Tate's theorem for divisors and Kummer.
Their products generate every even degree by the exterior
algebra description of cohomology. Dividing the trace
by the extension degree descends any given invariant,
also after first replacing $k$ by any finite extension.
This includes $\lambda=2$ when $p$ is odd.
\end{proof}

\section{What products, transfers and multiplicative norms cannot generate}
\label{mixed27:sec}
A useful test for a proposed descent of mixed classes is whether
multiplying their conjugates preserves a generator. We compute
the entire space of generators left after allowing this operation.
All operations here are on exterior algebras. In particular, the
calculation applies even if the inputs available over
larger fields include every invariant class. Composition through
auxiliary factors followed by integration is a different operation.

\subsection{The space to be computed}
Fix an odd prime $\ell$, put $R=\mathbb Z_\ell$ and
$k_0=\mathbb F_\ell$, and let $G=\langle s\rangle$ be a nontrivial
cyclic group of order $\ell^N$. For $m\mid\ell^N$ let $P_m=R[C_m]$
be the regular lattice of the quotient of order $m$, inflated to
$G$, and let $I_m$ be its augmentation ideal. Write $s_m$ for the
image of $s$ in $C_m$. For $1\le j\le N$ put $t_j=\ell^{j-1}$
and $D_j=R[\zeta_{\ell^j}]$, with $s$ acting by multiplication
by the indicated root. Suppose
\[
 M=\bigoplus_{u=0}^{N}P_{\ell^u}^{\,c_u}
       \oplus\bigoplus_{j=1}^{N}D_j^{\,d_j}.
\]
All multiplicities are finite and may be zero.
For $H\le G$ let $B_H$ be the positive even part of
$(\bigwedge^* M)^H$. Write $\operatorname{Tr}_H^G$ for the sum
over coset representatives. For homogeneous $x\in B_H$ set
\[
  \mathcal N_H^G(x)=\prod_{g\in G/H}gx.
\]
Even degree makes this independent of order. This operation on
classes is the conjugate product associated with Weil transfer
followed by diagonal pullback. For the cycle construction see
\cite{kar27,kz27}. Our calculation only needs the
displayed formula. Define the graded vector space
\[
  Q_G(M)=B_G\Big/
   \left(B_G^2+\sum_{H<G}\operatorname{Tr}_H^G B_H+
       \sum_{H<G}\left\langle\mathcal N_H^G(x):
         x\in B_H\text{ homogeneous}\right\rangle_R\right).
\]
The trace image from the maximal subgroup contains $\ell$ times
every invariant class. A permutation volume means the exterior product of an
orbit basis in a single permutation copy.

\begin{thm}[Generators left by proper norms]\label{mixed27:main}
Each entry below contributes one independent line over $k_0$,
and there are no further entries.
\begin{enumerate}
\item In degree two take each unordered pair of distinct fixed
permutation lines, and each unordered pair of copies of $D_1$
with repetition allowed. For $D_1$ take a primitive invariant
pair modulo transfers, using the exterior projection for a
repeated copy.
\item In degree $1+\ell^u$, $u>0$, take one fixed permutation
line and the volume of one orbit of length $\ell^u$.
\item In degree $t_r+t_a$, $r>a\ge1$, take one mixed generator
$\gamma_{r,a}$ for each choice of a copy of $D_r$ and a copy of
$D_a$, as defined below.
\end{enumerate}
Thus, for an indeterminate $z$, the dimension polynomial is
\[
 \left(\binom{c_0}{2}+\binom{d_1+1}{2}\right)z^2
 + c_0\sum_{u=1}^N c_u z^{1+\ell^u}
 +\sum_{r>a\ge1}d_r d_a z^{t_r+t_a}.
\]
\end{thm}

\subsection{The transfer calculation}
For a lattice $X$ of a nontrivial cyclic $\ell$-group $G$ put
$\Lambda_G(X)=X^G/\operatorname{Tr}_{\langle s^\ell\rangle}^G
X^{\langle s^\ell\rangle}$. By transitivity this kills every
proper transfer. Any module induced from a proper subgroup has
zero $\Lambda_G$, also after tensoring with another lattice,
by the tensor identity for induction. This includes every
inflated free module for a nontrivial quotient. For a lattice
inflated from a nontrivial quotient one can compute $\Lambda$
in that quotient, since the maximal subgroup has the same image
and the same list of trace representatives.

We recall the integral calculation to specify the generators.
Each $D_j$ is the direct sum of $t_j$ translates of $S=I_\ell$
under the action of $s^{t_j}$, by the basis of powers of
$\zeta_{\ell^j}$ over $R[\zeta_\ell]$. In a fixed exterior
multidegree use one degree $e_i$ in every translate of the
$i$th copy at level $j$, and put $e=\sum_i e_i$.
The corresponding lattice is a trivial line plus a free module
over $P_{\ell^j}$ if $e$ is even. If $e$ is odd it is
$I_{\ell^j}$ plus such a free module.

Here are details of this assertion. Modulo maps through free
$P_\ell$-modules, $S^{\otimes2}$ is the unit by comparing
the augmentation sequence tensored with $S$ with the surjection
$P_\ell\to S$ given by $s_\ell-1$. The flip on this unit is
$-1$ by ordinary trace modulo $\ell$, since a map through a
free module has trace divisible by $\ell$ and the flip has
trace $\ell-1$. Hence the exterior projection in degree
$e_i<\ell$ is an isomorphism in that quotient by the normalized
alternator. Pairing entries at one translate in even total
degree gives a product of invariant pairs representing the unit.
The product of its $t_j$ conjugates therefore generates a
trivial line whose quotient is free on restriction to the
order-$\ell$ subgroup. Indeed over that subgroup the lattice
is stably the unit, so the indicated map is a split inclusion
with projective complement. This follows also by composing with
a stable inverse, since its scalar composite is a unit.

To check lifting, put $n=\ell^j$ and $t=t_j$. Over $k_0$ a block
of length $b$ for $s-1$ restricts to the chains of $(s-1)^t$.
Thus freeness on the subgroup implies freeness over $P_n$, by
lifting generators. In odd degree the restriction is stably
$S$ and hence is $S$ plus free modules by cancellation over
the complete local order. There is exactly one chain of length
$\ell-1$ and all others have length $\ell$, forcing one block
of length $n-1$ and all others of length $n$. Lift the latter
to free summands. They split since a map to $P_n$ is determined
by its identity coefficient, and that functional extends across
an $R$-split inclusion. The remaining summand has rank $n-1$
and trace $-1$ on every nonidentity element. In fact the shift
by $k$, $0<k<n$, has $\gcd(k,t)$ cycles on the translates and
each cycle yields the trace $(-1)^e$ from a nonidentity power
on the initial block. This follows by taking the coefficients of
$(1+x^\ell)/(1+x)$ on $S$. The free summands have zero trace
there. Consequently the complement has no rational invariants.
It is cyclic modulo $\ell$, so it is the quotient of $P_n$ by
the norm line by lifting and comparing ranks. Multiplication by
$s_n-1$ identifies that quotient with $I_n$.

Denote by $E_j$ the component with one entry per translate in
one copy of $D_j$. Fix a split inclusion $I_{\ell^j}\to E_j$
with free complement. For $n=\ell^r$, $h=\ell^a$, $r>a\ge1$,
put
\[
 C_{n,h}=\sum_{i=0}^{n-1}s_n^i\otimes s_h^i(s_h-1)
       \in I_n\otimes I_h .
\]
The image of $C_{n,h}$ in $E_r\otimes E_a$ under the chosen
inclusions is $\gamma_{r,a}$. The same formula makes sense
for $h=n$.

We give the pair calculation, including the effect of other
entries. For any $C_h$-lattice $L$, tensoring with $C_{n,h}$
induces an isomorphism
\[
 \Lambda_{C_h}(L)\longrightarrow
             \Lambda_{C_n}(I_n\otimes I_h\otimes L).
\]
Indeed put $B=I_h\otimes L$. An invariant in $P_n\otimes B$
has coefficients $s^ib$ for $0\le i<n$. Membership in
$I_n\otimes B$ says $N_{C_h}b=0$, where $N_{C_h}$ denotes the
group sum. The transferred parameters are
$\ker N_{\langle s_h^\ell\rangle}+(s_h-1)B$.
To see this, write a subgroup invariant with initial coefficients
$b_0,\ldots,b_{\ell-1}$ on the $\ell$ cosets. Their sum has
zero subgroup norm and the transferred parameter is
$\sum_i s^{-i}b_i$. Differences already give $(s_h-1)B$.
Repeated norms coming from the kernel of the quotient map can
be cancelled by torsion freeness. In the free $P_h$-module
$Y=P_h\otimes L$ write $b=(s_h-1)y$. Its augmentation
$\pi(y)$ is invariant. Changing $y$ changes this by a norm.
A subgroup-norm kernel term is $(s_h^\ell-1)y_0$ in $Y$,
with $\pi(y_0)$ subgroup invariant, so it changes the answer
by a transfer. Conversely, if $\pi(y)$ is a transfer, lift
its input to $y_0$ and subtract
$(1+\cdots+s_h^{\ell-1})y_0$ from $y$. The difference lies
in $B$, proving injectivity. Taking $y=1\otimes x$ for invariant
$x$ proves the displayed isomorphism.

\subsection{Restriction and the loss under norms}
The crucial distinction is between restricting a primitive
generator and multiplying conjugates of a generator upstairs.
For $b=\ell^v$ with $0<v<a$ let $H=\langle s^b\rangle$
and put $m=n/b$, $d=h/b$.

\begin{lem}[Restriction detects the mixed line]\label{mixed27:res}
Restriction induces an isomorphism
$\Lambda_G(E_r\otimes E_a)\to
 \Lambda_H(\operatorname{Res}_H(E_r\otimes E_a))$.
\end{lem}
\begin{proof}
For a cyclic order $u$ put $V_u=P_u/RN_{C_u}=I_u^\vee$
using the coefficient pairing. The map of $C_{n,h}$ is
$J_h q_{n,h}:V_n\to I_h$, where $q$ is quotient on bases and
$J_h$ is multiplication by $s_h-1$. Restrict $P_n$ to $H$,
using the $b$ coset generators. Replace the first by the sum
of all of them and retain the last $b-1$. The relation
$N_{C_n}$ then lies only on the first generator. Thus
$V_n$ becomes $V_m\oplus P_m^{b-1}$, and similarly for
$V_h$. In these two bases $q_{n,h}$ has blocks $q_{m,d}$
and $b-1$ ordinary group-ring projections. The latter are
invisible to $\Lambda_H$ and $J_h$ is an isomorphism.
Restrictions of the original free complements also have zero
contribution. The pair calculation therefore gives dimension
one on restriction and a nonzero image of the original generator.
The action of $G$ on this one-dimensional $k_0$-space is
trivial since $G$ is an $\ell$-group. A transfer from the
maximal subgroup restricts to a sum of $\ell$ translates of an
$H$-invariant and hence gives zero there. This proves descent
of the restriction map to the indicated quotient.
\end{proof}

Multiplying over a Galois orbit preserves invariance. Its effect on the missing generator is more restrictive.

\begin{lem}[Multiplying conjugates loses the generator]\label{mixed27:loss}
The projection of every proper multiplicative norm onto the
mixed line in $\Lambda_G(E_r\otimes E_a)$ is zero.
\end{lem}
\begin{proof}
Use exterior multidegrees on the translates in each $D_j$ and
on the individual basis lines in each $P_{\ell^u}$.
In a norm from $H$ one can work with a single $H$-fixed
multidegree. Here is the orbit argument. Write the input as a
sum over a finite $H$-set of components permuted equivariantly,
one for each multidegree. Terms in the expanded norm choose
one component at every coset, that is a section of the
associated set over $G/H$. Every orbit of choices of size
greater than one contributes a proper transfer, since the
product is invariant under its stabilizer. A fixed choice is
specified by an $H$-fixed component at the identity coset.
Its product is the norm of that component.

For a fixed choice to give one entry in each target translate,
the index $b=[G:H]$ must divide both $t_r$ and $t_a$. Thus
$0<v<a$. The input occupies exactly one $H$-orbit at each
of the two levels. In these orbits its component belongs to
$E_{r-v}\otimes E_{a-v}$ over $H$. Each of the $b$ translated
components occupies disjoint entries. Restricting the product
to $H$ therefore gives, up to ordering sign, a tensor product
of $b$ invariant pairs. In each pair we may discard proper
transfers, since they remain transfers after tensoring with
invariant elements. By the pair calculation only a scalar
multiple of $C_{m,d}$ remains, using the chosen inclusions
on each orbit.

Two such pairs already give zero modulo transfers. To see
the exact factor, let $q^I:I_m\to I_d$ be the restriction
of the group-ring projection. Then
\[
 C_{m,d}=(1\otimes q^I)C_{m,m},\qquad
 (q^I\otimes q^I)C_{m,m}= (m/d) C_{d,d}.
\]
Here $C_{m,m}$ is a perfect copairing since its map is
$J_m$. Contract the two $I_m$ entries by a pairing chosen
so that contracting the first entries of two $C_{m,m}$ gives
$C_{m,m}$ on the remaining entries. Such a pairing is the
inverse transpose in the corresponding matrix convention,
and is equivariant. This contraction gives an isomorphism
modulo free $P_m$-modules. Indeed $I_m\otimes I_m^\vee$ is
the unit modulo free modules by comparing the two augmentation
sequences, and evaluation composed with coevaluation has scalar
$m-1$, a unit. Identifying the dual by any perfect equivariant
pairing gives the assertion. Free errors still give transfers
after tensoring. The displayed factor $m/d=\ell^{r-a}$ kills
the result modulo transfers. Pairing $b-1$ of the inputs in the
same way gives the factor $(m/d)^{(b-1)/2}$ on the pure
representatives before reduction. Since $b\ge3$, the product
vanishes on restriction. Lemma~\ref{mixed27:res} proves the claim.
\end{proof}

\subsection{Completeness and consequences}
We finish by checking that no other multidegrees require
generators and that the listed lines are independent.
\begin{proof}[Proof of Theorem~\ref{mixed27:main}]
All nonfixed multidegrees contribute only transfers. On a fixed
one a permutation orbit is empty or full, and the exterior sign
on its volume is positive. At each cyclotomic level use the
constant multidegree calculation. Every free complement can be
discarded. An odd number of levels with odd $e$ gives zero by
successive application of the pair calculation, since the final
augmentation ideal has no invariants. An even number is treated
by pairing the largest two such levels and repeating. The
remaining permutation volumes occur in even number by parity.

For completeness the reduction from each odd $e$ to a single
entry per translate is multiplicative. Choose a copy with a
positive entry and subtract one there in every translate.
Multiply $E_j$ for that copy by the even generator of the
remaining multidegree. This map is a stable isomorphism over
$P_{\ell^j}$. On restriction to the order-$\ell$ subgroup it is
one by the normalized alternators, since the final degree in
each translate of each copy is at most $\ell-1$. To lift this
fact, enlarge the map by the split-over-$R$ embedding of its
source $X$ into $P_{\ell^j}\otimes_R X$ sending $x$ to
$N_{C_{\ell^j}}\otimes x$, with diagonal action.
On restriction the unique nonfree summands on both sides are
$S$, and their component is a unit since
$\operatorname{End}_{C_\ell}(S)=R[\zeta_\ell]$ is local and
maps through free modules form a proper ideal. Eliminate that
component. The remaining inclusion of free modules with
$R$-free cokernel splits by extending identity coefficients.
Hence the cokernel is free on restriction and therefore free
over the full group ring by the block calculation. The enlarged
sequence splits, proving the asserted stable isomorphism.

The even generator at a level $j$ is a product of norms of
degree-two classes from the subgroup of index $t_j$, including
the case of index one. A pair of permutation volumes of lengths
$u\le w$ with $u>1$ is likewise a proper norm. At the subgroup
of index $u$ take one line in the shorter orbit and the volume
of one suborbit of length $w/u$ in the longer orbit, then take
the conjugate product. This proves that the proposed list spans.

To check independence, project onto each listed multidegree
modulo transfers. For a product of two positive even invariants
each factor can first be projected onto its fixed multidegrees,
since transfers form an ideal. No listed multidegree splits
into two positive even fixed ones. For a mixed pair the only
possible separate nonempty pieces are two odd lengths. The
same holds for the indicated permutation pairs. The degree-two
lines cannot be proper norms by degree. A fixed line occupied
once cannot occur in a fixed choice for a proper norm, by the
orbit argument above. Lemma~\ref{mixed27:loss} treats every
mixed line. These coordinate projections thus descend to the
quotient and detect the proposed basis separately.
\end{proof}

For example, at $\ell=3$ on $D_3\oplus D_2$ the mixed
degree is twelve. On restricting to a subgroup of index three,
each of the three pairs has degree four. Even if an algebraic
cycle for the degree-four generator has been found over that
extension, its conjugate product loses a factor of three in the
contraction above. The same issue arises at every higher step.
For the algebra of invariants on a fixed split lattice, the
number of additional mixed generators required by these
operations is exactly $\sum_{r>a}d_r d_a$. This counts generators
before allowing changes of copies and integration through
auxiliary varieties. It is compatible with reductions using
those extra operations. In particular it is an obstruction to
a method of constructing cycles and gives no counterexample
to integral Tate surjectivity.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{The exceptional lattice and its surface}}
{\centering\small\scshape The exceptional lattice and its surface\par}\nopagebreak
\section{Gluing in dimension four and a self-intersection test}
\label{glued27sec}

At the coefficient prime three the first nonsplit lattices with
two different nontrivial rational orders occur in dimension four.
The distinction between a polarized lattice and a rationally
polarized space gives an extra restriction here. A polarization of degree prime to three rules out the
only lattice requiring the separate surface construction in Section~\ref{main28sec}.

The distinction between coefficients matters for comparison
with the literature. The rational theorem for fourfolds in
\cite{broe27} does not determine the index of an integral
cycle lattice. The crystalline question in \cite{hip27}
concerns the characteristic prime. Here the index is
measured at an invertible prime on a specified finite field.

Write $k$ for a finite field of characteristic $p\ne3$,
$R=\mathbb Z_3$ and $A/k$ for a supersingular abelian variety.
The assertion in codimension $c$ over $L/k$ concerns the map
\[
 \mathrm{CH}^c(A_L)\otimes R\longrightarrow
 H^{2c}(A_{\bar k},R(c))^{\mathrm{Gal}(\bar k/L)}.
\]
We use two geometric inputs from the preceding constructions.
The prime-order case gives surjectivity when normalized Frobenius
over a square field has order dividing three. The mixed surface
construction gives degree four for the direct sum
$R[\zeta_9]\oplus R[\zeta_3]$ with normalized action by the
two roots when $p\equiv2\pmod3$. The argument below does not
extend the direct-sum hypothesis of that construction by isogeny.

\begin{thm}[Supersingular fourfolds at three]\label{glued27main}
Suppose $\dim A\le4$. If $A$ admits a polarization over $k$
of degree prime to three, or if $|k|$ is nonsquare, the displayed map is surjective for
every $c$ over every finite extension. The same holds without
the polarization hypothesis except possibly in dimension four
for the single integral type $E$ defined below.

For type $E$, surjectivity in codimension two over $k$,
surjectivity in every codimension over every finite extension,
and existence of an integral surface $Z\subset A$ over $k$
with $3\nmid\deg([Z]\cdot[Z])$ are equivalent. In degree four
the quotient of invariants by cubic transfers over the normalized
field is two-dimensional over $\mathbb F_3$. Its intersection
form has rank one. An endomorphism of the integral lattice turns
any class of nonzero square into a pair spanning this quotient.
\end{thm}

Here an integral surface is a reduced irreducible closed
subvariety of dimension two. No assertion on powers of dimension
greater than four is implicit.

\subsection{Five lattices}
Choose a finite extension $K/k$ of degree prime to three so
that $|K|=p^{2h}$ with $h$ even and
$s=F_K/p^h$ on $M=H^1(A_{\bar k},R)$ has order a power of
three. This is possible since the normalized eigenvalues are
roots of unity and Frobenius is semisimple. A primitive root of
order $27$ would require rank at least $18$. The prime-order
case leaves only order nine to consider. In rank at most eight
there is then exactly one factor $\Phi_9$ in the characteristic
polynomial of $s$. Necessarily $p\equiv2\pmod3$. Indeed for
$p\equiv1\pmod3$ the local degree of $\mathbb Q(\zeta_9)$
at $p$ is odd. The Honda--Tate local invariant at slope
$1/2$ would force an even multiplicity.

Let $D=\ker\Phi_9(s)$. It is saturated and free of rank one
over the discrete valuation ring $R[\zeta_9]$. In dimension
three $M=D$. In dimension four $M/D$ is either trivial of
rank two or free of rank one over $R[\zeta_3]$. Fix a generator
$e$ of $D$ and put $e_i=s^ie$ for $0\le i\le5$. The ordered
basis of $M$ ends with two lifts $u,v$. The complete list of
relations on the last two entries is
\[
\begin{array}{c|cc}
 & \text{first relation} & \text{second relation}\\ \hline
 W_0 &(s-1)u=0 &(s-1)v=0\\
 W &(s-1)u=e &(s-1)v=0\\
 S &v=su &\Phi_3(s)u=0\\
 I &v=su &\Phi_3(s)u=e\\
 E &v=su &\Phi_3(s)u=(s-1)e .
\end{array}
\]
For the trivial quotient the two extension coordinates lie in
$D/(s-1)D=\mathbb F_3$. A change of the quotient basis
reduces a nonzero row to $(1,0)$, and changing the lifts removes
the multiples of $s-1$. For the cyclotomic quotient there is one
coordinate in $D/\Phi_3(s)D$. With $x=s-1$, the element
$\Phi_3(s)=x^2+3x+3$ has valuation two for the uniformizer
$x$ of $R[\zeta_9]$. A change of generator of $D$ and a change
of lift give the three listed representatives. This special
calculation uses only the indicated quotient ranks and claims
no general classification of integral representations.

For types $S,I,E$ the ground-field size must already be a
square. In fact let $d=[K:k]$ and choose an eigenvalue
$\lambda$ of $F_k$ with $\lambda^d/p^h$ of order three.
All conjugates of $\lambda$ contribute to the two slots of
order three, since the characteristic polynomial of $F_k$ is
rational. Hence $[\mathbb Q(\lambda):\mathbb Q]\le 2$, and
the field is $\mathbb Q(\zeta_3)$ by the displayed power.
The prime $p\equiv2\pmod3$ is inert there. The valuation of
$\lambda$ normalized by $v(p)=1$ is therefore integral, while
it equals $h/d$ by the same power identity. Since
$|k|=p^{2h/d}$, the assertion follows.

In type $E$ the ranks of $x,x^2,\ldots,x^7$ modulo three are
$6,5,4,3,2,1,0$. Indeed $x^2u=xe$ modulo three and
$x^6 e=0$ there. Thus the two Jordan blocks have sizes seven
and one. An invariant perfect alternating form is impossible.
For the long chain starting at $u$, the adjoint of $x$ would be
$s^{-1}-1=-s^{-1}x$. Consequently $x^6u$ pairs trivially with
$xM$ and with the short chain. Its pairing with $u$ equals the
pairing of $u$ with $x^6u$, hence also vanishes. A polarization
of degree prime to three supplies a perfect alternating pairing
on the reduction of first cohomology, preserved by normalized
Frobenius. This excludes $E$ even if that polarization is only
defined over a prime-to-three extension.

\subsection{The invariant calculation}
For $d=2,4,6$ put $K_d=(\bigwedge^d M)^s$ and
$\mathcal T_d=(1+s+s^2)(\bigwedge^d M)^{s^3}$. In even degree the
normalization accounts for the twist. Every element of $\mathcal T_d$
is algebraic by the prime-order case over the cubic extension
and pushforward. Also $3K_d\subseteq \mathcal T_d$. Put
$P=K_2\wedge K_2$ for the span of the products of invariant
divisors, and $w=e_0\wedge\cdots\wedge e_5$.
The following table records ranks after reduction in the ambient
exterior module. Invariant submodules are saturated.
\[
\begin{array}{c|rrrr|rrr}
 & K_4&\mathcal T_4&P&\mathcal T_4+P& K_6&\mathcal T_6&\mathcal T_6+Rw\\ \hline
 W_0&6&6&6&6&4&3&4\\
 W&6&6&5&6&4&3&4\\
 S&8&7&6&7&4&3&4\\
 I&8&7&6&8&4&3&3\\
 E&8&6&5&6&4&3&4
\end{array}
\]
In type $E$ define $b$ to fix $D$, to send
$u$ to $v-(1+s(s-1)(s^3+2))e$, and $v$ to $s b(u)$.
It acts by $s$ on the rational order-three component and by
the identity on the order-nine component. This follows from
$(s-1)^2/\Phi_3(s)=1+s(s-1)(s^3+2)$ in
$\mathbb Q_3(\zeta_9)$. In particular it commutes with $s$.
In a basis $a_1,a_2$ of $K_4/\mathcal T_4$ the wedge pairing and
$\bigwedge^4 b$ have respective matrices
\[
       \begin{pmatrix}0&0\\0&2\end{pmatrix},\qquad
       \begin{pmatrix}1&-1\\0&1\end{pmatrix}
       \quad\text{over }\mathbb F_3.
\]
The volume for the first matrix is the ordered basis volume.
Changing to geometric integration multiplies this matrix by a
unit. The pairing descends since a transfer paired with a fixed
class is three times an integral pairing.

Here are reproducible details of the finite proof of the table
and matrices. In the ordered exterior bases indexed
lexicographically, replace each entry by its image under $s$
using $se_5=-e_0-e_3$ and the displayed relations. Expand and
sort with the alternating sign, deleting repeated indices.
For $t=s,s^3$ eliminate the columns of $\bigwedge^d t-1$
over $\mathbb Q$, carrying along the identity matrix.
At a dependent column retain the corresponding kernel vector
with denominators cleared. For each such vector subtract earlier
normalized pivot columns modulo three, using integral lifts of
the multipliers. If the result vanishes modulo three, divide by
three and repeat. This terminates since the preceding rational
span is closed over $\mathbb Q_3$ and the new vector is outside
it. The resulting columns are independent modulo three and
therefore form a basis of the saturated kernel. Take products
and transfer sums as above and eliminate modulo three. In type
$E$ append the first two successive rank-increasing columns of
$K_4$ to the transfer span. The integral pairings in that order
in the accompanying calculation are $6,6,2$. Appending
$(\bigwedge^4 b-1)a_1$ and
$(\bigwedge^4 b-1)a_2+a_1$ to the transfer span leaves its
rank equal to six. The exact implementation in
\texttt{glued27.py} fixes all pivot choices, checks invariance,
and performs these operations in exterior rank at most $70$.

\subsection{The two constructions for degree six}
The factor $D$ is the first cohomology of an abelian quotient
up to isogeny, by the rational Frobenius projector. More
precisely quotient $A_K$ by the complementary abelian
subvariety to the order-nine factor, so that the kernel is
connected. Exactness of Tate modules gives a saturated pullback
on first cohomology. It equals $D$ by rational equality.
Pullback of the origin on the quotient therefore represents
$w$ up to a unit. This settles degree six except in type $I$.
For $M=D$ in dimension three the same assertion in degree
four follows without the table. The wedge pairing identifies
$\bigwedge^4D$ with $\bigwedge^2 D^*$ up to the volume.
Alternatively adjoin a trivial rank-two factor and use the
$W_0$ row in degree four. Projecting its transfers to
$\bigwedge^4D$ still gives transfers, so no auxiliary
abelian variety is required.

In type $I$ we give a separate argument for a one-cycle.
We use the curve construction of the mixed surface argument.
Write $h=2^a h_0$ with $h_0$ odd, and set $Q=p^{3h_0}$.
Choose $0\ne\eta\in\mathbb F_{p^2}$ with $\eta^p=-\eta$.
On the smooth completion $C$ of $y^Q-y=\eta x^9$ take the
summand $V$ of first cohomology for a nontrivial translation
character $\psi$ induced by absolute trace. Work over an
unramified coefficient ring $B/R$ containing the $p$-th
roots of unity. We recall the two curve facts used here.
Scaling $x$ by a primitive ninth root acts by $z$ on $V$,
which is the augmentation ideal of the regular cyclic module
over $B$. Normalized Frobenius $\nu$ on $V$ satisfies
$\nu^3=1$ by the Hermitian curve quotient over
$\mathbb F_{Q^2}$ and $[K_3:\mathbb F_{Q^2}]=2^a$ even,
where $K_3/K$ is cubic. The character projector is defined over
$K$ because the absolute trace is invariant.

Twist the curve so that normalized Frobenius on $V$ is
$r=z\nu$. The scaling group is finite and stable under
Frobenius, so this twist exists. We have
$\nu z\nu^{-1}=z^d$ with $d\in\{1,4,7\}$ modulo nine,
and $r^3=z^3$. Modulo three identify $V$ with
$(B/3B)[t]/(t^8)$ where $t=z-1$. Then $\nu$ acts by
substitution $t\mapsto(1+t)^d-1=t+O(t^3)$ followed by
multiplication by a unit $f(t)$. The constant term of $f$
is one since $\nu^3=1$. If its linear coefficient is $c$,
the operator $\nu-1$ raises the filtration degree by at least
one with leading coefficient $c$ in every degree below seven.
The degree-three coefficient of $(\nu-1)^3(1)$ is $c^3$,
hence $c=0$. Thus $r-1$ has leading coefficient one and
a single block of length eight. A lift of a cyclic vector
generates integrally. Since $r^3=z^3$ alone need not exclude
fixed vectors, note that the order-nine norm of $r$ vanishes
modulo three by the length-eight block. If a primitive fixed
vector existed, the rational representation would have an
even multiplicity of the eigenvalue one by the perfect
alternating pairing constructed just below. Cyclicity over
the fraction field permits multiplicity at most one.
It follows that the order-nine norm vanishes integrally.
The quotient of $B[C_9]$ by its norm has rank eight and
identifies $V$ with $M\otimes_R B$ of type $I$, by
$\Phi_9(s)\Phi_3(s)u=0$ and cyclicity of $u$.

For the pairing, the curve involution $\sigma(x,y)=(-x,-y)$
commutes with the twist and identifies the $\psi$ and
$\psi^{-1}$ summands. For $p=2$ these coincide and
$\sigma=1$. In odd characteristic take the subspace
$\{v+\sigma v:v\in V\}$ of their direct sum. This is a
direct summand defined by the two character projectors and
$(1+\sigma)/2$. Its alternating pairing is perfect by
duality between the opposite characters, since the induced
pairing is $2\langle v,\sigma w\rangle$. In characteristic
two the single character summand already has perfect pairing.
These are pairings on the coefficient lattice at three.
They are invariant under normalized Frobenius.

The resulting identification of $H^1(A_{\bar k},B)$ with
the indicated summand on the twisted curve is induced by
linear combinations over $B$ of homomorphisms from its
Jacobian to $A_K$, by Tate's integral homomorphism theorem
and flat extension. Restrict the maps along the Abel map
using the unique point at infinity. The pairing of pullbacks
on $H^1$ defines a one-cycle class on $A_K$ with coefficients
in $B$. Indeed for an actual map this is the pushforward of
the curve, and for a linear combination the mixed terms are
obtained by polarization using the sum of two maps and
subtracting the separate pushforwards. This class pairs with
the inverse alternating bivector, an invariant element of
$\bigwedge^2 M\otimes B$ with the appropriate twist, to
give $\pm4$, a unit. A transfer pairs to a multiple of three.
The degree-six row for $I$ now gives surjectivity by faithful
flatness.

\subsection{The single surface test}
The degree-four rows settle $W_0,W,I$, and the mixed surface
construction settles $S$. Degrees zero, two and the top
degree use the fundamental class, the divisor theorem, and
the origin. We are left with $E$. In the basis of the two
matrices above a class has nonzero square precisely when its
second coordinate is nonzero. Such a class and its image by
$\bigwedge^4 b$ generate $K_4/\mathcal T_4$. The image of algebraic
classes is stable under this operation. Indeed $b$ commutes
with Frobenius over $K$, so by Tate's theorem it can be
approximated $3$-adically by pullbacks of endomorphisms
over $K$. Approximation modulo three suffices since
$3K_4\subseteq \mathcal T_4$ and $K_4$ is saturated. This proves
sufficiency over $K$.

For necessity already over $k$, write $q=|k|$. The operator
$F_k$ commutes with $s$ and is a unit on $M$. On $D$ and
$M/D$ it acts by units of the corresponding cyclotomic
rings. Their residues coincide. Indeed applying $F_k$
to $\Phi_3(s)u=(s-1)e$ gives equality of their multipliers
on $xe$ modulo $x^2D$, after lifting the quotient multiplier
by a polynomial in $s$. Thus on $M/3M$ all eigenvalues
of $F_k$ are the same sign. The operator
$\bigwedge^4 F_k/q^2$ is unipotent modulo three since
$q^2\equiv1\pmod3$. On $K_4/\mathcal T_4$ its order divides the
prime-to-three degree $[K:k]$, so it acts trivially.
Averaging an invariant over $\mathrm{Gal}(K/k)$ therefore
preserves its residual class. In particular a class of unit
square exists among the cohomological invariants over $k$.
If it is algebraic, some integral surface in a representative
has nonzero second coordinate modulo three and hence unit
square. This uses only additivity of that coordinate.

Finally a surface of unit square over $k$ retains this
property over every extension. On extending $K$ by a degree
prime to three the invariant and transfer modules are
unchanged, since the new normalized action generates the
same cyclic group. On extending it by degree divisible by
three the prime-order case applies. For any $L/k$ one can
descend from $KL$ by trace divided by $[KL:L]$. This
completes the proof of Theorem~\ref{glued27main}.

The rank-one intersection form accounts for the limit of this
argument. Products of invariant divisors and cubic transfers
have zero image in the residual quotient for $E$. The test
alone does not construct the required surface. Section~\ref{main28sec} supplies it.

\begin{cor}[Odd coefficients in small dimension]\label{glued27odd}
Let $A$ be supersingular of dimension at most four over a finite
field. Assume the field size is nonsquare or the variety has a
polarization over that field of degree prime to three.
For every odd coefficient prime $\ell$ different from the
characteristic, the integral cycle maps to geometric invariants
are surjective in all codimensions over every finite extension.
In characteristic two this covers all invertible coefficient
primes.
\end{cor}
\begin{proof}
Only $\ell\ge5$ remains. The first cohomology has rank at most
eight, strictly below $\ell(\ell-1)$. After passing to a
square field and removing the prime-to-$\ell$ part of the
normalized order, the appearance of an eigenvalue of order
divisible by $\ell^2$ would contradict this rank bound by
the cyclotomic degree. Apply the prime-order case at $\ell$
and descend by divided trace.
\end{proof}

\subsection{A restriction on auxiliary varieties of arbitrary product length}
One might try to supply the missing surface by taking a product
of smaller varieties on which the cycle problem is easier, then
applying a single homomorphism. The next bound holds even if
every invariant on the auxiliary product is made available.

\begin{thm}[The radical bound for transport]\label{glued27transport}
Work over the normalized field $K$ of Theorem~\ref{glued27main}
in type $E$. Write $R_E$ for the radical of the intersection
pairing on $K_4/\mathcal T_4$. Let $X$ be an arbitrary finite
product of supersingular abelian varieties of individual
dimension at most four, with normalized orders dividing nine
and with no factor of type $E$. One can also allow factors of
arbitrary dimension whose lattices are direct sums of permutation
and cyclotomic lattices of $3$-power order.

For any homomorphism $A_K\to X$, pullbacks of invariant
codimension-two classes have image in $R_E$. For any
homomorphism $X\to A_K$, the same holds for pushforwards
of invariant classes of surfaces. If only the split factors
are used, both images are zero in the quotient.
Pontryagin products of invariant one-cycle classes on $A_K$
also have zero image. Even the span of all these operations
and the cubic transfers cannot contain a class of unit square.
At the lattice level the bound by the radical is attained.
\end{thm}

\begin{proof}
We first prove the pullback bound for equivariant linear maps
to $M=E$. Denote by $D'$ the kernel of $\Phi_3(s)$ on $M$.
With the notation of the preceding calculation put
\[
 z=v-u-\bigl(1+s(s-1)(s^3+2)\bigr)e .
\]
Then $z,sz$ form a basis of $D'$. Indeed $z=b(u)-u$ lies
in the rational order-three summand, and the two columns are
independent modulo three. The latter also follows from the
nonzero projections of $z$ onto the last two coordinates
and of $(s-1)z$ onto $D/3D$ modulo $3M$.
Write $L:S\to M$ for the map with columns
$e_0,\ldots,e_5,z,sz$. Its two blocks are saturated
individually. The joint image has rank seven modulo three.

Every equivariant map to $M$ from a sum of pure cyclotomic
lattices factors through $L$. In fact only orders three and
nine have a common rational constituent with $M$, and their
images lie in $D'$ and $D$ respectively. For a permutation
summand decompose exterior degree four according to the
subsets of its orbit basis. Every nonfixed orbit of subsets
contributes a transfer from a proper subgroup, since the
coordinate on one subset is fixed by its stabilizer and the
other coordinates are its translates. After applying the
map to $M$ this lies in $\mathcal T_4$ by transitivity,
using a common cyclic group of order at least nine. A nonempty
fixed subset is the entire orbit. An orbit of length one
maps to zero because $M$ has no fixed vector. An orbit of
length three leaves just one entry, which is then fixed and
also maps to zero. Larger orbits do not fit. This removes
all permutation positions.

For the remaining small factors we only need one more map.
A rational representation of rank at most eight containing
order nine has a single such constituent. Unless it also
contains order three, its image lies in $D$. Without order
nine its image lies in $D'$. With both orders the list in
Theorem~\ref{glued27main} leaves $S$ and $I$. The latter
is cyclic with generator $u_I$ and relation
$\Phi_3(s)\Phi_9(s)u_I=0$. Define $J:I\to M$ by
$u_I\mapsto u$, so $e_i$ of $I$ maps to $s^i(s-1)e$.
Every map from $I$ factors through
\[
           U=(J,L): I\oplus S\longrightarrow M .
\]
Indeed the image of $u_I$ has the form $f(s)u+g(s)e$.
Send $u_I$ to $f(s)u_I$ in the first copy and $g(s)e$
in the order-nine block of $S$. Both satisfy the relation.
Adding the maps on different summands proves the same
factorization for any number of copies. This step uses no
lifting of invariant classes through a surjection.

It remains to compute the images on invariant fourth powers
for two fixed maps. Here are ranks over the residue field.
The first column of numbers is the rank of the saturated
invariants in the source. The last two columns give the rank
of their reduced image and the rank after adjoining the
transfers in the target.
\[
\begin{array}{c|rrr}
 &\text{fixed}&\text{image}&\text{with transfers}\\ \hline
 L&8&5&6\\
 U&204&7&7
\end{array}
\]
For a finite verification use the kernel and saturation
algorithm of Section~\ref{glued27sec} on $S$ and the block
diagonal matrix $I\oplus S$, in that order. For each retained
column replace its basis vectors by the columns of $L$ or
$U$ and expand by the exterior rule. Eliminate the resulting
columns modulo three, first alone and then with the transfer
columns. For $U$ every resulting column has square zero modulo
three. These steps, with at most $\binom{16}{4}=1820$ source
coordinates, are implemented in \texttt{through27.py}.
By the rank-one pairing the zero-square locus is the radical
line. The two last ranks prove both assertions about the
quotient and the sharpness at the lattice level.

For pushforward, Poincar\'e duality identifies the relevant
surface classes with exterior degree four on the dual first
cohomology, suppressing the normalizing twist. The map is
the fourth exterior power of the transpose of pullback, by
the projection formula. The dual action is contragredient.
Dualizing preserves permutation and pure cyclotomic types,
the latter by freeness over their discrete valuation rings.
It preserves $E$ up to isomorphism, since it preserves
rational orders and the Jordan lengths $7,1$ modulo three.
For the same reason it cannot create $E$ from another small
factor. Identifying the fourth power of the dual with the
fourth power by the volume preserves transfers and scales
the wedge pairing only by a unit. This proves the dual bound.

Finally addition pulls back degree-one elements to the sum
of the two entries. Consequently on the dual exterior algebra
its pushforward gives exterior multiplication. To check the
last assertion, take the four saturated columns of $K_6$,
replace each six-subset by its signed complement, take the ten
pairwise wedges with repetition, and take signed complements
again. The sign orders the subset followed by its complement
into the basis order. The resulting columns have rank five
modulo three and rank six with the transfers, as checked in
the same script. This proves the vanishing. The argument
places no restriction on a general correspondence with
additional cycle input.
\end{proof}

\section{Constraints and equivalent tests for the exceptional lattice}\label{tests28}
The second coordinate of the plane in Theorem~\ref{glued27main}
can be detected by several independent tests. Only the residual
plane and the integral type criterion of Section~\ref{glued27sec}
are needed from the lattice calculation for the construction in
Section~\ref{main28sec}. The present section gives additional
consequences and explains the search for the geometric model.

\subsection{A splitting criterion for arbitrary auxiliary varieties}
\label{aux28:sub}
The restriction to small factors in Theorem~\ref{glued27transport}
can be removed for the radical bound. The mechanism is a tensor
contraction that recovers a section of a prescribed map. Its
integrality is important here. A rational summand would give
no information about the missing surface.

\begin{lem}[A section from complementary exterior powers]\label{aux28:contraction}
Let $R$ be a commutative ring in which two is invertible.
Let $M,X$ be finite free $R$-modules with an action of a group
$G$ and let $f:X\to M$ be equivariant. Suppose that
$\operatorname{rank}M=2d$ with $d>0$ even. For
$\alpha\in(\bigwedge^d X)^G$ write $y=(\bigwedge^d f)\alpha$.
If $y\wedge y$ generates $\det M$, then $f$ has an equivariant
$R$-linear section.
\end{lem}

\begin{proof}
Choose the unique volume functional $V:\det M\to R$ taking
$y\wedge y$ to one. This functional is equivariant. For $v\in M$
define $\beta_v\in\bigwedge^{d-1}M^\vee$ and $g(v)\in X$ by
\[
 \beta_v(t)=V(v\wedge t\wedge y),\qquad
 \lambda(g(v))=
 \bigl(\lambda\wedge(\bigwedge^{d-1}f^\vee)\beta_v\bigr)(\alpha)
 \quad(\lambda\in X^\vee).
\]
All operations are equivariant. For $\mu\in M^\vee$ let
$\iota_\mu$ denote contraction, with the sign convention
$\iota_\mu(v\wedge w)=\mu(v)w-v\wedge\iota_\mu w$. Then
\[
 \mu(fg(v))=(\mu\wedge\beta_v)(y)
   = V(v\wedge\iota_\mu y\wedge y).
\]
Since $d$ is even, $\iota_\mu(y\wedge y)=2\iota_\mu y\wedge y$.
Contracting $v\wedge y\wedge y=0$ gives
$2\mu(fg(v))=\mu(v)$. Thus $2g$ is a section. In particular
the argument uses no division by $d!$.
\end{proof}

Allowing more homomorphisms enlarges the supply of candidate classes. We test whether this removes the obstruction.

\begin{thm}[Unrestricted homomorphism obstruction]\label{aux28:universal}
Over the normalized field $K$ in type $E$, let $B$ be any
abelian variety. No restriction on its dimension, isogeny types
or normalized orders is imposed. For a homomorphism $j:A_K\to B$,
the following are equivalent.
\begin{enumerate}
\item Some invariant class of codimension two on $B$ pulls back
to a class of unit square on $A_K$, with coefficients in
$\mathbb Z_3$ and the usual twists.
\item The pullback $j^*$ on integral first cohomology admits
a Galois-equivariant section.
\item There exist a homomorphism $r:B\to A_K$ over $K$ and an
integer $m$ prime to three with $rj=[m]$.
\end{enumerate}
Dually, for $r:B\to A_K$, transport of an invariant class of
surfaces by pushforward gives a class of unit square for some
input exactly when $rj=[m]$ for some $j$ and some such $m$.

Consequently, for any family of auxiliary varieties whose
integral first cohomology does not contain $E$ as a direct
summand for normalized Frobenius, every such image belongs to
the radical $R_E$ modulo cubic transfers. This holds also for
the span of all these images. For an auxiliary with a perfect
invariant alternating form on its normalized first cohomology,
a successful transport requires at least two copies of $E$ as
direct summands. In particular such an auxiliary has dimension
at least eight.
\end{thm}

\begin{proof}
Let $s$ denote geometric Frobenius divided by $\sqrt{|K|}$ on
first cohomology. This integral operator is invertible at three.
Use the cyclic group generated by $s$, allowing it to be infinite.
Tate twists in even degrees are accounted for by normalization.
With $d=4$, Lemma~\ref{aux28:contraction} proves the implication
from the first assertion to the second. A section commutes with
Frobenius. By Tate's integral homomorphism theorem it is the
limit of pullbacks of homomorphisms $B\to A_K$.
The image of
\[
 \operatorname{Hom}_K(B,A_K)\longrightarrow
 \operatorname{End}_K(A_K),\qquad h\longmapsto hj
\]
therefore contains the identity after tensoring with $\mathbb Z_3$.
In the finitely generated abelian cokernel the class of the
identity is killed by an integer prime to three, as required.
Conversely, choose a cohomological invariant of unit square on
$A_K$ by Theorem~\ref{glued27main}. Pull it back by $r$ and
then by $j$. This multiplies it by $m^4$, a unit.

For pushforward, duality identifies a class of surfaces with
an element of the fourth exterior power of dual first cohomology,
using the contragredient normalized action. Pushforward is
induced by the transpose of pullback. On the target, contraction
with the volume identifies this fourth exterior power with the
ordinary fourth power and preserves the wedge pairing up to
a unit. The lemma therefore yields a section on the dual side.
Transposing and using the same cokernel argument gives $rj=[m]$.
The converse uses $r_*j_*=[m]_*$, acting on surface classes
by $m^4$. The description of the radical follows from the
rank-one residual pairing in Theorem~\ref{glued27main}.

We give the multiplicity argument to include auxiliaries with
arbitrary Frobenius action. The endomorphism ring of $E$
is local with residue field $\mathbb F_3$. Indeed the rational
centralizer acts by a pair of cyclotomic scalars in the two
components. An integral endomorphism preserves $D$ and acts
on $D$ and $E/D$ by integral scalars with equal residues, by
applying it to $\Phi_3(s)u=(s-1)e$ and reducing modulo
$(s-1)^2D$. Every endomorphism with nonzero common residue is
invertible on both $D$ and $E/D$, hence on $E$. Write
$\mathfrak m$ for this maximal ideal.

As in Theorem~\ref{glued27transport}, $E^\vee\simeq E$.
There exists a perfect invariant symmetric form $P$ on $E$.
Indeed a perfect invariant bilinear form is the sum of its
symmetric and alternating parts. If neither part were perfect,
after identifying $E^\vee$ with $E$ by the original form
both would belong to $\mathfrak m$. Their sum is the identity.
The alternating alternative is excluded by the Jordan lengths
seven and one. The adjoint under $P$ acts trivially on the
residue field.

Write $H=E^a\oplus H'$ for the normalized first cohomology
of $B$, extracting copies until $H'$ has no such summand.
For all equivariant maps $i:E\to H'$ and $h:H'\to E$,
the composition $hi$ belongs to $\mathfrak m$, since a unit
would split off a copy of $E$. The same holds for $(H')^\vee$.
If $H$ carries a perfect invariant alternating form, identify
each $E^\vee$ with $E$ by $P$ and reduce its $E^a$ block
modulo $\mathfrak m$. The resulting matrix is alternating.
It is invertible, since in multiplying the form by its inverse
the terms through the complementary summand vanish modulo
$\mathfrak m$. Thus $a$ is even. A successful transport splits
off at least one copy, proving the assertion.
\end{proof}

In the theorem the class on $B$ is a cohomological invariant.
The converse directions do not produce an algebraic class
on $B$. In fact an equality $rj=[m]$ makes the transfer of
algebraicity in these positions reversible up to a unit.
If a class of unit square on $A_K$ is algebraic, one can already
use $B=A_K\times A_K^\vee$ with its perfect hyperbolic pairing.
This shows sharpness of the dimension bound for the alternating
lattice condition.

\begin{cor}[Albanese condition on the sought surface]\label{aux28:alb}
Suppose a smooth projective geometrically integral surface
$Y/K$ admits a morphism $a:Y\to A_K$ whose pushforward
$a_*[Y]$ has unit square. Then $A_K$ is a retract of
$\operatorname{Alb}(Y)$ up to an integer prime to three.
In particular $\dim\operatorname{Alb}(Y)\ge4$, and the bound
improves to eight if the Albanese variety admits a polarization
over $K$ of degree prime to three.
\end{cor}
\begin{proof}
The Albanese torsor has a rational point by Lang's theorem.
After a translation the map factors through a homomorphism
$\operatorname{Alb}(Y)\to A_K$. Translation acts trivially
on geometric cohomology. Apply the pushforward assertion and
use the perfect alternating form supplied by the polarization.
\end{proof}

\subsection{A restriction on Jacobians of arbitrary genus}\label{geom28jac}

A curve carrying its own Frobenius action up to a scalar
might seem a natural source for the required summand.
Restriction to an automorphism of order three rules this
out. For the analogous homology calculation on Riemann
surfaces see the adapted bases of Gilman
\cite[Corollary~7.3 and Theorem~8.1]{gil28}.
We use pullback and trace to work in every characteristic
different from three.

\begin{thm}[Jacobian obstruction]\label{geom28jacob}
Over the normalized field $K$ of type $E$, consider products
of Jacobians of smooth projective geometrically connected
curves. Suppose on each Jacobian some power of normalized
Frobenius with exponent prime to three is an actual geometric
endomorphism. This includes all superspecial Jacobians.
Then $E$ is not an equivariant direct summand of integral
first cohomology at three. Thus the two homomorphism
constructions of Theorem~\ref{aux28:universal} from such
products cannot supply a class of unit square.
\end{thm}

\begin{proof}
A splitting through a finite product splits through one
factor, since the component composites sum to the identity
in the local ring $\operatorname{End}_s(E)$ of
Theorem~\ref{aux28:universal}. The genus of that factor
is at least four. If $\pi$ is the Frobenius endomorphism,
the given power $(\pi/p^h)^d$ respects the canonical
principal polarization by the Frobenius--Verschiebung
identity. Being integral it is a polarized automorphism.
By Torelli \cite[Theorem~12.1]{miljac28} it is induced
up to sign by an automorphism of the geometric curve.
Taking a further power prime to three removes the sign
and the prime-to-three part of the order. We obtain a
curve automorphism of order $3^n$ acting on the proposed
summand by a power of $s$ of order nine. Thus $n\ge2$.

Let $\tau$ generate the subgroup of order three, let
$f:C\to D=C/\langle\tau\rangle$ be the geometric quotient,
and put $U=H^1(C,R)$, $N=1+\tau+\tau^2=f^*f_*$. On
$U/3U$ one has $N=(\tau-1)^2$. On $E$ the action of
$\tau$ is either trivial or $s^{3a}$ with $3\nmid a$.
In the latter case the rank of $N$ modulo three is one,
since $(s-1)^6$ has rank one and
$(s^{3a}-1)^2$ is a unit multiple of this operator
modulo three. The invariant rank over $R$ is two.
In the trivial case the two ranks are zero and eight.

If $f$ ramifies, $f^*$ is injective on first cohomology
modulo three. Indeed, a nontrivial \'etale cyclic triple
cover of $D$ trivialized by $C$ would give a factorization
through a degree-three \'etale cover, impossible by degrees.
Thus $f^*H^1(D,R)$ is saturated and equals $U^\tau$
by rational pull-push. Duality gives surjectivity of
$f_*$ and hence $NU=U^\tau$. This equality passes to
every summand and contradicts either pair of ranks on $E$.

If $f$ is \'etale, the kernel of $f^*$ modulo three is
the line corresponding to this connected cover, by the
same factorization argument. Write $g$ for the genus of
$D$. The image of $f_*$ modulo three is the orthogonal
complement of this line and contains the line since the
pairing is alternating. Therefore $N$ has rank $2g-2$
modulo three. Riemann--Hurwitz gives
$\dim(U/3U)=3(2g-2)+2$. The quantity dimension minus
three times the rank of $N$ is additive and nonnegative
on summands, by the Jordan blocks of $\tau$. Its value
on $U/3U$ is two, whereas on $E/3E$ it is five or eight.
This again precludes the summand.

Finally a superspecial Jacobian is geometrically a product
of supersingular elliptic curves. On each elliptic factor
the kernel of relative Frobenius of degree $p^{2h}$ and
the kernel of $[p^h]$ coincide. Both are supported at the
origin and have the same length on a smooth curve.
Formation of these kernels commutes with products and
geometric isomorphisms. Consequently $\pi$ factors through
$[p^h]$ on the Jacobian, as required.
\end{proof}

This argument uses integrality of a normalized power as an
endomorphism of the variety. Integrality on the $3$-adic
lattice alone would not allow the use of Torelli.

\subsection{Descent from a split three-sheeted cover}\label{geom28sec}

There is a degree-three cover with a known algebraic class above
the missing direction. On that cover the class is fixed even
modulo rational equivalence. The issue is whether one can
choose a representative fixed as a cycle. We give an exact
test for this distinction in the Chow group of the base.

Keep $L:S\to E$ and $D,D'$ of Theorem~\ref{glued27transport}.
On $K_4(E)\otimes\mathbb Q_3$ let $p_j$ be projection to
$\bigwedge^{4-j}D_{\mathbb Q_3}\otimes
\bigwedge^j D'_{\mathbb Q_3}$ for $j=0,1,2$. Put
$P_j=K_4(E)\cap\operatorname{im}p_j$ and $P_*=\bigoplus_j P_j$.
These are saturated intersections in each bidegree. Their sum
need not be saturated.

\begin{thm}[Three denominators and a split cover]\label{geom28cover}
In type $E$ over the normalized field $K$ there is a separable
isogeny $q:B\to A_K$ of degree three with constant kernel $G$
and $B$ of type $S$. For $w\in K_4(E)$ the following conditions
are equivalent.
\begin{enumerate}
\item The square of $w$ is a unit.
\item $w\notin P_*$.
\item All three $p_j w$ have exact denominator three.
\item $q^*w$ is nonzero modulo $\mathcal T_4(S)$.
\end{enumerate}
Here $P_*$ has index three and $P_0\oplus P_2\subseteq
\mathcal T_4(E)$. The target $K_4(S)/\mathcal T_4(S)$ is a line
generated by the bidegree $(3,1)$ part.
Consequently the surface in Theorem~\ref{glued27main} exists
exactly when $B$ contains an integral surface over $K$ preserved
by every translation in $G$ whose class is nonzero in this line.
\end{thm}

\begin{proof}
Write $s_S,s_E$ for the two actions. The map
$f=(s_S-1)L^{-1}$ is integral. Indeed, with
$c=(1+s(s-1)(s^3+2))e$, it sends $e_i$ to $(s_S-1)e_i$,
$u$ to $u_S+c$ and $v$ to $s_S(u_S+c)$, as is seen by
applying $L$. The determinants of $L$ and $s_S-1$ are
$3$ and $\Phi_9(1)\Phi_3(1)=9$. In particular $f$ has
index three. The dual map on Tate modules identifies $S^\vee$
with a Galois-stable index-three sublattice $N$ of $T_3 A$.
Take $B=A_K/(N/3T_3 A)$, viewing the subgroup in $A[3]$,
and factor $[3]$ through $q:B\to A_K$. The image of $T_3 q$
is $N$, as follows by reducing the factorization modulo three
or by identifying $T_3 B$ with $3^{-1}N$ inside the rational
Tate module of $A$. Thus $q^*=f$ on first cohomology in
these coordinates. Frobenius acts trivially on the kernel,
since on $3$-torsion its order is a power of three
($p^h\equiv1\bmod 3$), and $\mathbb F_3^\times$ has order two.

Here are details of the lattice check. Group the saturated
kernel columns for $S$ by the number $j$ of entries in
the last two positions. Apply $\bigwedge^4 L$ to each
group, obtaining columns $C_j$. Their separate saturations
span the $P_j$. With ranks taken modulo three, the calculation
is
\[
\begin{array}{c|ccc}
j&0&1&2\\\hline
\# C_j&3&2&3\\
\operatorname{rank} C_j&3&1&2\\
\operatorname{rank}(3p_j K_4(E))&1&1&1
\end{array}
\]
Together the $C_j$ have rank five and their separate
saturations have joint rank seven. Since $L$ has just one
nonunit elementary divisor, equal to three, the image of its
fourth exterior power contains three times the target, also
on invariants by injectivity. Thus $[K_4(E):P_*]=3$ and
$3p_j$ is integral. Each of these three reduced maps kills
$P_*$, so each has kernel $P_*$ before reduction of the source.
For a direct check of the last row, the coefficient of an
exterior monomial $I$ in $3(\bigwedge^4 L)^{-1}w$ is the
coefficient of the ordered volume in
$w\wedge(\bigwedge^4 L)e_{I^c}$ times the sign of $(I,I^c)$,
where $e_{I^c}$ denotes the complementary basis monomial.
Retain the prescribed bidegree and apply $\bigwedge^4 L$.

Adjoining the columns of $P_0,P_2$ to $\mathcal T_4(E)$
leaves rank six. All columns of $P_*$ pair to zero modulo
three with all eight fixed columns, so the index calculation
identifies $P_*$ with the inverse image of the radical.
Finally adjoining $(\bigwedge^4 f)a_1$ or $(\bigwedge^4 f)a_2$
separately to $\mathcal T_4(S)$ gives ranks seven and eight,
respectively. The map respects transfers, and adjoining the
three groups of the original split columns separately to
$\mathcal T_4(S)$ gives ranks seven, eight and seven.
These eliminations use the same ordered basis and pivot rule
as in Section~\ref{glued27sec} and are reproduced in
\texttt{geom28.py}. This proves the equivalences.

For a surface of unit square, its flat pullback is a
$G$-invariant cycle with nonzero image in the split line.
Any orbit of three integral components contributes zero
there because translation is trivial on geometric cohomology.
Thus a fixed component has nonzero image. Conversely a
$G$-stable integral surface descends through the finite
\'etale torsor, with multiplicity one under pullback. The
criterion then applies on $A_K$. Passage back to $k$ uses
Theorem~\ref{glued27main} and divided trace on the original
invariants.
\end{proof}

The cover also supplies a particular class to test without
searching among all surfaces on $B$. For a variety $V$ write
$\mathrm{CH}^2(V)_R=\mathrm{CH}^2(V)\otimes R$. On an abelian
variety a class is called symmetric if inversion fixes it.

\begin{prop}[A single divisibility test]\label{geom28chow}
Fix a lift $w_0\in K_4(E)$ of $a_2$ as in the invariant
calculation. There is a unique symmetric
$y\in\mathrm{CH}^2(B)_R$ of class $q^*w_0$. This Chow class
is fixed by $G$. Put
\[
 \theta_{w_0}=q_*y\bmod 3\ \in\
 \ker\bigl(\mathrm{CH}^2(A_K)/3\longrightarrow
                   \mathrm{CH}^2(B)/3\bigr).
\]
Its geometric cohomology class modulo three vanishes.
The surface in Theorem~\ref{glued27main} exists if and only
if $\theta_{w_0}=0$. Equivalently, $y$ must admit a
$G$-invariant representative as a cycle with coefficients in $R$.
\end{prop}

\begin{proof}
For a supersingular abelian variety $V$ over a finite field of
characteristic different from three, restriction on
$\mathrm{CH}^2(V)_R$ to the algebraic closure is injective by
\cite[Theorem~6.8]{ctk28}, since geometric third
cohomology is torsion-free at the invertible primes.
Over the algebraic closure the symmetric part injects into
geometric degree-four cohomology. Indeed the rational
homologically trivial group vanishes and Bloch's map on
$3$-primary torsion injects into
$H^3(\bar V,\mathbb Q_3/\mathbb Z_3(2))$
\cite[Section~2 and the proof of Theorem~4.1]{greg28}.
For the first assertion with $R$-coefficients, one can also
see injectivity after tensoring with $\mathbb Q_3$ directly
from numerical pairings. Products of divisors span geometric
degree four by the divisor theorem over a splitting field
and exterior multiplication. Choose a basis of such products
with nonsingular rational intersection matrix in dimension
four. Rational cycles pair rationally with this basis and
hence have rational coordinates, so extending coefficients
introduces no new kernel. Inversion acts as minus one on
the third cohomology group, ruling out symmetric $3$-primary
torsion. We use this argument only for fourfolds.

Existence of $y$ follows by the split construction and
averaging with inversion, and uniqueness follows from the
injection. Over $\bar K$ choose a symmetric lift of $w_0$
by products of divisors on $\bar A$. Its pullback equals
the restriction of $y$ by the same injection. Hence every
translation in $G$ fixes $y$ after restriction and therefore
already over $K$. It follows that $q^*q_*y=3y$. The geometric
class of $q_*y$ is $3w_0$.

If $q_*y=3z$ in $\mathrm{CH}^2(A_K)_R$, torsion-freeness
of geometric cohomology gives $\operatorname{cl}(z)=w_0$.
A component of unit square exists by the rank-one pairing.
Conversely the surface implies surjectivity, so take a
symmetric lift $z$ of $w_0$ on $A_K$. Uniqueness gives
$q^*z=y$ and pushforward gives $q_*y=3z$. The pullback of
a representative for $z$ is invariant as a cycle, and any
such invariant representative descends orbit by orbit.
\end{proof}

\subsection{The obstruction with finite unramified coefficients}
The same divisibility question has a field-theoretic formulation.
The following version keeps the coefficient modulus and the
action of inversion. It is related to the descent sequence
of \cite[Theorem~6.8]{ctk28}. Results on descent under
a geometric decomposition of the diagonal, for instance
\cite[Theorem~1.1]{kwok28}, do not give vanishing here.
A positive-dimensional abelian variety has nonzero first
cohomology, precluding even a decomposition of order one
with invertible coefficient prime.

\begin{prop}\label{geom28nr}
Let $V$ be a supersingular abelian variety of dimension at least
two over a finite field $F$. Let $\ell$ be odd and invertible,
$n=\ell^r$ with $r\ge1$, and let $C_V$ denote the cokernel
of the integral geometric cycle class map in codimension two
to Galois invariants over $F$ at $\ell$. Write $+$ for the
part fixed by inversion. Then
\[
 H^3_{\rm nr}(F(V)/F,\mu_n^{\otimes2})^+
       \simeq C_V[n].
\]
Here unramified means zero residues at the prime divisors
of $V$. In particular, for type $E$ over $K$ and $n=3$
the group on the left has dimension at most two over
$\mathbb F_3$. Its vanishing is equivalent to the existence
of the required surface. The element corresponding to
$w_0$ maps under the Bloch--Ogus differential precisely
to $\theta_{w_0}$.
\end{prop}

\begin{proof}
Put $H=H^4(\bar V,\mathbb Z_\ell(2))^{\operatorname{Gal}(\bar F/F)}$
and let $\Lambda$ denote the cycle image. The symmetric
Chow group with $\mathbb Z_\ell$ coefficients identifies
with $\Lambda$ by the proof of Proposition~\ref{geom28chow}.
In arbitrary dimension $g$ use a dual set of products
of $g-2$ divisors in the numerical pairing there. All
geometric even degrees are spanned by products of divisors,
and the torsion argument applies at every such $\ell$.

With coefficients $\mu_n^{\otimes2}$ on the cohomology
terms, the coniveau spectral sequence gives the exact segment
\[
 H^3_{\rm et}(V)\longrightarrow H^3_{\rm nr}(F(V)/F)
 \xrightarrow{d_2}\mathrm{CH}^2(V)/n
 \longrightarrow H^4_{\rm et}(V).
\]
Indeed $E_2^{2,2}$ is the cokernel of the divisor maps
modulo $n$ by purity and Kummer theory, and the region
with first index larger than the second vanishes.

The first arrow vanishes on the plus part. By Hochschild--Serre
this part of the source is
$H^1(F,H^2(\bar V,\mu_n^{\otimes2}))$, because inversion
acts negatively on geometric third cohomology. Choose a finite
extension splitting the geometric divisor classes and the
roots of unity. Corestriction on this first Galois cohomology
is surjective, being the quotient on Frobenius coinvariants.
Over that extension the classes in question are sums of
cup products of constants of degree one with divisor classes.
Indeed the latter span $H^2(\bar V,\mu_n)$ by the integral
divisor theorem and torsion-freeness of third cohomology.
Such products vanish at the generic point, also after
corestriction.

In degree four the plus part injects into geometric cohomology
by the same sign argument. Since $H$ is saturated, the kernel
of the last arrow on the plus part is
$(\Lambda\cap nH)/n\Lambda$, canonically $(H/\Lambda)[n]$
by dividing by $n$. In type $E$, $3H\subseteq\mathcal T_4(E)
\subseteq\Lambda$ and the stated bound follows. The last
identification follows from $\operatorname{cl}(q_*y)=3w_0$.
\end{proof}

\subsection{A divisor of index three on the quotient threefold}\label{surf28sec}
The missing surface can also be sought one dimension lower.
The reduction gives a numerical condition on a divisor and
a rational lifting problem. The distinction between rational
and everywhere defined lifts is necessary.

Over the normalized field $K$ of Theorem~\ref{glued27main} let
$Y\subset A_K$ be the elliptic subvariety of rational normalized
order three, and write $\pi:A_K\to X=A_K/Y$ for the quotient.
Indeed the two rational factors are cut out by coprime
cyclotomic polynomials, so an integral multiple of the rational
projector has the required image. The integral pullback of
first cohomology identifies $H^1(\bar X,R)$ with $D$ because
the kernel is connected. For a divisor $D_0$ on $X$ write
\[
                n(D_0)=\chi(X,\mathcal O_X(D_0))
                       =\deg(D_0^3)/6
\]
by Riemann--Roch on an abelian threefold. Use the same cubic
polynomial on divisor classes with $3$-adic coefficients.

\begin{thm}[Projection and rational lifting]\label{surf28criterion}
In type $E$ every invariant degree-four class $w$ over $K$
satisfies
\[
     3\mid n(\pi_*w),\qquad
     \deg(w^2)\in R^\times
       \quad\Longleftrightarrow\quad v_3(n(\pi_*w))=1 .
\]
The cycle map of Theorem~\ref{glued27main} in codimension two
is surjective if and only if there exist an integral divisor
$i:D_0\hookrightarrow X$ over $K$, a positive integer $m$
prime to three and a rational map $g:D_0\dashrightarrow A_K$
defined over $K$ such that
\[
         v_3(n(D_0))=1,\qquad \pi g=[m]_X i .
\]
Equivalently, the elliptic torsor over $K(D_0)$ obtained by
restricting $\pi$ has period prime to three. The divisor
must be singular. If it is normal, the graph closure of
$g$ must contain a translate of $Y$ above a geometric point
of $D_0$.
\end{thm}

\begin{proof}
Use the basis of type $E$ and put $e_{ij}=e_i\wedge e_j$.
Suppress the twists by normalized Frobenius. In fiber integration
one retains the coefficients on $e_{ij}\wedge u\wedge v$,
up to a common unit. Indeed the classes of $u,v$ restrict
to a basis on $Y$, and all terms containing fewer than two
such entries push to zero by the projection formula. The
fixed part of $\bigwedge^2D$ has basis
\[
\begin{aligned}
 r_1&= e_{03}+e_{14}+e_{25},\\
 r_2&= e_{02}+e_{04}+e_{13}+e_{15}-e_{23}+e_{24}+e_{35},\\
 r_3&= e_{01}+e_{05}+e_{12}-e_{13}+e_{23}-e_{24}+e_{34}+e_{45}.
\end{aligned}
\]
These vectors are fixed, their coordinates at $03,02,01$
form the identity, and the rational fixed dimension is three
by pairing inverse eigenvalues. Write $a,b,c$ for the three
coordinates of the retained coefficients. In the basis volume
the Pfaffian of $ar_1+br_2+cr_3$ is
\[
 P=-a^3+3ab^2-3abc+3ac^2+b^3-6b^2c+3bc^2+c^3 .
\]
It differs from $n(\pi_*w)$ by a unit factor, accounting for
both volume choices.

For completeness the saturated kernel elimination of
Section~\ref{glued27sec} in degree four gives the following
three rows, with columns in the order of
\texttt{glued27.py}.
\[
 \begin{pmatrix}
 0&0&0&3&0&0&-2&-5\\
 0&0&0&0&0&0&1&0\\
 0&0&0&0&0&0&0&1
 \end{pmatrix}.
\]
In the same basis the intersection matrix modulo three is
twice the outer product of the first row with itself, using
the ordered volume on $M$. These two small matrix checks
are given in \texttt{surf28.py}. Explicitly, take the
coefficients of each fixed column on the three subsets
$0367,0267,0167$, and compute its pairing with every other
column by summing signed products on complementary subsets.
Consequently $a\equiv b+c\pmod3$, and unit square is
equivalent to $a\not\equiv0\pmod3$. Substitution of
$a=b+c+3t$ gives
$P\equiv 3(b^3+c^3)\equiv3a\pmod9$.
This proves the first statement.

Given a surface of unit square over $K$, its projected
cycle must be $m[D_0]$ for an integral divisor. The first
statement and homogeneity force $3\nmid m$ and
$v_3(n(D_0))=1$. Sum the points of its generic fiber with
multiplicity in the abelian variety. This gives a rational
point over $K(D_0)$ projecting to $m$ times the generic
point. For inseparable degree $p^j$ one first multiplies
by $p^j$ to descend to the separable subextension, using
relative Frobenius followed by Verschiebung, and then sums
over the separable embeddings. Conversely push the graph
closure of such a map $g$ to $A_K$. The projected cycle
has class $[m]_{X*}[D_0]=m^4[D_0]$ by push-pull and
$[m]^*=m^2$ on degree two. Its cubic invariant still has
valuation one, so the surface cycle has unit square. The
equivalence over the original field follows by divided
trace as in Theorem~\ref{glued27main}, first descending
each original invariant after obtaining surjectivity over
$K$. The torsor formulation follows from the connecting
homomorphism $X(K(D_0))\to H^1(K(D_0),Y)$.

Finally $D_0$ is ample, since an effective divisor of
nonzero top self-intersection on an abelian variety is ample.
Thus $X\setminus D_0$ is affine. Artin vanishing and
Poincar\'e duality on this smooth affine threefold give
$H^j_c((X\setminus D_0)_{\bar K},R)=0$ for $j<3$,
first with finite coefficients and then by passage to
the inverse limit. The restriction on first cohomology
from $X$ to $D_0$ is therefore an isomorphism, even if
the divisor is singular. A globally defined lift $g$ would
make
\[
     m^{-1}(i^*)^{-1}g^*: H^1(\bar A,R)\to H^1(\bar X,R)
\]
an equivariant retraction of $\pi^*$, contradicting the
nonsplit type $E$. On a smooth divisor the rational map
extends by Weil's extension theorem for maps to abelian
varieties. On a normal divisor the proper birational
graph projection cannot be quasi-finite, since it would
then be finite and an isomorphism. A positive-dimensional
fiber lies in a translate of $Y$ and contains that entire
curve, proving the last assertion.
\end{proof}

\subsection{The smallest cup rank of a unit-square class}
The projection calculation also restricts the topology of
any surface that could supply the missing direction. For
$w\in K_4$ define $\rho(w)$ as the rank over $\mathbb Q_3$
of the pairing
\[
  (\alpha,\beta)\longmapsto \alpha\wedge\beta\wedge w
       \quad\text{on }\bigwedge^2 M ,
\]
using the ordered volume for the value.

\begin{thm}[A gap in the cup ranks]\label{surf28rank}
For every class of unit square in type $E$ one has
$\rho(w)\in\{22,27,28\}$. The minimum $22$ is attained
on the invariant lattice, even with the rank unchanged
modulo three. In particular, a smooth projective surface
mapping generically finitely onto a surface of unit square
has second Betti number at least $22$. If that number
is at most $26$, the cup rank of the image is exactly $22$.
\end{thm}
\begin{proof}
Over $\mathbb Q_3(\zeta_9)$ order the eigenvectors as
$p_i,q_i$ for $1\le i\le4$, with respective exponents
$h_i,-h_i$ modulo nine, where $(h_1,h_2,h_3,h_4)=(1,4,7,6)$.
Put $d_i=p_i\wedge q_i$, $P=p_1\wedge\cdots\wedge p_4$
and $Q=q_1\wedge\cdots\wedge q_4$. The eight fixed
basis monomials give
\[
 w=\sum_{i<j}a_{ij}d_i\wedge d_j+cP+c'Q .
\]
All six $a_{ij}$ are nonzero. Indeed the projection of
Theorem~\ref{surf28criterion} is nonzero and uses exactly
the three pairs containing $4$. Conjugation over $\mathbb Q_3$
permutes these three directions transitively. For the other
three apply the same lattice calculation to the dual lattice
and the class obtained by contraction with the volume.
This replaces each pair by its complement and preserves
unit square. The dual lattice is of type $E$ by the
rational orders and the Jordan lengths. The projection
calculation only uses the lattice, so also applies to
this dual realization.

The twelve off-diagonal vectors $p_i\wedge q_j$ for $i\ne j$
pair nontrivially with their reversals and with no other
basis vectors. On the four $d_i$ the matrix has zero
diagonal and $ij$ entry $a_{kl}$, where $kl$ is the complementary
pair. Every principal minor of size three is nonzero. The
remaining twelve vectors group into three blocks according
to the partitions $ij|kl$ into two pairs. Each block is a
symmetric matrix with two zero diagonal blocks and off-diagonal
block, up to ordering,
\[
       \begin{pmatrix}-a_{kl}&\epsilon c'\\
                       \epsilon c&-a_{ij}\end{pmatrix},
\]
where $\epsilon$ is the sign of $ijkl$. This follows by grouping
$p_i\wedge p_j,q_k\wedge q_l$ on one side and
$q_i\wedge q_j,p_k\wedge p_l$ on the other.
Conjugation acts transitively on the three partitions and
preserves this grouping up to swapping the two sides.
If the off-diagonal blocks are invertible the total rank
is $27$ or $28$. Otherwise all three have rank one and
$a_{ij}a_{kl}=cc'\ne0$ for every partition. Expanding the
determinant of the matrix on the $d_i$ gives $-3(cc')^2$.
The total rank is then $12+4+6=22$.

Here is an integral witness for the lower endpoint. Use
the map $L:S\to M$ of Theorem~\ref{glued27transport}.
In the split basis, let $[ijkl]$ denote the corresponding
ordered fourfold wedge and put $d=r_1+r_2$. Define
\[
\begin{aligned}
 Z={}&[3456]+[1357]+[0247]+[0246]\\
     &-[1236]-[0156]-[0457]-[1237]-[0126]-[0157]-[2347],\\
 w_*={}&\tfrac13(\bigwedge^4 L)
       \left(\tfrac12d\wedge d+d\wedge e_6\wedge e_7+Z\right).
\end{aligned}
\]
Here $e_6,e_7$ denote the last two split basis vectors.
Expanding the numerator shows that all its coefficients
are divisible by three. The resulting class is fixed, its
square in the ordered volume is eight and its retained
two-form is $d$, of Pfaffian three. For a reproducible rank
check, form the 28 columns $w_*\wedge e_i\wedge e_j$
in the target basis, $i<j$. Elimination gives 22 pivots
over the rationals and 22 modulo three. The script
\texttt{surf28.py} checks these statements including
divisibility before taking the quotient. This calculation
exhibits an invariant and makes no division in a Chow group.

Finally for a generically finite map $f:T\to A_K$ onto
the given surface, the projection formula identifies the
pairing up to the nonzero degree with one factoring through
$H^2(\bar T,\mathbb Q_3)$. This proves the Betti bound.
\end{proof}

For comparison, the complex Schoen surfaces in their Albanese
fourfolds have $K^2=16$, $p_g=5$, $q=4$
\cite[Section~3]{surf28beau}. Noether's formula gives
$c_2=8$, hence $b_2=22$, and the normal bundle sequence
gives self-intersection $K^2-c_2=8$. The coincidence of
Betti numbers with the lower endpoint suggests a family
to investigate. The ordered volume above need not be the
geometric volume. This calculation alone gives neither a specialization
with the required Frobenius lattice nor an algebraic representative
of $w_*$.

\subsection{An integral Schoen model for the exceptional action}
\label{aux28:schoen}
The numerical agreement with Schoen surfaces extends to the
polarized lattice and to the fourth exterior power. This
distinguishes an integral compatibility statement from the
descent of a cycle. For the role of Schoen surfaces in a different one-cycle question see also \cite{hm28}. The geometric input for this model is
Schoen's special fiber in a square of a genus-two Jacobian
\cite{aux28sch}, with its Weil structure and polarization
as calculated by van Geemen \cite[Section~6]{aux28vg}.

Let $\zeta$ be a primitive cube root of unity, $O=\mathbb Z[\zeta]$,
$\varpi=1-\zeta$ and $\delta=\zeta-\zeta^2$. On a free
$O$-module of rank four with coordinates $x+\zeta y$,
write $x_i,y_i$ for the integral coordinate forms.
For a quadruple $t$ of one-forms put
$Q(t)=t_1\wedge t_2+t_3\wedge t_4$. Set
\[
 l=Q(x),\quad m=Q(y),\quad h=Q(x+y)-l-m,\quad
 \Omega=2l+2m-h,\qquad
 W=lm+\tfrac12(l+m-h)^2 .
\]
Products of forms denote exterior products. On the homology
lattice of $J\times J$ for a genus-two Jacobian $J$ in
symplectic coordinates, $l,m$ are the two theta classes,
and $l+m-h$ is the pullback of theta by subtraction. Thus
$W$ is the class of $(C\times C)+\Delta_J$ for a theta
curve $C$. In the product orientation $W^2=8$, since
$(C\times C)^2=4$, $\Delta_J^2=0$ and
$(C\times C)\cdot\Delta_J=2$.

\begin{prop}[Integral compatibility]\label{aux28:model}
There is an order-nine automorphism of this lattice
preserving $\Omega$ and $W$, whose action on the dual
over $\mathbb Z_3$ has type $E$. It is $O$-linear of
determinant one. The alternating form $\Omega$ has
elementary divisors $1,1,3,3$.
\end{prop}
\begin{proof}
Write $f_1,\ldots,f_4$ for the standard basis of $O^4$ and
put
\[
 b=(f_1+f_2+f_3+f_4)/\varpi,\qquad
 \Lambda=O^4+Ob,\qquad
 U(a_1,a_2,a_3)=(\zeta a_3,a_1,a_2),\quad
 t=U\oplus\zeta^2 .
\]
Then $(t-1)b=-f_1+\zeta^2 f_4$, so $t$ preserves
$\Lambda$. It has $O$-determinant one, rational characteristic
polynomial $\Phi_9\Phi_3$ and order nine. In the coinvariants
of $O^4$ the first three basis vectors coincide and both
this common class and $f_4$ are killed by $\varpi$. The
extra relation from $(t-1)b$ identifies the two classes.
Also $3b\in\varpi O^4$. Thus the coinvariants of
$\Lambda$ have exponent three and order nine by the
determinant of $t-1$. Modulo three there are two Jordan
blocks. The sixth power of $t-1$ on $b$ reduces to
\[
 (t^3-1)^2 b=\varpi(f_1+f_2+f_3)\notin 3\Lambda ,
\]
where the nonmembership follows by reducing $f_1+f_2+f_3$
modulo $\varpi O^4$ and comparing with $\varpi b$.
The lengths are therefore seven and one, unchanged on
the dual.

On the rational space consider the skew-Hermitian form
with matrix $(U^{-1}-U)\oplus\delta$, conjugate-linear
in the first slot. It is $t$-invariant. In the following
$O$-basis of $\Lambda$ its matrix consists of two standard
alternating blocks with upper-right entry one.
\[
 f_1,\qquad f_2,\qquad
 f_3+f_1-\zeta^2 f_2-b,\qquad \zeta^2(f_2-b).
\]
Indeed the first two vectors pair to one, the last two
are orthogonal to the first pair and pair to one, and
all four diagonal entries vanish by substitution.
The change from $f_1,f_2,f_3,b$ has unit determinant.
In these coordinates the trace of the form is $\Omega$,
with the stated elementary divisors by the Smith form of
$\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$.

Finally set $Q_+=Q(x+\zeta y)$ and $Q_-=Q(x+\zeta^2 y)$.
Expansion gives
\[
             6W=\Omega^2+\zeta Q_+^2+\zeta^2 Q_-^2.
\]
The last two squares are twice the volume forms for
the two embeddings of $O$. Both are fixed by the determinant
condition. The identity proves invariance of the already
integral class $W$ because the exterior lattice is torsion free.
\end{proof}

This model gives a specific sufficient specialization test.
Suppose that over an extension of $K$ of degree prime to
three one can specialize the Schoen cycle, with its numerical
self-intersection eight, to a cycle defined over that extension
on a fourfold with the same normalized Frobenius lattice
as $A_K$ after base change. Then Theorem~\ref{glued27main}
applies to $A_K$. Indeed Tate's theorem and approximation
modulo three realize an isomorphism of first cohomology by
a prime-to-three isogeny. Pullback preserves unit square
and divided trace descends the class. At the lattice level
the proposition realizes exactly the required order-nine
action. It does not make that action an automorphism of
the special fiber $J\times J$ preserving its surface.
Even an invariant cohomology class on a geometric special
fiber would not imply the stated field of definition.

\paragraph{Identifying the minimum-rank tensor.}
There is an explicit link between Proposition~\ref{aux28:model}
and Theorem~\ref{surf28rank}. Put
\[
        G=s^3b^2,\qquad H=(\bigwedge^2L)(d+e_6\wedge e_7),
\]
where $b$ is the order-three operator in the proof of
Theorem~\ref{glued27main}. Let $B$ be the following change
of basis on the dual of the type $E$ lattice. Its columns
give the new basis in the old coordinates.
\[
 B=\begin{pmatrix}
1&0&1&-1&0&1&-1&0\\
0&0&-1&0&0&0&1&0\\
0&0&0&0&0&0&0&-1\\
0&1&-1&0&-1&-1&0&1\\
0&0&1&0&0&0&0&0\\
0&0&0&-1&0&0&0&1\\
0&0&-1&1&0&-1&2&0\\
0&0&1&-1&1&1&-1&-1
\end{pmatrix}.
\]
Its determinant is one. With $x,y$ the coordinate forms in
the new basis, direct substitution gives
\[
 B^{-1}G^{\mathsf t} B=\begin{pmatrix}0&-I_4\\ I_4&-I_4\end{pmatrix},
 \qquad B^*H=\Omega,\qquad B^*w_*=W .
\]
Indeed each old coordinate is replaced by the linear
combination on the corresponding row of $B$. Expansion
gives $2l+2m-h$ and $lm+(l+m-h)^2/2$ respectively.
These identities are also checked in \texttt{surf28.py}.
Thus the tensor attaining rank $22$ has precisely the
Schoen expression in an oriented integral basis.
The orientation here compares two based lattices and
does not determine the geometric trace on $A_K$.

\section{A surface with an order-nine symmetry}\label{main28sec}
The problem left by Theorem~\ref{glued27main} concerns a
single surface class. We construct an actual surface in
characteristic zero and compute the square of its Albanese
cycle using the complex calculation in \cite{Alb30}. Its symmetry permits specialization
and twisting even when ninth roots of unity are unavailable
over the base. The integral comparison with Schoen's model
in the preceding section motivates the equations. The proof
uses the equations directly, independently of that comparison
and of the Chow and unramified criteria.

The underlying projective model is inspired by the canonical
images in \cite{cmr28,aux28rrs}. The exponent nine is essential
both in prescribing the symmetries of the equations and in
distinguishing the two cyclotomic pieces on first cohomology.
In this section $S$ denotes the smooth covering surface.
References to the three lattice types $S,I,E$ retain their
meaning from Section~\ref{glued27sec}.

\subsection{A forty-nodal model with a ninth-order symmetry}
\label{aux28:nodes}
We now construct a surface on which the cyclic symmetry is
geometric. The equations arise from separating terms of
weights four and minus five. The complete intersection
description of canonical images of Schoen surfaces motivates
the search \cite{aux28rrs}. We do not need to assume that
the resulting point belongs to a particular moduli component.

In projective coordinates $a,b,c,d,e$ of respective weights
$-2,-1,0,1,2$, use the following equations over $\mathbb Z[1/6]$
\[
 \begin{aligned}
 Q_0&=ae+bd+c^2,&
 G&=-\tfrac43bde^2-\tfrac13c^2e^2+2cd^2e+d^4,\\
 H&=ab^3-3a^2bc-3a^3d,&
 X&=V(Q_0,G+H)\subset\mathbb P^4.
 \end{aligned}
\]
For a primitive ninth root $\xi$ write $t$ for multiplication
of each coordinate of weight $j$ by $\xi^j$. This preserves
$X$ since both weights of the quartic agree modulo nine.

\begin{prop}[The singular points]\label{aux28:forty}
In every geometric fiber of this model the singularities are
exactly forty ordinary double points. Four are on the line
$a=c=d=0$ and the other thirty-six form four free $t$-orbits.
\end{prop}
\begin{proof}
On $e=1$ eliminate $a=-bd-c^2$. Where $d\ne0$, put
$b=xd^3,c=yd^2$. The equation divided by $d^4$ is
\[
 g+d^9 h_0=0,\qquad
 g=(-4x-y^2+6y+3)/3,\qquad
 h_0=-(x+y^2)\bigl(x^3+3(x+y^2)xy-3(x+y^2)^2\bigr).
\]
Differentiation in $d$ forces $g=h_0=0$ at a singular
point. Write $x_0=(-y^2+6y+3)/4$. Then
\[
 h_0(x_0,y)=3P(y)^2/256,\qquad P(y)=(y+1)(y^3+9y^2-9y-9).
\]
Direct polynomial elimination gives
$\operatorname{disc}(P)=2^{12}3^6$ and
$\operatorname{Res}_y(P,\partial_xh_0(x_0,y))=-3^9$.
Each root supplies the nine distinct solutions of
$d^9=4/(3\partial_x h_0(x_0,y))$. The $y$-derivative
also vanishes there since $h_0(x_0,y)$ has a double zero.
With local coordinates $g,y-y_0,d-d_0$, the quadratic
term has a nonzero $g(d-d_0)$ coefficient and a nonzero
$(y-y_0)^2$ coefficient, with no other term containing
$d-d_0$. These points are nodes. The action fixes $x,y$
and multiplies $d$ by $\xi^{-1}$ in this chart.

For $e=1,d=0$ the equation becomes
$c^2(-b^3-3bc^3-1/3)=0$. The two derivatives in $b,c$
exclude singular points with $c\ne0$. At $c=0$ the
$d$-derivative gives $b(3b^3+4)=0$. The determinant
of the Hessian in $b,c,d$ along the line equals
$32(3b^3+1)^3/27$, nonzero at those four points.

Finally on $e=0,d=1$ eliminate $b=-ae-c^2$. The
restriction of the quartic is $-ac^6+3a^2c^3-3a^3+1$.
Its $a,c$ derivatives are $-(c^3-3a)^2$ and
$-3ac^2(2c^3-3a)$, which do not vanish together on
this locus. At $e=d=0$ only the coordinate points of
$a$ and $b$ remain, both smooth by the two gradients.
This proves the count. The complete intersection is
geometrically connected and normal by the isolated
singularities and the complete intersection property,
hence geometrically integral.
\end{proof}

\paragraph{Evenness and the smooth double cover.}
Work over $\mathbb Q$ and check the following geometric properties after base change to $\mathbb C$. Write $\iota$ for the covering involution defined below. The nodes form an even set. More precisely,
the normalization $S$ of $X$ in
\[
                    \mathbb Q(X)\bigl(\sqrt{G/e^4}\bigr)
\]
is smooth and finite of degree two over $X$. It is unramified
over the smooth locus and ramifies over every node. The
diagonal order-nine action lifts with order nine.

To see this, first compute the divisorial zeros of $G$ on $X$.
In the chart $e=1$, $d\ne0$, the equations for their scheme are
$g=h_0=0$. Upon eliminating $x$ by the linear equation $g=0$,
the second equation becomes
\[
                 3(y+1)^2(y^3+9y^2-9y-9)^2/256=0 .
\]
Every component therefore has even multiplicity. If $e=0$,
then $G=0$ forces $d=c=0$, and $H=0$ leaves only two points.
With $e=1,d=0$ the only remaining curve is $a=c=d=0$.
At its generic point $a=-(bd+c^2)$, and
$H=a(b^3-3abc-3a^2d)$ with the second factor a unit.
Thus imposing $H=G=0$ gives $d=-c^2/b$ and
$(c+d^2)^2=0$, since $G=(ce+d^2)^2+4ae^3/3$ on the quadric.
The multiplicity here is also two.

At the nodes with $e=1,d\ne0$ the function $G$ has order
one by the nonzero $x$ derivative of $g$. At the other
nodes with $b\ne0$ its linear part is $-4bd/3$ in the
same affine chart. At the coordinate point $e=1$ with all
other coordinates zero, $G=-H$ on $X$, with initial term
$(bd+c^2)b^3$. Its class is nonzero modulo the tangent-cone
equation $4bd+c^2=0$. Hence the order is five. Blowing up
the nodes resolves $X$ and the orders just computed are
the multiplicities on the exceptional curves. If $E_i$
are these disjoint curves, the divisor of $G/e^4$ on the
resolution is consequently $2D+\sum_i E_i$ for an integral
divisor $D$. In particular the square root gives a connected
geometric double cover. In regular local coordinates it is
obtained by extracting a square root of a unit off the $E_i$
and of a unit times a local parameter along them. It is
smooth, and each reduced inverse image of an $E_i$ has
self-intersection $-1$. Contracting these curves gives
the stated smooth finite cover by Stein factorization.
Finally $G/e^4$ transforms by a ninth root of unity. Taking
its unique square root among the ninth roots lifts the action. Explicitly $G/e^4$ has weight $-4$, so the square root has weight $-2$.

The canonical class of $S$ is the pullback of the hyperplane
class by adjunction and the absence of divisorial ramification.
Thus $K_S^2=16$. The resolution of $X$ has
$\chi(\mathcal O)=6$ by the complete intersection sequence
and rationality of the nodes. For the smooth double cover
of the resolution the trace-free summand is
$\mathcal O(D)$, with $D^2=-20$ and $D\cdot K=0$.
Riemann--Roch and invariance under contraction give
$\chi(\mathcal O_S)=2$ and $c_2(S)=8$. In particular
$p_g(S)\ge5$ by pullback and $q(S)=p_g(S)-1\ge4$.

In fact $p_g(S)=5$ and $q(S)=4$. The only quadrics through
the nodes are multiples of the defining quadric. To check
this, separate a quadric into eigenforms for the diagonal
action. Distinct weights of degree-two monomials between
$-4$ and $4$ remain distinct modulo nine. On the line
$a=c=d=0$ there are four nodes, so the coefficients of
$b^2,be,e^2$ vanish. After eliminating $ae$ by the quadric,
the remaining weight groups are
\[
    a^2,\quad ab,\quad ac,\quad (ad,bc),\quad
    (bd,c^2),\quad cd,\quad(ce,d^2),\quad de .
\]
In the chart above, the nodes occur at the four distinct
values of $y$ already displayed, with
$x=(-y^2+6y+3)/4$ and $a=-3(y+1)^2d^4/4$.
The singleton groups have a nonzero value somewhere.
For $(ad,bc)$ use $y=-1$ and any other value. For
$(bd,c^2)$ use the independence of $x,y^2$ as polynomials
of degree at most two on four distinct points.
For $(ce,d^2)$ use the independence of $y,1$.
This proves the assertion on quadrics.

Any anti-invariant canonical section for the covering
involution vanishes at its fixed points, since the
canonical bundle is equivariantly pulled back from $X$.
Its square descends to a section of $\mathcal O_X(2)$
vanishing at every node. Such a section comes from a
quadric by the complete intersection sequence and hence
vanishes identically. Thus all canonical sections are
pullbacks, proving the equalities.
\paragraph{The character on the double cover.}
The lift on the square root of $G/e^4$ multiplies it by
$\xi^{-2}$, since the radicand has weight $-4$. Thus the
cyclic subgroup is Galois stable. The point above the
$e$-axis is rational over $\mathbb Q$, as its geometric fiber
has just one point, and is fixed by the lift. For the
following calculation work over $\mathbb C$.
For the order-nine lift, still denoted by $t$, the exponents
of $\xi$ on canonical forms in the order $a,b,c,d,e$ are
$3,4,5,6,7$. Indeed the projective residue form contributes
the sum of the five coordinate weights minus the weights
of the two equations, namely $-4$ modulo nine. We claim that
the exponents on holomorphic one-forms are $1,2,3,4$, each
once. In particular the rational characteristic polynomial
on first cohomology is $\Phi_9\Phi_3$.

Only the coordinate points of $a,b,e$ are fixed on $X$.
Over each of the first two points both preimages are fixed,
since the order is odd. The tangent weights at the first
point are $(1,2)$ from $b,c$, and at the second $(1,3)$
from $c,e$. The last point is a node. Its cotangent space
has weights $-3,-2,-1$ from $b,c,d$ in the chart $e=1$.
At the point above it the involution acts by minus one
on the tangent plane, as it has isolated fixed locus.
The cotangent space of the node is the symmetric square
of the two-dimensional cotangent space upstairs.
The only pair of weights modulo nine giving this triple is
$(3,4)$.

Put $z=\xi$. The holomorphic Lefschetz formula for
$\mathcal O_S$ \cite{aux28ab} gives
\[
\begin{aligned}
 1-\operatorname{Tr}(t^*\mid H^1(S,\mathcal O_S))
    +\sum_{j=3}^7 z^{-j}
 &=\frac{2}{(1-z)(1-z^2)}
    +\frac{2}{(1-z)(1-z^3)}
    +\frac{1}{(1-z^3)(1-z^4)}\\
 &=1-\sum_{j=1}^4z^{-j}+\sum_{j=3}^7z^{-j}.
\end{aligned}
\]
The second equality follows by clearing denominators and
using $z^6+z^3+1=0$. Conjugating gives the claimed trace
on holomorphic one-forms. To recover multiplicities, subtract
$Z+Z^2+Z^3+Z^4$ from the multiplicity polynomial with
exponents between zero and eight. The difference is
divisible by $1+Z^3+Z^6$, so its coefficients are constant
on each residue class modulo three. Each class has at
least one position absent from the proposed character,
so all three constants are nonnegative. Their sum is zero
by the dimension. This proves the claim.
\subsection{The complex input to specialization}
We recalled the equations and local node calculation because they
control the integral model below. We use the complex theorem
of \cite[Theorem A]{Alb30} for this same cover. For the
Albanese map $u:S\to J$ of the smooth complex surface, one has
\begin{equation}\label{unit28}
             \int_J (u_*[S])^2=8\equiv2\pmod3.
\end{equation}
That calculation uses the elliptic quotient, the eight isolated
fixed points and a genus-four pencil. It is independent of the
arithmetic descent and of algebraicity on powers. The character
on first cohomology follows already from the trace above.

\subsection{Two routes to specialization}
The explicit model has good reduction away from two and
three. For the final theorem we also give an argument on
the Albanese variety alone. It works at two, without
asserting smooth reduction of the covering surface there.
\paragraph{Good reduction of the covering surface.}
The same equations give a smooth projective model of $S$
over $\mathbb Z[1/6]$, with the lifted symmetry after adjoining
$\xi$. In particular there is no further restriction at five
or eleven. Here are the local details to ensure that the
normalization used in the construction commutes with passage
to these fibers.

The complete intersection is flat over the indicated base
by the constant complete intersection Hilbert polynomial.
It is normal by the complete intersection property and
regularity in codimension one. The forty nodes form a finite
\'etale subscheme, by the explicit root descriptions in
Proposition~\ref{aux28:forty}. Normalize in the double
extension defined by $G/e^4$. This is finite by excellence.
On the relative smooth locus the divisor has even orders
in codimension one. Indeed the horizontal orders were
computed over characteristic zero and the vertical orders
are zero by geometric integrality and the equations.
The local rings here are factorial, so locally the cover
is obtained by extracting a square root of a unit.

At a geometric point of the nodal subscheme, work over a
complete strictly henselian unramified discrete valuation
ring $R_0$ with algebraically closed residue field, completing
also along that point. Translating by the node section,
the nondegenerate quadratic term and the formal Morse lemma
give the local ring
\[
 B=R_0[[x_1,x_2,x_3]]/(x_1x_2-x_3^2)
   =R_0[[u,v]]^{\{\pm1\}},\qquad
 (x_1,x_2,x_3)=(u^2,v^2,uv).
\]
Indeed the constant and linear terms vanish on the section,
the unimodular quadratic form splits after this base change,
and higher terms are removed successively using its first
derivatives. Normalization is compatible with the indicated
strict henselization and completion by excellence.
The double extension is still nonsplit over the fraction
field of $B$. The order along the exceptional divisor
of the blowup of the node section is odd, by the same
initial forms of orders one or five used above.

For completeness, let $B'=R_0[[u,v]]$. Its spectrum minus
$u=v=0$ maps by a connected \'etale double cover to the
complement of the node section in $\operatorname{Spec}B$.
Pulling our cover to this open subset of $\operatorname{Spec}B'$
gives a split cover. Indeed a quadratic extension unramified
at all height-one points of the factorial ring $B'$ is
defined by a unit up to squares, and every unit here is a
square by Hensel's lemma. Hence the nonsplit quadratic
extension of $\operatorname{Frac}(B)$ is precisely
$\operatorname{Frac}(B')$. The local normalization is $B'$,
which proves relative smoothness and gives the same local
cover after reduction. Finiteness over $X$ gives projectivity.
The action extends by functoriality of normalization.
Smooth proper base change and comparison now identify the
integral $3$-adic cohomology, its cup products and the
action of $t$ with those of the complex model at every
prime $p\ge5$.

\subsection{Twisting the order-nine action over the prescribed field}
\label{geom28twist}
An auxiliary surface with an actual symmetry has a field-of-definition
advantage. The action need not be constant over the field of the
Tate problem. In particular, one must avoid adjoining ninth roots
of unity when that would cost a cubic extension.

\begin{thm}[Twist over a prime-to-three extension]\label{geom28twistthm}
Let $K$ be a normalized field of characteristic $p\equiv2\bmod3$.
Suppose that over a finite extension $F/K$ of degree prime to
three there is an abelian fourfold $J$, a codimension-two
cycle $Z$ on it and an order-nine affine automorphism $g$
of $\bar J$ preserving $\bar Z$ as a cycle, with Galois-stable
cyclic subgroup. An affine automorphism is a group automorphism
followed by translation.
Assume that the action $t$ induced on first cohomology has
characteristic polynomial $\Phi_9\Phi_3$.

Then $J$ is supersingular. Over an extension of $F$ of degree
dividing four there is a twist of $(J,Z)$ whose underlying abelian variety has
normalized Frobenius of order nine with the same two rational
cyclotomic subspaces and the same integral type $S,I$ or $E$
as $t$. If $Z$ has square
prime to three, that type is necessarily $E$, and the conclusion
of Theorem~\ref{glued27main} holds for every fourfold of
type $E$ over $K$.
\end{thm}

\begin{proof}
Write $u$ for Frobenius on first cohomology divided by
$\sqrt{|F|}$ and $utu^{-1}=t^d$. Replacing $F$ by its
quadratic extension if needed kills the sign of $d$, so
$d\in\{1,4,7\}$. For ninth-root scaling over a square field
this is automatic since the exponent is the field size or
its inverse modulo nine. The two rational summands are
preserved by $u$. The rational geometric endomorphisms
commuting with $t$ form
$\mathbb Q[t]=\mathbb Q(\zeta_9)\times\mathbb Q(\zeta_3)$.
Indeed the cohomological centralizer has dimension eight
because the roots are distinct, and these endomorphisms
already account for eight dimensions. Here we identify
endomorphisms with their pullback operators, reversing
composition when necessary.

Now $u^3$ commutes with $t$. Its coordinates in the two
fields have complex absolute value one at every embedding,
by the Weil bounds, and are units away from $p$ by the
integrality of Frobenius and Verschiebung. Every prime above
$p$ is fixed by complex conjugation since $-1$ is a power of
$p$ modulo nine. The product of each coordinate with its
conjugate is one, so every valuation over $p$ is zero.
Kronecker's theorem makes the coordinates roots of unity.
This proves supersingularity.

On the order-three summand $u$ commutes with $t$ and is a
root of unity in $\mathbb Q(\zeta_3)$, by applying the
centralizer calculation to the corresponding rational projector
times $u$. On the order-nine summand, if $d=1$, $u$ is a
root of unity in $\mathbb Q(\zeta_9)$. If $d\ne1$, $u^3$
is a root of unity in the subfield fixed by $d$, namely
$\mathbb Q(\zeta_3)$. Passing to a further quadratic extension
if necessary removes the signs. Thus on the order-three
summand $u=t^v$ for some $v$, and on the order-nine summand
$u^3=t^{3b}$ for some $b$.

Choose $a$ modulo three different from $-v$ and $-b$.
For the twist with normalized action $t^a u$ the order-three
summand still has order three and on the other summand
\[
 (t^a u)^3=t^{a(1+d+d^2)}u^3=t^{3(a+b)}.
\]
The latter equality uses $1+d+d^2\equiv3\bmod9$. This
cube has no fixed vector on the order-nine summand.
The twist exists because the action on the finite group
$\langle g\rangle$ is continuous and any choice at a
procyclic generator defines a continuous cocycle by
taking a sufficiently divisible power. The affine action twists $J$ into a torsor under the twist
by its linear part. The torsor has a
rational point by Lang's theorem. A change of that point
only translates the cycle.

The two rational summands and their intersections with the
integral lattice have not changed. The index of the sum of
the intersections is respectively $1,9,3$ in $S,I,E$.
Indeed this index is the order of the image of the lattice
under $\Phi_3(t)$ modulo $\Phi_3(t)D$, by the kernel
description of the other summand and the three extension
relations. It distinguishes the types.

Finally the Gram ranks modulo three on the degree-four
invariants for $S,I,E$ are $0,0,1$. To check this, pair
the eight saturated kernel columns in each case by signed
complementary four-subsets as in Section~\ref{glued27sec}.
The three reductions are recorded in \texttt{geom28twist.py}.
Thus the unit-square hypothesis forces $E$. The target
fourfold keeps type $E$ under the prime-to-three extension,
since the rational summands are unchanged. Tate's integral
homomorphism theorem and approximation modulo three now
give a prime-to-three isogeny between the two fourfolds.
Pull back the cycle in the appropriate direction to obtain
a unit square. Surjectivity over the original field follows
by Theorem~\ref{glued27main} and divided trace.
\end{proof}

We transport the Albanese cycle while retaining its intersection number.

\begin{cor}[Specializing the Albanese cycle]\label{geom28spec}
Let $S$ be a smooth projective geometrically connected surface
over $\mathbb Q$ with Albanese fourfold $J$ and a zero-cycle
of degree $m$ prime to three defined over $\mathbb Q$.
Suppose $\bar S$ has an order-nine automorphism $\gamma$
generating a Galois-stable subgroup and acting on first
cohomology with characteristic polynomial $\Phi_9\Phi_3$.
If the geometric Albanese pushforward has square prime to
three, then the conclusion of Theorem~\ref{glued27main}
holds for every type $E$ in every characteristic
$p\equiv2\bmod3$, including two.
\end{cor}

\begin{proof}
Let $z$ be the zero-cycle. The map
$a_z:S\to J$ given by the Albanese class of $m[x]-z$ is
defined over $\mathbb Q$. Over the algebraic closure it is
an Albanese map followed by multiplication by $m$ and a
translation, so the square of $Z=(a_z)_*[S]$ is multiplied
by $m^8$. The automorphism $\gamma$ induces on $J$ the
affine transformation with linear part $\gamma_*$ and
translation the Albanese class of $\gamma_*z-z$.
These transformations compose functorially and preserve
$Z$ as a cycle by equivariance. For a surface with $K_S^2=16$
one may take the intersection of two canonical divisor
classes for $z$.

The algebra $\mathbb Q[\gamma_*]$ is a product of CM fields
of total degree eight, so $J$ has potential good reduction
at every prime by Serre--Tate \cite[Section~5]{geom28st}.
Fix $p$ as in the statement. We explain why obtaining good
reduction costs no residue field degree. In the absolute
Galois group of $\mathbb Q_p$ write $I$ for inertia and
$I_0$ for its kernel on $T_3J$. This is a normal subgroup
of finite index in $I$. Shrink it further by intersecting
with the kernel of the action on the finite cyclic group
of affine automorphisms. It remains normal in the full
Galois group. A lift of arithmetic Frobenius generates a
closed subgroup mapping isomorphically to
$\widehat{\mathbb Z}$, since sending one to this lift
defines a section of the residue projection. Together
with $I_0$ it gives an open subgroup meeting inertia in
$I_0$ and surjecting onto the residue group. Its field
is therefore a finite totally ramified extension, and $J$
has good reduction there by the N\'eron--Ogg--Shafarevich
criterion \cite[Theorem~1]{geom28st}.

On the resulting abelian scheme the affine automorphisms
extend after unramified base change, by the N\'eron mapping
property for the linear parts and properness for the
translations. The specializations of these maps retain
the Galois action and the characteristic polynomial by
smooth proper base change. Take closures of the components
of $Z$ and their special-fiber cycles with multiplicities.
This operation commutes with the extended automorphisms
and unramified base change. The resulting cycle over
$\mathbb F_p$ retains its self-intersection degree by
specialization of products and proper pushforward
\cite[Section~20.3]{geom28ful}. In particular the construction
requires no good model of $S$ at $p$. Base change to $K$
and apply Theorem~\ref{geom28twistthm}.
\end{proof}

\subsection{The surface over the original field}
The source constructed above has a rational point above
the $e$-axis. Indeed the node is rational and the geometric
fiber of the finite cover at that node has a single point.
We can therefore take the Albanese map based there over
$\mathbb Q$. Its equivariance for the order-nine group
follows from functoriality. The lift of the diagonal action
uses the unique square root in $\mu_9$, so Galois conjugation
sends the chosen generator to the corresponding power.
This proves the required stability of the cyclic subgroup
over $\mathbb Q$.

\begin{thm}[The exceptional surface]\label{finish28}
Let $A/k$ be a supersingular fourfold of type $E$ in
Section~\ref{glued27sec}. There is an integral surface on
$A$ over $k$ of self-intersection prime to three.
Consequently Theorem~\ref{glueintro} holds without any
hypothesis on a polarization or the parity of the field exponent.
\end{thm}
\begin{proof}
Equation~\eqref{unit28} supplies the hypothesis of
Corollary~\ref{geom28spec}. We describe explicitly the
selection of a component, to avoid confusing an invariant
class with an invariant cycle. Starting with $u_*[S]$,
specialize on an abelian scheme as in that corollary,
twist the resulting cycle and pull it back by the
prime-to-three isogeny of Theorem~\ref{geom28twistthm}.
This gives a cycle $Z'$ over a finite extension $k'/k$
of degree prime to three containing the normalized field
$K$. Its square is a unit by specialization, invariance
under the geometric identification of the twist and the
projection formula for the isogeny.

The invariants and the transfer submodule for $k'$ agree
with those for $K$. The action of $\operatorname{Gal}(k'/k)$
on their quotient is trivial by the common-residue argument
in Theorem~\ref{glued27main}. Thus the pushforward of $Z'$
under the field projection has residual class
$[k':k]\,\overline{Z'}$. In particular its second coordinate
in the residual plane is nonzero. Decompose this pushed
cycle over $k$ into integral components and select one with
nonzero second coordinate. Its square is a unit since the
plane has rank-one pairing. No division of an integral cycle
by three has been made.

Theorem~\ref{glued27main} gives surjectivity at three
in every degree after every finite extension. The other
types were settled there. For $\ell\ge5$ the rank argument
in Corollary~\ref{glued27odd} is independent of the
polarization. This proves Theorem~\ref{glueintro}.
\end{proof}

For example the obstruction $\theta_{w_0}$ in
Proposition~\ref{geom28chow} now vanishes. Proposition~\ref{geom28nr}
also gives vanishing of the inversion-fixed part of the
indicated unramified group for every supersingular abelian
variety of dimension two through four over a finite field
and every invertible odd prime power. This last implication
uses the separate comparison with Chow groups. It is not
an input to the construction.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{The obstruction on powers}}
{\centering\small\scshape The obstruction on powers\par}\nopagebreak
\section{From the exceptional surface to all powers}\label{fusion28sec}
Over the normalized field $K$ we give a two-class criterion
for all powers of a single fourfold of type $E$. We also
settle the multilinear part of degree four unconditionally.
The distinction between multilinear and exterior positions
at three is essential.

\subsection{The quotient by the cubic transfer}
Let $\Gamma=\langle s\rangle$ have order nine, let
$H=\langle s^3\rangle$, and let $R=\mathbb Z_3$. Work with
finite free $R$-modules with $\Gamma$-action. In a morphism
group factor out the relative traces
\[
                  h\longmapsto \sum_{j=0}^2 s^j h s^{-j}
                  \quad (h\text{ an }H\text{-map}).
\]
Write $\simeq_r$ for isomorphism in the quotient. This is
the integral tensor calculation used here in categorical
arithmetic tensor geometry. Composition with equivariant
maps, tensoring with an identity and taking partial traces
all commute with the displayed sum. The quotient is thus
a rigid tensor category over $\mathbb F_3$. An induced
module from $H$ becomes zero by taking the relative trace
of the projection onto its identity coset. For even total
degree the discarded invariant tensors are algebraic, by
the prime-order result over the cubic extension and
pushforward as in Section~\ref{glued27sec}. Calculations
are on the underlying lattices. Permuting cohomological
positions incurs the usual graded signs.

Use $U$ for the rank-seven summand of type $W$ defined by
$e_0,\dots,e_5,u$, omitting the separate fixed coordinate $v$.
Write $\mathbf1$ for the trivial lattice and $P_a$ for the
permutation lattice of a cyclic orbit of size $a$.

\begin{lem}[Three surviving summands]\label{fusion28table}
The following identities hold in the quotient.
\[
\begin{array}{lll}
 U^{\otimes2}\simeq_r\mathbf1,&
 U\otimes E\simeq_r E,&
 E^{\otimes2}\simeq_r\mathbf1\oplus U\oplus E,\\
 \bigwedge^2E\simeq_r U,&
 \bigwedge^3E\simeq_r E,&
 \bigwedge^4E\simeq_r\mathbf1\oplus U\oplus E .
\end{array}
\]
In particular $E$ occurs as an actual direct summand of
$E^{\otimes2}$ and $\bigwedge^3E$.
\end{lem}
\begin{proof}
Here are the computations before taking the quotient.
The columns $m_j$ give the multiplicities of blocks of
length $j$ for $s-1$ modulo three, with other lengths
absent. The column $f$ is the rational fixed dimension.
\[
\begin{array}{c|r|rrrr|l}
 &f&m_1&m_3&m_7&m_9&\text{integral decomposition}\\\hline
 \bigwedge^2E&4&0&1&1&2&U+P_3+2P_9\\
 \bigwedge^3E&6&1&1&1&5&E+P_3+5P_9\\
 \bigwedge^4E&8&2&0&2&6&\mathbf1+U+E+6P_9\\
 E\otimes E&8&2&1&2&5&\mathbf1+U+E+P_3+5P_9\\
 U\otimes E&6&1&1&1&5&E+P_3+5P_9\\
 U\otimes U&7&1&1&0&5&\mathbf1+P_3+5P_9
\end{array}
\]
Use the columns in the five-lattice presentation, taking
minors for exterior powers and Kronecker products for tensor
powers. With $r_j$ the rank of $(s-1)^j$ modulo three,
$m_j=r_{j-1}-2r_j+r_{j+1}$, with $r_9=r_{10}=0$.
The rational nullity of $s-1$ gives $f$. The largest matrix
in this table has size $70$. See \texttt{fusion28.py}.

For the last column apply \cite[Theorem~3]{class27}.
The possible reductions at three are the single blocks
of sizes $1,2,3,6,7,8,9$ and the pairs $(1,8),(2,7),(2,8),(1,7)$,
allowing repeated types of reduction. For the allowed
lengths only $\mathbf1,P_3,U,P_9,E$ remain. The last
has reduction $(1,7)$ and no fixed vector. Each of the
other four contributes one fixed vector. Thus the number
of copies of $E$ is $(\sum m_j-f)/2$ and all multiplicities
follow. Both permutation modules disappear in the quotient.
\end{proof}

The lattices $U,E$ are self-dual by the same list and
the Jordan lengths. The invariant spaces modulo traces
of $\mathbf1,U,E$ have dimensions $1,1,0$ respectively.
Indeed $U^H=U^\Gamma$ has rank one by its rational characters.
It follows by rigidity that
\[
 \dim_{\mathbb F_3}\operatorname{Hom}_r(X,Y)=
 \begin{pmatrix}1&1&0\\1&1&0\\0&0&2\end{pmatrix}_{X,Y},
 \qquad X,Y=\mathbf1,U,E
\]
in that order. Denote the perfect symmetric form on $E$ in
Theorem~\ref{aux28:universal} by $P$ and its inverse tensor by
$C_P\in E\otimes E$. The latter is a pure divisor class.

\subsection{Four distinct positions}
A pure class is required to be zero on every other
K\"unneth summand. The next result explains why the
four multilinear positions do not themselves solve the
surface problem.

\begin{thm}[Multilinear degree four]\label{fusion28four}
Every invariant tensor in $E^{\otimes4}$ in four separate
degree-one positions on $A_K^4$ is algebraic. Products of
divisors and cubic transfers suffice. Thus any invariant in
a multidegree of total degree four with entries at most two
is algebraic. The image of the product map
\[
 \left(\bigwedge^2 E\otimes\bigwedge^2 E\right)^\Gamma
     \longrightarrow K_4(E)
\]
is precisely $\mathcal T_4(E)$.
\end{thm}

\begin{proof}
Use $P$ to identify the first assertion modulo transfers with
a spanning assertion for $\operatorname{End}_r(E\otimes E)$.
Let $S_+$ and $D_-$ be the symmetrizer and antisymmetrizer,
with denominator two. Write $n=8$ and
$J=C_P P/n$ for the projection to the trivial summand, so
$Q=S_+-J$ projects to a copy of $E$ up to induced modules,
by the table and Krull--Schmidt. The other two projections
$J,D_-$ correspond to $\mathbf1,U$.
All three are sums of products of pair tensors, using
permutations of the four positions. This identification
is a calculation of tensors. It does not require the
functional $P$ to be an algebraic one-cycle.

The four entries for $\mathbf1,U$ in the preceding matrix
are obtained from the two projections and the two maps between
them. For these last maps take a generator of the invariant
alternating tensors modulo transfers and pair it with the
symmetric tensor $C_P$, in either order. The maps are
nonzero since $P C_P=n$ is a unit and duality preserves
nonzero morphisms. There are no entries between this pair
and $E$.

Choose a skew-adjoint $a$ on $E$ nonzero in the
quotient. Such an $a$ exists by identifying $\bigwedge^2 E$
with the skew-adjoint subspace via $P$. The map
$Q(a\otimes1)Q=S_+(a\otimes1)S_+$ is still a sum of products
of pair tensors, since the cross terms with $J$ vanish by
skew-adjointness. Its partial trace along the second factor is
\[
               \frac{(n+2)a+\operatorname{tr}(a)1}{4}
               =\frac{10}{4}a .
\]
Indeed expand $S_+=(1+\tau)/2$ with $\tau$ the ordinary
swap. The four partial traces give $na,a,a$ and
$\operatorname{tr}(a)1$. The result is nonzero in the
quotient and skew-adjoint, while $Q$ has self-adjoint
partial trace and is a nonzero projection there. This
accounts for all six dimensions. Every invariant pair
tensor used here is a divisor class.

Exterior multiplication in two positions is split by
antisymmetrization divided by two. This proves the assertion
about multidegrees. After multiplying all four positions the
divisor products land in $\mathcal T_4(E)$ by the table of
Section~\ref{glued27sec}. For the reverse inclusion take the
saturated fixed columns of $\bigwedge^4(E\oplus E)$ in
bidegree $(2,2)$ and identify the two copies. The $88$
columns give rank six modulo three in $\bigwedge^4 E$,
unchanged on adjoining the transfers, by \texttt{fusion28.py}.
The shuffle coproduct in bidegree $(2,2)$ followed by
multiplication is six times the identity. Thus the image
contains $3K_4(E)$ and the ranks suffice.
\end{proof}

\subsection{Two specified classes for arbitrary powers}
The next reduction uses the exceptional surface a second
time. It replaces the entire exterior degree-three position
by a single degree-one position in the quotient.

Fix a split inclusion $i:E\to E\otimes E$ from
Lemma~\ref{fusion28table}. Set
$t=(i\otimes1)C_P\in E^{\otimes3}$. We use only its tensor
square as a cycle test. The odd tensor alone is not a cycle
class. Continue to suppress the twists in the normalized
action.

\begin{thm}[Two classes on powers of the given fourfold]\label{fusion28powers}
For a fourfold of type $E$ over $K$ the integral cycle maps
at three are surjective for all codimensions on all powers
over all finite extensions if and only if both of the
following classes over $K$ are algebraic.
\begin{enumerate}
\item The pure one-cycle class in positions $(7,7)$ on $A_K^2$
corresponding by duality to $P$.
\item The pure class $t\otimes t$ in six degree-one
positions on $A_K^6$, of codimension three.
\end{enumerate}
The first test alone suffices through codimension two on
every power. The equivalence holds for any choices of $P,i$
as above.
\end{thm}
\begin{proof}
Necessity follows from invariance of the specified pure
classes. For the converse the first test permits contraction
by $P$ as in Lemma~\ref{bridge27:factor}. Together with
$C_P$ it also realizes the projector onto $H^1$ in a single
position. Introduce two new positions carrying
$C_P$, contract the old position with the first new one and
retain the second. Integration against the pure $(7,7)$
class kills every input degree other than one and the
inverse pairing gives the identity in degree one, up to the
fixed ordering sign.

Take an algebraic invariant $w$ of unit square from
Theorem~\ref{finish28}. Pull back by addition on two copies
and project the second position onto $H^1$. The resulting
pure $(3,1)$ tensor gives, up to sign, contraction
$E^\vee\to\bigwedge^3E$, $\lambda\mapsto\iota_\lambda w$.
It has an equivariant retraction. In fact
\[
 v\wedge\iota_\lambda w\wedge w
           =\tfrac12\lambda(v)\, w\wedge w ,
\]
by the contraction identity of Lemma~\ref{aux28:contraction}.
Division by the top coefficient and multiplication by two
give the retraction. By the actual decomposition of
$\bigwedge^3 E$ its complement is induced, by Krull--Schmidt.
Thus this algebraic tensor, with contraction by $P$,
implements an isomorphism from $E$ onto $\bigwedge^3E$
in the quotient. Its inverse is used only to encode
an invariant in the lattice calculation. The geometric operation
is always in the forward direction.

First handle an even word of $E$'s by induction on length.
The lengths zero, two and four are settled. Group the positions
in pairs and expand each pair as $\mathbf1,U,E$ in the
quotient. If there are at least two $E$ choices, apply chosen
retractions to those two pairs. The resulting invariant on
two fewer positions is available by induction. Contract
its two marked positions with the two last legs of the
two triples of $t\otimes t$. This restores both inclusions
$i$ simultaneously. All other pairs are left in their
original positions. These operations are applied to each
summand of the expansion separately, so no algebraic
projector onto the summands is assumed.

If there is just one $E$ choice, the invariant vanishes in
the quotient, since $U\otimes E\simeq_r E$ and $E^\Gamma=0$.
If there are none, pair the $U$ choices two at a time.
Each pair is isomorphic to the unit, with its generator
represented on four original positions by
Theorem~\ref{fusion28four}. A remaining single $U$ has
a one-dimensional space of invariants modulo transfers,
realized in two positions by a divisor. The trivial choices
are also divisors. This accounts for all tensors, since
every error in passing to the quotient is a cubic transfer.

Finally split each exterior degree at most eight into
base-three digits as in Section~\ref{bridge27:sec}. Only
degrees one and three occur. Replace each degree-three
block by $E$ in the quotient, apply the word calculation,
restore the blocks and multiply along diagonals. The
multinomial coefficients are units. For total degree at
most four the word length is at most four, so the second
test is unnecessary. A prime-to-three extension preserves
the invariant lattices and an extension of degree divisible
by three reduces to the prime-order case.
\end{proof}

\subsection{A curve of unit degree and the first test}\label{p1r29}

The first test in Theorem~\ref{fusion28powers} concerns a
specified bilinear form. Its geometric content can be detected
by one intersection number. This is useful even if one takes
surjectivity for one-cycles from the literature. In particular,
it identifies a single Jacobian that must evade the obstruction
of Theorem~\ref{geom28jacob}. For related results on products
of Jacobians see \cite{arb24jac:ss}.

\begin{lem}[One smooth source modulo an integer]\label{p1smooth29}
Let $X$ be smooth, projective and geometrically connected over
a finite field $K$. Given $N\ge2$ and $\alpha\in\mathrm{CH}_1(X)/N$,
there is a morphism $h:C\to X$ from a smooth projective
geometrically connected curve over $K$ with $h_*[C]=\alpha$
modulo $N$. If $X(K)$ is nonempty, one can require $C(K)$
to be nonempty.
\end{lem}

\begin{proof}
Reduce the multiplicities of a representative to the interval
$[0,N-1]$. The disjoint union $T$ of the corresponding
normalizations, repeated with these multiplicities, is smooth
over the perfect field $K$. It need not be geometrically
connected. If a rational point of $X$ is available, add a
projective line mapping to it, which contributes zero to the
pushforward. Otherwise, if $T$ is empty, take a projective line
over the residue field of any closed point, mapped to that
point.

Embed $T$ by its graph into $X\times\mathbb P^a$ for $a$
sufficiently large. Cut the ambient product successively by
high degree hypersurfaces through $T$ down to a smooth
projective surface $S$. At each step the current dimension
is at least three, strictly greater than $2\dim T$, so
Poonen's theorem \cite[Theorem~1.1]{poonen29} applies. All
the sections are geometrically connected by connectedness of
ample divisors in dimension at least two. On $S$ the curve $T$
is a Cartier divisor. Choose a very ample divisor $H$ and
re-embed $S$ by $T+NmH$ for $m$ sufficiently large. Cut by
a hypersurface of sufficiently large degree $d\equiv1\pmod N$,
requiring passage through a chosen rational point on the
added line when present. The same theorem with prescribed
subscheme empty or one point gives a smooth section for
all sufficiently large degrees. This curve $C$ is geometrically
connected and
\[
             [C]=d([T]+Nm[H])\equiv[T]\pmod{N}
             \quad\text{in }\mathrm{CH}_1(S).
\]
Push forward under the projection to $X$.
\end{proof}

Work over the normalized field $K$ and put $R=\mathbb Z_3$.
In the mixed summand of $H^2(\overline{A^2},R(1))$ take the
inverse tensor $C_P$ of the invariant symmetric form $P$.
Fix a divisor $D_P$ on $A_K^2$ whose class agrees with $C_P$
modulo three. It exists by the divisor theorem for abelian
varieties over finite fields, by reducing the coefficients of
a representative in $\operatorname{Pic}(A_K^2)\otimes R$.
The divisor need not be ample.

\begin{prop}[A single curve criterion]\label{p1curve29}
The following conditions are equivalent.
\begin{enumerate}
\item The pure class dual to $P$ in bidegree $(7,7)$ is algebraic
with coefficients in $R$.
\item There is an integral curve $Z\subset A_K^2$ such that
$\deg(D_P\cdot Z)$ is prime to three.
\item The normalized lattice $E$ is an equivariant direct
summand of integral first cohomology at three of one smooth
projective geometrically connected curve $C/K$ with a
$K$-point.
\end{enumerate}
In the third assertion the genus is at least eight and
the Jacobian cannot be superspecial.
\end{prop}

\begin{proof}
For a one-cycle on $A_K^2$ let $B(v,w)$ denote its pairing
with $\operatorname{pr}_1^*v\smile\operatorname{pr}_2^*w$,
using the normalized action throughout. Write
$B(v,w)=P(v,uw)$ for $u\in\operatorname{End}_s(E)$.
Evaluation against $C_P$ is $\operatorname{tr}(u)$.
In the first assertion this is $8$, hence at least one
integral curve occurring in a representative has unit degree
against $D_P$. Conversely the common residue $a\in\mathbb F_3$
of the two cyclotomic scalars of $u$ satisfies
\[
             \operatorname{tr}(u)\equiv(6+2)a\pmod3.
\]
Indeed the two scalars act on the successive quotients of the
uniformizer filtrations by that residue. The local ring calculation
in Theorem~\ref{aux28:universal} now makes $u$ a unit whenever
the degree is a unit. By Tate's homomorphism theorem, $u^{-1}$
is an $R$-linear combination of pullbacks of endomorphisms.
Applying the corresponding combination of pushforwards on the
second factor gives mixed form $P$. To isolate the mixed part,
subtract the pushforwards by $(x,y)\mapsto(x,0)$ and
$(x,y)\mapsto(0,y)$. On the dual of degree two these operations
remove exactly the two unmixed components. This proves the first
assertion over $K$.

Apply Lemma~\ref{p1smooth29} to the class of $Z$ modulo
three and use the origin of $A_K^2$. Write $f,g:C\to A_K$
for the two projections. The pairing
$\langle f^*v,g^*w\rangle_C$, with brackets denoting cup
product, has unit trace after identification by $P$.
The same local ring argument makes it perfect. Pairing
against $g^*E$ now gives an equivariant retraction of $f^*$.
The alternating multiplicity argument of
Theorem~\ref{aux28:universal} requires at least two copies of
$E$, and Theorem~\ref{geom28jacob} excludes a superspecial
Jacobian.

Conversely let $i_0:E\to H^1(\bar C,R)$ have equivariant
retraction $r_0$. By duality define $j_0$ by
$\langle z,j_0 w\rangle_C=P(r_0z,w)$. The normalizations
on the two sides agree. Tate's theorem on the Jacobian and
the Abel map based at the chosen point express both $i_0$
and $j_0$ as $R$-linear combinations of pullbacks from
$A_K$ to $C$. Bilinearity gives a combination of images of
$C$ in $A_K^2$ with mixed form $P$. Isolate its mixed part
as above.
\end{proof}

The one-cycle criterion separates the geometric input about surfaces from the divisor input on each surface.

\begin{cor}[The first test with external input]\label{p1input29}
Use the geometric invariant part of Chen's surface generation
theorem \cite[Theorem~8.1, first paragraph of the proof in
\S8.3]{fer22:chen} and the divisor theorem for surfaces over
finite fields in \cite[Theorem~1.1]{oaidiv29}. Then all three
conditions in Proposition~\ref{p1curve29} hold. In particular
the integral maps to geometric invariants at three are surjective
through codimension two on every power over every finite extension.
\end{cor}

\begin{proof}
For precision, the geometric assertion used here for a smooth
projective geometrically connected $d$-fold $X/K$, $d\ge2$,
is generation of
$H^{2d-2}(\bar X,R(d-1))^{G_K}$ by pushforwards of invariant
classes in $H^2(\bar S,R(1))$ on smooth projective surfaces,
allowing trace from finite extensions. Here
$G_K=\operatorname{Gal}(\bar K/K)$ and the coefficients are
constant before twisting. In the stated part of Chen's argument
the total extension degree is a unit. The subsequent argument
about the kernel of restriction to geometric cohomology is
unnecessary.

For each surface over its field of definition $L$, rational
divisor surjectivity gives integral surjectivity. Indeed the
geometric Kummer sequence embeds
$\operatorname{NS}(\bar S)\otimes R$ in $H^2(\bar S,R(1))$
with torsion-free quotient $T_3\operatorname{Br}(\bar S)$.
Every fixed element therefore lies in this embedded module.
Taking invariants of the N\'eron--Severi group commutes with
tensoring by $R$ by flatness, and invariant divisor classes
descend by Lang's theorem for the reduced Picard variety and
$\operatorname{Br}(L)=0$. Thus pushforward and trace give
ordinary cycles with $R$-coefficients. Apply this to $X=A_K^2$,
$d=8$, and to the class dual to $P$. The result follows from
Theorem~\ref{fusion28powers}.
\end{proof}

The sources in Corollary~\ref{p1input29} are recent preprints.
The curve criterion is independent of them. Their use here
concerns one-cycles, and by itself supplies no class in the six
degree-one positions of the second test.

\subsection{One Jacobian for several coefficient primes}

For a general abelian variety the local endomorphism ring
argument need not apply. Passing to the dual abelian variety
provides a canonical mixed pairing instead. The following
consequence concerns a finite set of primes simultaneously.
The curve may depend on this set.

\begin{cor}[A simultaneous splitting]\label{p1jac29}
Let $B$ be a positive-dimensional abelian variety over a
finite field $K$, and let $\Lambda$ be a nonempty finite set of
primes different from the characteristic. Suppose the cycle map
to geometric invariants for one-cycles on $B\times B^\vee$
is surjective with $\mathbb Z_\ell$-coefficients for every
$\ell\in\Lambda$. In particular this follows from the external
inputs of Corollary~\ref{p1input29} at those primes. Then there
is one smooth projective geometrically connected curve $C/K$
with $C(K)\ne\varnothing$ and homomorphisms over $K$
\[
        B\xrightarrow{j}J(C)\xrightarrow{r}B,
        \qquad rj=[m],\qquad
        \gcd\left(m,\prod_{\ell\in\Lambda}\ell\right)=1 .
\]
The same curve can serve any given finite family by applying
the assertion to its product under the corresponding
one-cycle hypothesis for the product.
\end{cor}

\begin{proof}
For each $\ell$ write $V_\ell(B)=H^1(\bar B,\mathbb Z_\ell)$.
Weil duality gives a perfect Galois pairing
$V_\ell(B)\otimes V_\ell(B^\vee)\to\mathbb Z_\ell(-1)$.
Extend by zero on the two unmixed summands of degree two.
Poincar\'e duality gives the corresponding invariant
one-cycle class. Choose a cycle representing it and reduce
its coefficients modulo $\ell$. The Chinese remainder theorem
combines these cycles into one class modulo
$N=\prod_{\ell\in\Lambda}\ell$. Lemma~\ref{p1smooth29} gives
a pointed curve with two maps $f:C\to B$, $g:C\to B^\vee$
representing this class. For each $\ell$ the pairing
$\langle f^*v,g^*w\rangle_C$ reduces to the given perfect
pairing modulo $\ell$, so it is itself perfect over
$\mathbb Z_\ell$.

Let $r:J(C)\to B$ be induced by $f$. Under the Abel
identification, $r^*$ admits a Galois-equivariant retraction
at every prime in $\Lambda$ by pairing against the image of
$g^*$. By Tate's theorem the identity class in the cokernel
of
\[
  \operatorname{Hom}_K(B,J(C))\longrightarrow
  \operatorname{End}_K(B),\qquad j\longmapsto rj,
\]
vanishes after tensoring with $\mathbb Z_\ell$ at each such
prime. This cokernel is finitely generated. The order of
that class is therefore finite and prime to $N$, giving the
claim.
\end{proof}

The conclusion does not assert an integral splitting with
$m=1$ from the finite list alone.

\subsection{A single Jacobian after inverting the characteristic}
\label{p1all29}

The finite set of coefficient primes can be eliminated.
The key is to smooth a disjoint union on a surface whose
auxiliary hyperplane class has zero mixed pairing. The final
hypersurface may then have degree a power of the characteristic.

\begin{thm}[A simultaneous splitting away from the characteristic]
\label{p1singleall29}
Let $B$ be a positive-dimensional abelian variety over a finite
field $K$ of characteristic $p$. Suppose that for each
$\ell\ne p$ there are a pointed smooth projective geometrically
connected curve $C_\ell/K$ and homomorphisms
$B\to J(C_\ell)\to B$ with composite multiplication by a
nonzero integer prime to $\ell$. Then there is a single such
curve $C/K$ and there are homomorphisms over $K$
\[
         B\xrightarrow{j}J(C)\xrightarrow{r}B,
                    \qquad rj=[p^a]\quad(a\ge0).
\]
In particular the hypothesis follows from one-cycle
surjectivity on $B\times B^\vee$ at all invertible primes
by Corollary~\ref{p1jac29}. This application uses the
coefficient-two result of \cite{fer22:chen} if $p\ne2$.
With just the odd invertible primes one obtains a composite
$[2^b p^a]$ with $a,b\ge0$.
\end{thm}

\begin{proof}
Choose one of the composites $[m_0]$ and add a composite
prime to each prime divisor of $m_0$ other than $p$. This
gives a finite list of pointed curves $C_i$ and maps
$j_i:B\to J(C_i)$, $r_i:J(C_i)\to B$ with
$r_i j_i=[m_i]$, and integers $u_i$ with
$\sum_i u_i m_i=p^c$ for some $c\ge0$ by B\'ezout.

We recall how to record a composite by a pair of curve maps.
For maps $f:C\to B$ and $g:C\to B^\vee$ write $f_J,g_J$
for the induced homomorphisms out of $J(C)$, and let
$\lambda_C:J(C)\to J(C)^\vee$ be its canonical principal
polarization. The endomorphism
\[
       e(f,g)=f_J\lambda_C^{-1}g_J^\vee\in\operatorname{End}_K(B)
\]
is determined additively by the mixed one-cycle class of
$(f,g)$. Indeed on integral first cohomology at one fixed
invertible prime, Weil duality identifies
$\langle f^*v,g^*w\rangle_C$ with the canonical pairing of
$e(f,g)^*v$ and $w$, up to the fixed convention for the
Weil pairing. This follows by functoriality of the dual
homomorphism and the identification of the cup pairing under
the Abel map with the pairing from $\lambda_C$.
Faithfulness on first cohomology gives the assertion for
homomorphisms. A translation of either map has no effect.

On $T=\coprod_i C_i$ use the maps to $B\times B^\vee$
obtained by composing the pointed Abel maps with
$u_i r_i$ and $j_i^\vee\lambda_{C_i}$ respectively.
Their endomorphisms add to $[p^c]$. Embed $T$ by its graph
in $Y=B\times B^\vee\times\mathbb P^n$ for $n$ large.
Choose a very ample class $H$ on $Y$ which is the sum of
classes from the three individual factors. As in
Lemma~\ref{p1smooth29}, cut down to a smooth geometrically
connected surface $S$ containing $T$, always taking sections
of multiples of $H$. The pushforward of $H|_S$ to
$B\times B^\vee$ has zero mixed pairing. Indeed its class
before projection is a multiple of $H^{\dim Y-1}$, with
even cohomological degree on each factor. It pairs trivially
with every class of bidegree $(1,1)$ from the abelian factors.

Embed $S$ by $T+mH|_S$ for $m$ sufficiently large.
Poonen's theorem \cite[Theorem~1.1]{poonen29} through a
rational point of $T$ gives a smooth geometrically connected
section $C$ of degree $p^d$ in this embedding for $d$ large.
Existence holds for all sufficiently large degrees, including
these powers. The class of $C$ on $S$ is
$p^d([T]+m[H|_S])$. Hence for the two projections of $C$ we
obtain $e(f,g)=[p^{c+d}]$. Taking
$r=f_J$ and $j=\lambda_C^{-1}g_J^\vee$ proves the claim.
In the odd-prime variant omit the prime $2$ from the first
step. The resulting greatest common divisor is supported on
$\{2,p\}$, which gives the stated composite.
\end{proof}

The same argument works for a finite family of abelian varieties
by first taking their product under the corresponding
hypothesis. The exponent in the conclusion is uncontrolled.
An integral splitting with composite $[1]$ does not follow.

\section{A scalar test on the cube}\label{scalar29}
We continue over the normalized field $K$ in type $E$, with
$R=\mathbb Z_3$ and the relative tensor category of
Section~\ref{fusion28sec}. Call the first and second conditions
of Theorem~\ref{fusion28powers} (P1) and (P2), respectively.
We first compute the space generated by pairs, independently
of one-cycles. We then use (P1) to reduce (P2) to a single
intersection test on three copies of the fourfold.

\subsection{Six positions modulo pair products}
Put $V=E^{\otimes3}$ with symmetric form $P^{\otimes3}$.
Use ordinary permutations in the tensor calculation.
Write $\mathcal M$ for the invariants in $E^{\otimes6}$
modulo cubic transfers, identified with $\operatorname{End}_r(V)$
by pairing the last three positions. Let $\mathcal B$ be the span
of the fifteen matchings with arbitrary invariant two-tensors
on the edges. All its classes are algebraic. This is the full
multilinear image of products of three divisors since each
position must receive one leg.

\begin{thm}[The missing directions]\label{p2defect29}
One has
\[
       \dim_{\mathbb F_3}\mathcal M=22,\qquad
       \dim_{\mathbb F_3}\mathcal B=20 .
\]
Permutations act trivially on $\mathcal M/\mathcal B$ in the
ordinary tensor convention, hence by the sign character for
cohomological permutations. There is a functional $\delta$
killing $\mathcal B$ with $\delta(t\otimes t)\ne0$.
For a suitable skew-adjoint endomorphism $a$ of $E$, a basis
modulo $\mathcal B$ is given by
\[
             t\otimes t,\qquad ((a\otimes1\otimes1)t)\otimes t .
\]
\end{thm}
\begin{proof}
The relative endomorphism algebra of $E$ is local
of dimension two with residue field $\mathbb F_3$, by
Theorem~\ref{aux28:universal} and the dimension calculation
after Lemma~\ref{fusion28table}. Its radical is a line of
square zero generated by a skew-adjoint $a$ as in
Theorem~\ref{fusion28four}. Self-adjoint endomorphisms are
scalars. The two arrows between $\mathbf1$ and $U$ have
zero composites in either order. Otherwise these objects
would be isomorphic since both have scalar endomorphisms.
But a composite through $U$ equal to the identity on
$\mathbf1$ modulo transfers is an actual unit on $\mathbf1$,
impossible by integral indecomposability of $U$.

There are three maps $d_i:E\to V$ inserting $C_P$ outside
position $i$. Their Gram matrix $(d_i^*d_j)$ has entries
$8$ on the diagonal and $1$ elsewhere, times the identity.
Modulo three it is $G=I+J_3$, with $J_3$ the all-ones
matrix of size three, and $G^{-1}=I-J_3$. Thus
\[
 Q_E=\sum_{i,j} d_i(G^{-1})_{ij}d_j^*
\]
projects orthogonally onto three copies of $E$ in the quotient.
By the fusion identities the complement $W$ is $\mathbf1\oplus U$.
Indeed the Gram matrix is invertible integrally, so one may
cancel the three copies by Krull--Schmidt before discarding
induced terms. There are no maps between the two blocks in the
quotient. The first contributes $9\cdot2=18$ dimensions, all
represented by $d_i h d_j^*$ with $h\in\operatorname{End}_r(E)$.
These are matchings. The other block has dimension four.

The vector $t$ gives a split copy of $\mathbf1$ in $V$,
since $i$ is split and $PC_P=8$. It lies in $W$ in the
quotient. Its norm $N=t^*t$ is a unit. Indeed its dual by
the perfect form is a split epimorphism. In the decomposition
$\mathbf1\oplus U$ both split maps have nonzero scalar entry
at $\mathbf1$, and the cross composites vanish. Use the
orthogonal projections
\[
 Q_1=tt^*/N,\qquad Q_U=1-Q_E-Q_1 .
\]
The complement of this copy of $\mathbf1$ in $W$ is isomorphic
to $U$ by changing its graph coordinate. The two diagonal
entries of an endomorphism of $W$ are scalars, and the
off-diagonal space has dimension two and square zero. Define
\[
               \delta(Z)=\operatorname{tr}((Q_1-Q_U)Z).
\]
Traces descend since the trace of a relative transfer is
divisible by three. Both diagonal summands have dimension one
modulo three, so this is the difference of their scalar entries.

Every swap of two positions in $V$ acts as the identity on
$W$. Its negative projector factors through
$\bigwedge^2 E\otimes E\simeq_r E$. A matching with an edge
internal to a triple factors through $E$, and otherwise it
is a permutation with three endomorphisms on the strands.
On $W$ the three placements of $a$ have the same restriction
$A_0$ by permutation. It is skew-adjoint with zero diagonal.
It is nonzero. Indeed if $a_1t=0$ in the quotient, where
$a_1=a\otimes1\otimes1$, partially tracing $a_1tt^*$ over
the last two factors gives zero. Yet the partial trace of
$tt^*$ is self-adjoint of trace $N$, hence $(N/8)1_E$.
This would give $(N/8)a=0$. Both off-diagonal entries of
$A_0$ are nonzero by skew-adjointness and orthogonality.
Thus the matching space on $W$ is exactly the span of
$1_W,A_0$. Indeed the square of the off-diagonal ideal
vanishes, and the two operators are attained by restricting
a through matching and a single labelled strand.

This gives the two dimensions, $\delta(tt^*)=N$ and the
claimed basis, since $A_0Q_1$ has only one off-diagonal entry.
A transposition within the first triple acts trivially modulo
$\mathcal B$ since its difference from the identity lands in
the first block. As the matching space is permutation stable,
conjugacy gives the same for every transposition.
\end{proof}

The two missing dimensions measure the failure of a specified
set of generators. An algebraic tensor of nonzero $\delta$
supplies both directions by acting on one position.

\begin{cor}[A single residue]\label{p2trace29}
Condition \textup{(P2)} is equivalent to the existence of a
pure algebraic tensor $Z$ on the six positions with
$\delta(Z)\ne0$. This equivalence does not require \textup{(P1)}.
\end{cor}
\begin{proof}
The space of realized pure classes contains $\mathcal B$ and
is stable under $a_1$ by Tate's homomorphism theorem.
On the quotient, multiplication on the left by $A_0$ takes
a diagonal pair $(x,y)$ to $(x-y)A_0Q_1$ modulo $A_0$ and
kills off-diagonal terms. Thus $Z,a_1Z$ span the two missing
directions. Transfers are algebraic, giving the specified
class integrally. The converse follows from the norm computation.
\end{proof}

\subsection{Encoding exterior degrees in both directions}
The surface gives more than a replacement for a degree-three
position. It allows two independent degree-one positions to
be stored in one degree-four position and read back. We will
need the reverse operation on genuine cycles.

Assume \textup{(P1)}. Let $w$ be the algebraic class in
Theorem~\ref{finish28} and let $D_w=\int_A w^2\in R^\times$.
Use the $H^1$ projector of Theorem~\ref{fusion28powers}.
Write $\Delta_{a,b}$ for the component of pullback by addition
of bidegree $(a,b)$ on an input of degree $a+b$.
For $z\in E$ put
\[
 L(z)=\iota_{P(z,-)}w,\qquad
 P(R_3(y),v)=\frac{2}{D_w}\int_A v\wedge y\wedge w
                      \quad(y\in\bigwedge^3 E).
\]
Thus $R_3L=1$ by the contraction identity. As before, the
complement of $L$ is induced. Both operations are algebraic
on pure inputs. Use $\Delta_{3,1}w$ and (P1) for $L$, and
insert $C_P$, multiplying its first leg by $y,w$ and
integrating, for $R_3$. We order the legs as displayed and
include the associated graded signs in the correspondences.

\begin{lem}[Two positions in one]\label{p2store29}
The maps
\[
 F(x\otimes z)=x\wedge L(z),\qquad
 D=\tfrac14(1\otimes R_3)\Delta_{1,3}
\]
between $E^{\otimes2}$ and $\bigwedge^4E$ are inverse in the
relative category. They preserve algebraicity on pure inputs.
Moreover $D$ can be applied to a position of unknown degree,
giving zero off degree four.
\end{lem}
\begin{proof}
Use addition and project its first output onto $H^1$.
The integration defining $R_3$ selects exactly degree three
on the second output. The composite $FD$ is the identity
modulo transfers because $LR_3$ is, and multiplication after
$\Delta_{1,3}$ is four times the identity. The objects are
isomorphic by Lemma~\ref{fusion28table}. In their finite
dimensional endomorphism algebra a right inverse is also
a left inverse.
\end{proof}

For $z$ a cycle of codimension six on $A_K^3$ put
\[
          \rho(z)=\delta\bigl(D^{\otimes3}\operatorname{cl}(z)\bigr)
                   \in\mathbb F_3 .
\]
The order after decoding is the two positions of the first
factor, then those of the second and third, with the first
three legs used for the output of the endomorphism.
The test is an intersection number modulo three. Indeed
the functional on the middle cohomology of the cube is
represented by the Poincar\'e dual of the functional obtained
by composing $D^{\otimes3}$ with the displayed trace. It is
defined on the entire cohomology lattice before reduction,
using lifts of the projections with unit denominators. Its
representing cohomology class need not be known to be algebraic.

\begin{thm}[Reduction to the middle degree of the cube]\label{p2cube29}
Under \textup{(P1)} the following are equivalent.
\begin{enumerate}
\item The integral Tate maps at three are surjective on all
powers over every finite extension.
\item $T_6(A_K^3)$ holds.
\item There is an integral six-dimensional subvariety
$Z\subset A_K^3$ with $\rho(Z)\ne0$.
\item Condition \textup{(P2)} holds.
\end{enumerate}
\end{thm}
\begin{proof}
The first implies the second. Apply the second to the pure
invariant $F^{\otimes3}(t\otimes t)$ of multidegree $(4,4,4)$.
Its residue is $N$ by Lemma~\ref{p2store29}, so at least one
component of an algebraic representative has nonzero residue.
Conversely such a component gives a pure algebraic six-position
tensor by the lemma, and Corollary~\ref{p2trace29} gives
\textup{(P2)}. Theorem~\ref{fusion28powers} completes the circle.
\end{proof}

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small,align=center},
 box/.style={draw,rounded corners=2pt,inner sep=5pt},>=Stealth]
\node[box] (a) at (0,0) {One sixfold in $A^3$\\$\rho\ne0$};
\node[box] (b) at (4.45,0) {Six positions\\$\delta\ne0$};
\node[box] (c) at (8.8,0) {Both missing\\directions};
\node[box] (d) at (4.45,-1.65) {All powers in every codimension};
\draw[->] (a)--node[above]{$D^{\otimes3}$}(b);
\draw[->] (b)--node[above]{$1,a_1$}(c);
\draw[->] (c)|- (d);
\draw[->] (d)-| (a);
\end{tikzpicture}
\end{center}
The lower implication back to the left uses the class encoded
by $F^{\otimes3}$. The diagram assumes \textup{(P1)} throughout.

\subsection{Range on arbitrary powers before the last test}
One can retain a uniform result in high codimension by keeping
track of individual exterior positions. For a multidegree
$\mathbf d=(d_1,\ldots,d_n)$ with $0\le d_i\le8$ and even sum
define
\[
       b(\mathbf d)=\#\{i:d_i\ {\rm odd}\}
                    +2\#\{i:d_i=4\}.
\]
In particular, degrees two and six carry no cost in this count.

\begin{thm}[A multidegree bound]\label{p2range29}
Assume \textup{(P1)}. On every power and over every finite
extension, each invariant pure class with $b(\mathbf d)\le4$
is algebraic. For $b(\mathbf d)=6$ the cokernel for pure
classes is killed by three and has dimension at most two
over $\mathbb F_3$. In particular all $T_c(A_K^2)$ hold,
and all $T_c(A_K^3)$ hold except possibly $T_6$.
The entire possible defect on the cube is in $(4,4,4)$.
On arbitrary powers in codimension three the only possible
defects are in six distinct degree-one positions.
\end{thm}
\begin{proof}
Work first over $K$. We give algebraic maps from the indicated
tensor words onto the required exterior powers in the relative
category. Degrees zero and eight use the unit and a point.
For degrees one and three use the identity and $L$. For
degree five use $v\mapsto v\wedge w$. This map is split
by pairing against $\iota_\lambda w$ and multiplying by
$2/D_w$ as in Theorem~\ref{fusion28powers}. Its target is
dual to degree three, hence its complement is induced.
For degree seven use $\Delta_{7,1}$ of the point class and
contract by $P$. This is the volume identification with
the dual of $E$. For degree four use $F$.

Degree two is the antisymmetric summand of two positions,
isomorphic to $U$ in the quotient. For degree six take the
component $\Delta_{6,2}$ of the point class, using the
degree-two projector on the second output. This projector is
algebraic by addition, the two first-degree projectors and
multiplication divided by two. Split its degree-two output
by the same coproduct and contract by two copies of $P$.
The resulting map from the antisymmetric summand to degree
six is an isomorphism by the perfect exterior pairing. The
normalizing powers of two are units.

The remaining word consists of $b(\mathbf d)$ copies of $E$
and some antisymmetric pairs. Two such pairs represent the
unit in the quotient, and the invariant implementing this
identification is algebraic by Theorem~\ref{fusion28four}.
A last single pair with no $E$ uses a divisor. If there is
an $E$, absorb the last pair by the isomorphism
$E\simeq_r U\otimes E$. To implement this map, represent
it by a four-position invariant using $P$. Realize this
invariant by Theorem~\ref{fusion28four} and contract its
input position by \textup{(P1)}. This proves the asserted
algebraic realization of the forward maps. Their inverses
are needed only on lattices modulo transfers.

The remaining lengths zero, two and four are settled by
divisors and Theorem~\ref{fusion28four}. Length six has
the claimed bound by Theorem~\ref{p2defect29}. All errors
are algebraic cubic transfers. Extensions of degree prime
to three leave the fixed lattices unchanged, and the others
reduce to prime order. On the cube only three occurrences
of four can exceed the bound. In total degree six equality
$b=6$ requires six ones, since every other positive entry
contributes strictly less than its degree.
\end{proof}

We return to the initial field. The degree of the normalizing extension matters when we compare products.

\begin{cor}[The original field and products]\label{p2products29}
With \textup{(P1)} these conclusions on the range also hold
over the original finite field and its finite extensions for
products of fourfolds which acquire type $E$ over a common
normalizing field of degree prime to three. One may take a
single reference fourfold there. If all factors are of this
type and the second test holds for the reference, all
codimensions on all such products follow.
\end{cor}
\begin{proof}
The normalized first cohomology lattices are equivariantly
isomorphic. By Tate's theorem one may approximate each
isomorphism modulo three by pullback along a homomorphism
over the common field. The result is an integral isomorphism
at three, hence an isogeny of degree prime to three.
Pullback and divided pushforward transport pure classes
in either direction. For any extension of the original field
perform this construction after base change to the compositum
and descend the given invariant by divided trace. The relative
degree divides the original normalizing degree.
\end{proof}

\subsection{The other primes, including two}
For this family the problem left by the residue is confined
to a single coefficient prime. At two one must check an
integral splitting before taking products of pair classes.

\begin{prop}[Signed scalar reduction]\label{p2other29}
Let $X/k$ be abelian over a square finite field of characteristic
$p$, let $\ell\ne p$ and put $U_X=F_k/\sqrt{|k|}$ on integral
first cohomology at $\ell$. Suppose that for some $m$ prime
to $\ell$ the lattice is a direct sum of sublattices on which
$U_X^m$ acts by $+1$ or $-1$. Then all integral Tate maps at
$\ell$ on all powers over all finite extensions are surjective.

In particular, for any product of fourfolds over the same field
of types $S,I,E$ in Section~\ref{glued27sec}, this holds for
all $\ell\notin\{3,p\}$, including $\ell=2$ if $p\ne2$.
\end{prop}
\begin{proof}
After an arbitrary extension of degree $d$ take a further
extension of degree $m$. Normalized Frobenius acts by the
$d$-th powers of the indicated signs. In the exterior algebra
of any number of copies use a basis adapted to the splitting.
A fixed monomial of even degree has an even number of negative
letters and hence an even number of positive ones. Nonfixed
monomials contribute no invariants, even at two, by torsion
freeness. Pair equal signs. Each pair is an invariant divisor
class after twisting, hence algebraic by the integral divisor
theorem over finite fields for abelian varieties. Descend the
original invariant by trace divided by $m$.

For the application the original field is square by the argument
in Theorem~\ref{glued27main}. Taking a power prime to three
sends the eight normalized eigenvalues on each fourfold to
one full orbit of order nine and one of order three.
Every conjugate of a preimage stays above the same orbit.
Thus the degree of a preimage of a primitive ninth root is
at most six and its field contains $\mathbb Q(\zeta_9)$.
Similarly the other field is $\mathbb Q(\zeta_3)$. All
preimages are roots of unity, hence are signed primitive roots
of the respective orders. The ninth power has a constant
sign on each orbit. On each fourfold the two integral summands
are separated by the polynomials $\Phi_9(X^2)$ and
$\Phi_3(X^2)$, coprime over $\mathbb Z_\ell$ for $\ell\ne3$.
Indeed $\Phi_9(Y)=Y^6+Y^3+1$ reduces to $3$ modulo $\Phi_3(Y)$.
Frobenius is semisimple over the rationals, so the product
annihilates the lattice. The integral Chinese remainder
decomposition gives the asserted splitting for $m=9$.
\end{proof}

The conclusion at two is specific to the splitting just proved.
An involution on a free $2$-adic module need not be a direct
sum of its two integral eigenspaces.

\subsection{Why products on the cube cannot finish the proof}
The obstruction on the cube is stronger than the failure of
divisor generation on six copies. It persists if arbitrary
invariant classes in smaller codimension are made available.
Extend $\rho$ to invariant middle cohomology by the same formula.

\begin{prop}[Products and the residual functional]\label{p2indecomp29}
Assume \textup{(P1)}. Over $K$ the functional $\rho$ kills
every product of two invariant classes on $A^3$ of positive
codimensions adding to six. Its kernel has codimension one
modulo three. Consequently every witness in
Theorem~\ref{p2cube29} contributes an indecomposable class
modulo three, products and cubic transfers.
\end{prop}
\begin{proof}
The functional is onto by the encoded class of
Theorem~\ref{p2cube29}. For products, project each input to
its multidegrees in cohomology. These projections preserve
invariance, and we need no assertion about their algebraicity.
Only complementary multidegrees $\mathbf d$ and
$(4,4,4)-\mathbf d$ enter.

If some position splits as $(2,2)$, keep the two degree-two
inputs there together. They form
$\bigwedge^2 E\otimes\bigwedge^2 E\simeq_r\mathbf1$.
Thus after multiplication and decoding the invariant factors,
modulo transfers, as an invariant pair in those two legs
times a four-position invariant in the others. This belongs
to $\mathcal B$ by Theorem~\ref{fusion28four}.

Otherwise each position splits as $(0,4)$, $(1,3)$ or
the reverse. Apply $D$ to each four and $R_3$ to each
three. After reordering, the product decoded by $D^{\otimes3}$
is the tensor product of these two resulting words up to
sign in the relative category. Indeed $DF=1$ and $LR_3=1$
there, so decoding $v\wedge y$ with $y$ of degree three
returns $v\otimes R_3(y)$. Each word has positive even length,
and the lengths add to six. They are therefore two and four.
Their product again belongs to $\mathcal B$. This proves the
vanishing. Cubic transfers vanish by definition.
\end{proof}

In particular, even complete knowledge of the smaller
codimensions on the cube cannot suffice by taking products.
The proposition does not exclude an integral class obtained
by saturating a product lattice. Division by three in
cohomology would then have to be justified on cycles.

\section{Generators on all powers and transport to the cube}\label{p2all30}

We work over the normalized field $K$ in type $E$. Write
$R=\mathbb Z_3$, $k_0=\mathbb F_3$ and $E^n=E^{\oplus n}$.
In this section a \emph{letter} is one copy of $E$ in either
degree one or degree three. This convention will give an
additional grading of the invariant algebra after taking the
quotient by cubic transfers. Both kinds of letters have odd
cohomological degree. The structural assertions about lattices
use the maps $L,R_3,F,D$ of Section~\ref{scalar29} only as
equivariant maps, independently of \textup{(P1)}.

\subsection{The relative exterior algebra}

Set $U_2=\bigwedge^2 E\simeq_r U$. For $0\le a,b\le2$ use
the maps
\[
 m_{a,b}:\bigwedge^a E\otimes\bigwedge^b E
       \longrightarrow \bigwedge^{a+3b} E,\qquad
 x\otimes (y_1\wedge\cdots\wedge y_b)
       \longmapsto x\wedge L(y_1)\wedge\cdots\wedge L(y_b).
\]

\begin{lem}[Two exterior degrees]\label{p2letters30}
All nine maps $m_{a,b}$ are isomorphisms in the relative
category. Together they identify the exterior algebra of $E$
there with the graded tensor product of two copies of its
exterior algebra truncated above exterior degree two, the
second with degrees multiplied by three. In particular the
multiplication on the right is the usual signed exterior
multiplication, zero if either index exceeds two.
\end{lem}

\begin{proof}
The cases $b=0$, $(a,b)=(0,1),(1,1)$ follow from the
definitions, the splitting of $L$ and Lemma~\ref{p2store29}.
Exterior duality identifies $\bigwedge^6 E$ with $U_2^\vee$
using the invariant volume. The map $m_{0,2}$ is nonzero
in the relative category. Otherwise the pairing
\[
 (x\wedge L(y),x'\wedge L(y'))\longmapsto
             -x\wedge x'\wedge L(y)\wedge L(y')
\]
would vanish there. This contradicts perfect duality in
degree four and the isomorphism $F$. Since $U_2^\vee\simeq_r U_2$
has scalar endomorphisms, $m_{0,2}$ is an isomorphism.
Consequently $m_{2,2}$ is an isomorphism as well, by the
perfect pairing of degrees two and six and $U^{\otimes2}\simeq_r
\mathbf1$. For complementary indices $(a,b),(2-a,2-b)$ the
pairing after the two maps is, up to sign, $m_{2,2}$ applied
to the two exterior products. These products give perfect
pairings with values in $U_2$ in the relative category.
For the middle index this follows also from the degree-four
pairing above. After permuting factors its adjoint is the tensor square
of the adjoint $E\to E^\vee\otimes U_2$ of exterior product,
followed by the identification $U_2^{\otimes2}\simeq_r\mathbf1$.
That adjoint is an isomorphism, since both objects are
isomorphic to $E$ and a nonunit in $\operatorname{End}_r(E)$
has square zero, so its tensor square cannot be invertible.
This proves the remaining cases $(2,1),(1,2)$ by duality.

Three letters of degree three have product zero by dimension.
The product of three letters of degree one also vanishes in
the relative category. After applying $R_3$ it is an alternating
map $E^{\otimes3}\to E$. By the decomposition with the maps
$d_i$ in Theorem~\ref{p2defect29}, every such morphism before
imposing alternation is uniquely $\sum_i h_i d_i^*$ with
$h_i\in\operatorname{End}_r(E)$. The ordinary swap of the other
two positions fixes the $i$th coefficient, forcing $h_i=0$.
This proves the multiplication assertion by associativity,
using the splittings of exterior degree two with denominator
two.
\end{proof}

\subsection{An exact calculation of the indecomposables}

All morphisms in the next lemma are in the relative category.
Odd tensor lengths are allowed in the calculation.

\begin{lem}[Blocks of size two and three]\label{p2blocks30}
For every $q$, the invariants of $E^{\otimes q}$ modulo
transfers are spanned by tensor products on disjoint sets of
positions of invariant two-tensors and invariant three-tensors.
If two specified positions are antisymmetrized and $q\ge4$
is even, their projected invariants are sums of projected
products with at least one two-tensor as a factor.
\end{lem}

\begin{proof}
For the second assertion the specified summand is
$U_2\otimes E^{\otimes(q-2)}$. Use an isomorphism
$E\to U_2\otimes E$ to restore the first three positions
from one position of a shorter word. After including into
three letters, this is a map $E\to E^{\otimes3}$. By
Theorem~\ref{fusion28four} and $P$ it is a sum of matchings, where
each term inserts an invariant pair and applies an
endomorphism on the remaining strand. This proves the
assertion, including after projection back to the summand.

For the first assertion use induction, with the empty tensor,
the absence of fixed vectors of $E$, and lengths two and
three as initial cases. Decompose the first two positions as
$\mathbf1\oplus U_2\oplus E$. The first case inserts a pair.
In the second, the same restoration of three positions works
for either parity, and an endomorphism on one strand preserves
the block containing it. In the last case reinsert a map
$E\to E\otimes E$ on one position of a word of length $q-1$.
The block containing that position becomes either an invariant
triple or a four-tensor. The latter is a sum of pair products
by Theorem~\ref{fusion28four}. All uses of the induction are
on strictly shorter words.
\end{proof}

Write $\mathcal R_n$ for the algebra of even invariants in
$\bigwedge^\bullet(E^n)$ modulo cubic transfers, with twists
understood. The transfers form an ideal by the projection
formula. Set
\[
 \mathcal Q_n=\mathcal R_{n,+}/(\mathcal R_{n,+})^2,
 \qquad \mathcal W=\mathcal M/\mathcal B
\]
with $+$ denoting positive degree and $\mathcal M,\mathcal B$
as in Theorem~\ref{p2defect29}. Let $[n]=\{1,\ldots,n\}$.
For $I,J\subseteq[n]$ write $\mathbf1_I+3\mathbf1_J$ for the
multidegree having a degree-one letter at each index in $I$
and a degree-three letter at each index in $J$, allowing overlap.

\begin{thm}[All powers modulo products and transfers]\label{p2allgen30}
The space $\mathcal Q_n$ is the direct sum of the entire
two-letter part and one copy of $\mathcal W$ in each multidegree
$\mathbf1_I+3\mathbf1_J$ with $|I|+|J|=6$. The two-letter
dimensions in codimensions one, two and three are respectively
$n^2,2n^2,n^2$, with no other contributions. The
dimension beyond the two-letter part is $2\binom{2n}{6}$.
In codimension $3+j$ its six-letter contribution has dimension
\[
                  2\binom{n}{6-j}\binom{n}{j}
                  \qquad(0\le j\le6).
\]
On the cube the quotient of all middle invariants by products
of positive even invariants and transfers has dimension exactly
two, entirely in $(4,4,4)$.
\end{thm}

\begin{proof}
Use Lemma~\ref{p2letters30} on each factor, keeping the numbers
of letters in each degree and position. Every component is a
summand of a tensor word, with antisymmetrization where a
letter occurs twice. Exterior multiplication realizes the
projection to it. In particular every invariant lifts in the
relative category by the alternating sections. No factorial
divisible by three enters this lifting.

A positive even invariant uses at least two letters and the
letter count is additive on nonzero products. By
Lemma~\ref{p2blocks30}, every invariant of even length is
generated by pairs and products of two triples, since the number
of triples is even. Multiplication into the prescribed
exterior positions gives these same products in $\mathcal R_n$,
with the signs of reordering. This leaves only lengths two
and six. At length six a repeated letter gives a product by
the second assertion of the lemma. Without repetitions, the
only product lengths are two and four. Their exact span is
$\mathcal B$ by Theorem~\ref{fusion28four}, since every
matching can be multiplied into the prescribed positions.
This gives $\mathcal W$ by Theorem~\ref{p2defect29}. For the
two-letter part, distinct letters give two dimensions and a
repeated letter gives one, by Lemma~\ref{fusion28table} and
the invariant dimensions following it. Counting the choices
proves the formulas.
\end{proof}

We now measure the part of the quotient still visible after allowing products of smaller degree.

\begin{cor}[Defect after allowing products]\label{p2alg30}
Assume \textup{(P1)}. Let $\mathcal W_{\rm alg}\subseteq
\mathcal W$ be the image of pure algebraic six-position
tensors, and put $e=\dim_{k_0}(\mathcal W/\mathcal W_{\rm alg})$.
After further quotienting $\mathcal Q_n$ by the image of all
algebraic classes, the dimension in codimension $3+j$ is
$e\binom n{6-j}\binom n j$ for $0\le j\le6$, and it is zero
elsewhere. Here $e\in\{0,1,2\}$, and $e=0$ if and only if
\textup{(P2)} holds.
\end{cor}

\begin{proof}
All two-letter classes are algebraic by the four-letter range
of Theorem~\ref{p2range29}. For each set of six distinct
letters the forward realization uses $L$ and multiplication
as in Lemma~\ref{p2store29}. Conversely one may select that
component of an arbitrary algebraic class and decode it on
six separate copies. Select degree zero by restriction to the
origin, degree one by its projector, degree three by $R_3$
and degree four by $D$. The integration defining $R_3$
kills every other degree, just as in the proof of that lemma.
These are algebraic operations under \textup{(P1)}. Thus the
image in every copy is exactly $\mathcal W_{\rm alg}$ and
each copy can be realized separately. The equivalence follows
from Corollary~\ref{p2trace29}.
\end{proof}

This dimension measures a quotient in which products of
arbitrary invariant classes have been allowed. On a higher
power some of those products could themselves require
\textup{(P2)}. On the cube in middle degree both inputs to
every such product are already algebraic under \textup{(P1)}
by Theorem~\ref{p2range29}, so $e$ there is the actual
dimension of the Tate cokernel.

\subsection{Multiplicative norms on arbitrary powers}
Taking the product of Galois conjugates is another way to descend a class. We test this operation on the same two residual directions as ordinary products.

\begin{prop}[Norms miss both directions]\label{p2norm30}
On any $A_K^n$, the multiplicative norm of a positive even
invariant over a proper finite extension has zero image in
every six-letter summand of $\mathcal Q_n$. Thus allowing
all such norms, products and cubic transfers still leaves
the full $2\binom{2n}{6}$ dimensions beyond the two-letter
part.
\end{prop}

\begin{proof}
The norm here is the product of conjugates in cohomology.
For extension degree prime to three the input is already
fixed and its norm is a product. Otherwise group conjugates
first over the cubic field, leaving
$N(v)=v\,(sv)\,(s^2v)$ with $v$ fixed by $H=\langle s^3\rangle$.
Modulo transfers this operation is additive on even classes,
since mixed choices of three summands form orbits of length
three. Split $v$ into multidegrees. Each separate norm triples
every entry, so the only possible six-letter component
has six distinct positions of degree three. Its input is
an $H$-invariant tensor of degree one in each of six positions.

We check that these tensors are sums of pair products and
transfers from the trivial subgroup to $H$. In fact any
$R$-lattice for $H=\langle h\rangle$ is a sum of trivial,
cyclotomic and regular lattices. Take $T=\ker\Phi_3(h)$,
free over $R[\zeta_3]$, with free trivial quotient. In
bases of $T$ and this quotient reduce the columns $(h-1)u$
of lifts of a quotient basis modulo $(h-1)T$. Row and column
operations over $k_0$ lift to basis changes. After diagonalizing,
change the lifts to obtain zero columns or distinct basis
vectors of $T$. Each nonzero column with its lift gives
a regular lattice, proving the decomposition.

A tensor word with a regular factor is free over $R[H]$ under
the diagonal action, so its invariants are transfers.
For the cyclotomic lattice $C$ one has
$C^{\otimes2}\simeq\mathbf1\oplus R[H]$. The exterior square
is trivial, and the squares of $e,he,-e-he$ for a cyclotomic
generator $e$ give a permuted basis of the symmetric square
since two is a unit. Pair the cyclotomic entries. An odd
one left over has no invariants, and otherwise the remaining
trivial entries can also be paired. This proves the assertion.

A norm of a product of three pairs is a product of their
norms. For a transfer $v=\sum_{a\in\mathbb Z/3} s^{3a}w$,
the expansion of $N(v)$ has terms indexed by triples
$(a,b,c)$ on which $s$ acts by $(c+1,a,b)$. The cube of
this permutation adds one to every index, so every orbit
has length nine and its sum is a transfer. Transitivity
and additivity finish the proof.
\end{proof}

\subsection{A formula for all homomorphisms to three copies}

For an invariant $z$ in exterior degree twelve on $E^n$, set
$c_{IJ}(z)\in k_0$ equal to $\delta$ on the component with
multidegree $\mathbf1_I+3\mathbf1_J$, $|I|=|J|=3$, after inverting
the maps $m_{a,b}$ there and putting the letters in the order
\[
         i_1,j_1,i_2,j_2,i_3,j_3
         \quad(i_1<i_2<i_3,\ j_1<j_2<j_3).
\]
Here an $i$ denotes a degree-one letter and a $j$ a degree-three
letter. Include the graded sign from this reordering.
For $n=3$ the only coefficient is $\rho(z)$.
Let $\mathcal O=\operatorname{End}_\Gamma(E)$ with residue
$\mathcal O/\mathfrak m=k_0$ as in Theorem~\ref{aux28:universal}.

\begin{thm}[A quadratic form in the maximal minors]\label{p2plucker30}
Let $f:E^n\to E^3$ be equivariant, with reduction
$X\in\operatorname{Mat}_{3\times n}(k_0)$ of its matrix over
$\mathcal O$. Put $p_I(X)=\det X_I$ with columns in increasing
order. Then
\[
 \rho\bigl((\bigwedge^{12}f)z\bigr)
     =\sum_{|I|=|J|=3} c_{IJ}(z)\,p_I(X)p_J(X).
\]
As $z$ varies, the dimension of the space of functions of
$X$ obtained in this way is
\[
                 \binom n3^2-\binom n2\binom n4 .
\]
In particular the scalar on the cube is unchanged by every
equivariant automorphism of its first cohomology. A singular
residue matrix on the cube gives zero.
\end{thm}

\begin{proof}
The map on exterior algebras preserves products and transfers.
By Theorem~\ref{p2allgen30} and Proposition~\ref{p2indecomp29}
only the listed components contribute. For clarity the
vanishing on products here needs only the lattice calculation,
since on $(4,4,4)$ the image of products lies in $\mathcal B$.

On a single leg $h\in\mathcal O$ acts under $\delta$ by its
residue. Indeed the radical in $\operatorname{End}_r(E)$
is generated by the operator $a$ of Theorem~\ref{p2defect29},
whose action has zero $\delta$ by the proof of
Corollary~\ref{p2trace29}. This works on any leg by permutation.
A degree-three letter going to a single position acts by
$R_3(\bigwedge^3 h)L$, which has the same residue. To see
this, the map taking $h$ to this last endomorphism in the
relative category is multiplicative since $LR_3=1$ there.
A nonunit of $\mathcal O$ is nilpotent modulo $3\mathcal O$,
because the radical of the finite local algebra
$\mathcal O/3\mathcal O$ is nilpotent. Likewise a unit of
residue one has order a power of three modulo $3\mathcal O$.
The composite to $k_0$ depends only on $h$ modulo $3\mathcal O$,
as exterior powers of congruent maps are congruent and
the relative category is killed by three. This gives residues
zero and one respectively, and $-1$ acts by $-1$.

If a degree-three letter splits between output positions,
it contributes three degree-one letters and increases the
total letter count. By the multiplication rule it cannot
then contribute to $(4,4,4)$, which has count six. The
remaining terms assign the three letters of each kind
bijectively to the three output positions. Ordinary
permutations act trivially under $\delta$, and the graded
sign is the product of the two permutation signs. The
two alternating sums are the indicated minors.

All coefficients $c_{IJ}$ are independent on the source by
Theorem~\ref{p2allgen30} and the nonzero value on $t\otimes t$.
We give the dimension check to account also for evaluation
over the small residue field. Products $p_I p_J$ with
$i_a\le j_a$ for all $a$ form a basis of the polynomial
span. For spanning, order the two columns of indices
lexicographically, $I\le J$. If $i_h>j_h$, alternate the
four matrix columns indexed by
$i_h,\ldots,i_3,j_1,\ldots,j_h$ between the two determinants,
keeping their other slots fixed. The signed shuffle sum is
zero since it is the exterior product of two alternating forms
of total degree four on a three-dimensional space. All four
indices are distinct, and every term except the original
either vanishes or replaces some of the tail of $I$ by
strictly smaller indices. Reordering the two triples decreases
the first lexicographically, proving termination. For
independence use lexicographic monomial order by rows, with
earlier columns first within a row. The leading products of
diagonals recover the two componentwise ordered triples.
Each variable has exponent at most two, so evaluation on
$k_0$ is injective on this span by univariate interpolation
in succession. Finally the componentwise condition means
that on every initial interval the count in $I$ is at least
the count in $J$. Swapping memberships on the first prefix
where the latter exceeds the former by one bijects the bad
ordered pairs with pairs of sizes four and two, using the
first opposite excess for the inverse. This gives the formula.
\end{proof}

\subsection{A splitting obstruction for arbitrary auxiliary varieties}

The next argument uses only a single scalar, even though
the indecomposable quotient has dimension two. It applies
without restrictions on Frobenius on the auxiliary variety.

\begin{lem}[A section detected by the cube functional]\label{p2section30}
Let $X$ be a finite free $R$-module with an automorphism
and $f:X\to M=E^3$ equivariant for this automorphism and $s$.
Suppose some fixed $\alpha\in\bigwedge^{12}X$ satisfies
$\rho((\bigwedge^{12} f)\alpha)\ne0$. Then $f$ admits
an equivariant $R$-linear section.
\end{lem}

\begin{proof}
Use a fixed equivariant integral lift
$\lambda:\bigwedge^{12}M\to R$ of the functional defining
$\rho$, as in Section~\ref{scalar29}. Explicitly use the
projection to $(4,4,4)$, $D^{\otimes3}$ and the trace
with $2Q_1+Q_E-1$ in Theorem~\ref{p2defect29}, using the
actual inverse Gram matrix over $R$. Write
$y=(\bigwedge^{12}f)\alpha$ and let $u_j:E\to M$ and
$\pi_i:M\to E$ be the three inclusions and projections.
Define $g_j:E\to X$ by
\[
 \eta(g_j(v))=\lambda\bigl(u_j(v)\wedge
           (\bigwedge^{11} f)(\iota_\eta\alpha)\bigr),
                    \qquad \eta\in X^\vee .
\]
These maps are equivariant. For an endomorphism $T$ write
$\partial_T$ for the degree-preserving derivation of the
exterior algebra acting by $T$ on degree one. Then
\[
       \operatorname{tr}(\pi_i f g_j)
                         =\lambda(\partial_{u_j\pi_i}y).
\]
Indeed expand the trace in a basis of $E$ and its dual.
The resulting operator on $y$ is the sum of exterior
multiplication by the included basis vector after contraction
by the corresponding projected covector.

For $i=j$ the right hand side is $4\lambda(y)$ since only
$(4,4,4)$ enters. For $i\ne j$ only the input with degrees
five at $i$, three at $j$ and four elsewhere enters. By
Theorem~\ref{p2allgen30} it is a sum of products modulo
transfers. The derivation is equivariant, hence preserves
transfers, and by Leibniz carries products of positive even
invariants into such sums. Its value under $\lambda$ is
zero modulo three.

For $h\in\mathcal O$, $\operatorname{tr}(h)\bmod3=8\bar h$,
since the radical acts nilpotently modulo three. Thus the
matrix of $f(g_1,g_2,g_3)$ reduces modulo $\mathfrak m$ to
$(4/8)\rho(y)$ times the identity. It is invertible over
$\mathcal O$. Composing with its inverse gives the section.
\end{proof}

The residue can be tested on another variety when the two maps preserve it up to a unit.

\begin{thm}[Transport of a nonzero residue]\label{p2transport30}
Let $B/K$ be any abelian variety and $j:A_K^3\to B$ a
homomorphism. The following are equivalent.
\begin{enumerate}
\item An invariant cohomology class of codimension six on $B$
pulls back to a class with nonzero $\rho$.
\item The pullback on first cohomology admits a
Galois-equivariant $R$-linear section.
\item There are a homomorphism $r:B\to A_K^3$ over $K$ and
an integer $m$ prime to three with $rj=[m]$.
\end{enumerate}
For prescribed $r$ the pushforward of some invariant class
of dimension six has nonzero $\rho$ exactly when the same
identity holds for some $j,m$. A successful auxiliary has
dimension at least twelve. If its first cohomology has a
perfect alternating form invariant for normalized Frobenius,
its dimension is at least sixteen. Both bounds are sharp
for transport of cohomological invariants.
\end{thm}

\begin{proof}
Apply Lemma~\ref{p2section30} to normalized Frobenius on
first cohomology, then Tate's homomorphism theorem and the
finitely generated cokernel argument of
Theorem~\ref{aux28:universal}. Conversely the encoded
cohomology class of Theorem~\ref{p2cube29} pulls back along
$r$ and then $j$ to $m^{12}$ times itself.

For pushforward use the transpose of pullback on the dual
lattices with contragredient normalized action. We verify
that dualizing the target preserves the nonvanishing test.
Use $P$ on each factor to identify $M^\vee$ with $M$.
The identification of $\bigwedge^{12}M^\vee$ with
$\bigwedge^{12}M$ by the volume takes complementary degrees,
so only $(4,4,4)$ matters. On this component it is a product
of three equivariant isomorphisms on $\bigwedge^4 E$, up to
a unit and ordering sign. After decoding, each acts by an
invertible map on $E^{\otimes2}$ in the relative category.
Such a map is a sum of four-leg matchings by
Theorem~\ref{fusion28four}. An internal edge gives a pair
times a four-letter invariant on the six legs, killed by
$\delta$. Through edges act by a scalar under $\delta$ by
the single-leg and permutation calculation in
Theorem~\ref{p2plucker30}. The scalar is nonzero by applying
the same argument to the inverse. This proves the claim
on duality. The lemma now gives a section for the transpose,
and transposing back gives the required retraction as above.
The converse uses $r_*j_*=[m]_*$ on six-dimensional classes.

At least three copies of $E$ split off in either case.
In the alternating case the multiplicity is even by
Theorem~\ref{aux28:universal}, hence at least four.
For equality use $A_K^3$ and $A_K^4$ respectively, the latter
with two hyperbolic pairs formed using $P$.
\end{proof}

Applying this transport to an Albanese map restricts the possible sources of the missing class.

\begin{cor}[Albanese varieties and sums of cycles]\label{p2alb30}
If a smooth projective geometrically integral sixfold $Y/K$
admits a map $a:Y\to A_K^3$ with $\rho(a_*[Y])\ne0$, then $A_K^3$
is a retract of $\operatorname{Alb}(Y)$ up to an integer prime
to three. The same dimension bounds apply. Moreover $\rho$
kills Pontryagin products on the cube of invariant classes
of positive dimensions adding to six.
\end{cor}

\begin{proof}
As in Corollary~\ref{aux28:alb}, apply Lang's theorem and
factor $a$ up to translation through the Albanese variety.
For the second assertion addition on homology is exterior
multiplication. Identify dual first cohomology by $P$ and
apply the duality calculation in Theorem~\ref{p2transport30}
and the vanishing on products.
\end{proof}

These splitting conditions concern transport of invariant
classes. When the retraction exists, transporting an
\emph{algebraic} witness back and forth is reversible up to
a unit. The conditions do not supply such a witness.

\begin{cor}[A limit on specialization from the complex model]\label{hodge29limit}
Consider products of positive-codimension integral Hodge classes
on $J^3$ of total codimension six. Under an identification of
$H^1(J,\mathbb Z_3)$ with $E$ carrying $t$ to the normalized
generator, every such product has zero $\rho$. The same holds
when a generator is replaced by another generator of the
cyclic group.
\end{cor}
\begin{proof}
In the notation of \cite{Alb30}, write $h=(1,4,7,6)$ and let $r_i$ count the difference of multiplicities of exponents $h_i$ and $-h_i$. The Hodge condition is $r_1=r_2=r_3=r_4$. The sum of the exponents
is $\sum_i h_i r_i$. For a Hodge monomial this is a multiple
of $1+4+7+6=18$. Thus each input is fixed under the simultaneous
order-nine action. Invariance descends to integral coefficients
by torsion-freeness. Apply Proposition~\ref{p2indecomp29} to
the identified exterior algebra. Replacing a generator does
not change the invariants or the transfer subgroup.
\end{proof}
This is a statement about the specified equivariant comparison
of cohomology rings. In particular it applies to specializations
of algebraic products under this comparison. Section~\ref{hodgeimage32} will address indivisible Hodge
classes for the same comparison.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{The geometric curve input}}
{\centering\small\scshape The geometric curve input\par}\nopagebreak
\section{The geometric one-cycle input at odd primes}\label{p1app29}

We give a detailed version of the part of Chen's argument
needed for the first test. The use of a pencil, reflection groups
and a Frobenius coset is due to Chen
\cite[\S\S3--6 and 8]{fer22:chen}. Here the ambient cohomology
is torsion-free in two degrees. A primitive functional itself
supplies the required vector in the radical. This allows us to
work inside a unimodular surface lattice and to compute the
congruence correction there, also at three. We do not need
generation of the kernel of restriction to geometric cohomology.

\begin{thm}[Geometric generation from a surface]\label{p1appthm29}
Let $X$ be a smooth projective geometrically connected variety of
dimension $d\ge 3$ over a finite field $k$. Let $\ell$ be odd
and invertible in $k$, and put $O=\mathbb Z_\ell$. Assume that
$H^2(\bar X,O)$ and $H^3(\bar X,O)$ are torsion-free. Every
Galois invariant in
$H^{2d-2}(\bar X,O(d-1))$ is the pushforward of an invariant
in $H^2(\bar S,O(1))$ for a smooth projective geometrically
connected surface $S$ mapping to $X$ over a finite extension
of degree prime to $\ell$, with trace included in pushforward.
For abelian varieties this supplies the geometric step at odd
primes in Corollary~\ref{p1input29}. The subsequent divisor
input is \cite{oaidiv29}.
\end{thm}

\subsection{Choosing the pencil and the integral lift}

In this proof all cohomology groups of varieties are geometric
unless specified otherwise. Write $F=O/\ell$. By duality and
the coefficient sequences the untwisted functional description of the target is the dual of
$L=H^2(\bar X,O(1))$ and $L/\ell L=H^2(\bar X,F(1))$.
A nonzero invariant functional is a power of $\ell$ times
a primitive invariant functional $\lambda$. We work with the
latter. Every auxiliary extension in what follows may be taken
of degree prime to $\ell$. The zero class is obtained by taking the zero class on
a smooth complete intersection. The constructions requiring a point
of a nonempty open in a geometrically irreducible parameter
space allow such extensions by Lang--Weil.

Cut down to a smooth threefold $Y$ by successive smooth very
ample sections, leaving degrees one and two unchanged by weak
Lefschetz, including with finite coefficients. Put $m=\operatorname{rk}L$
and $a=\dim_F H^1(\bar Y,F)$. Blow up $e$ distinct rational
points on $Y$ with $e=1$ or $3$. Denote the threefold by $Y'$
and the exceptional planes by $D_j$. Choose a very ample class
$H$ on $Y$ and on $Y'$ use the linear system of class
\[
      B=\ell^2 nH-t\sum_{j=1}^e D_j ,
\]
with pullback understood, $t$ large and even with
$t\equiv 2\pmod\ell$, and $n$ sufficiently large and even.
It separates the jets needed for a Lefschetz pencil. Indeed
$MH-\sum D_j$ is very ample for $M$ large, and one can use
its $t$-th power times a globally generated bundle. Separation
of second jets and of first jets at two distinct points makes
the locus of sections with a worse singularity or two singular
points have codimension at least two. The ordinary quadratic
condition means that the projective tangent conic is smooth,
also in characteristic two. A general pencil has smooth base
curve and regular total space and only single ordinary quadratic
points in singular fibres.

On a smooth geometric member $S$ put $T=H^2(S,O(1))$ with its
intersection pairing $(\ ,\ )$. By weak Lefschetz $H^1(S,F)$
lifts integrally, so $T$ has no torsion. Duality then also
excludes torsion in $H^3(S,O)$ and gives a unimodular $T$
with full reduction in degree two. The restriction
\[
 N=H^2(\overline{Y'},O(1))
    = L\oplus\bigoplus_{j=1}^e O[D_j]\ \lhook\joinrel\longrightarrow T
\]
is primitive by weak Lefschetz modulo $\ell$. It is
nondegenerate rationally by hard Lefschetz. Its Gram matrix
has the block on $L$ divisible by $\ell^2$, and an orthogonal
exceptional block $-t I_e$, by the blowup formula. Set
$M=N^\perp$ in $T$. Then $T/M=N^\vee$ by unimodularity and
primitivity, and $M$ is saturated. With bars on modules denoting
reduction modulo $\ell$ we have
\[
     \bar M=\bar N^\perp,\qquad
     D=\operatorname{rad}\bar M=\bar L,\qquad V=\bar M/D.
\]
Here and below orthogonality after reduction is in $\bar T$.

We arrange $s=\dim_F V$ odd, at least eleven, and
$\ell\nmid s+2$. Indeed
$s=\chi(S)-2+2a-2m-e$. By adjunction the Euler characteristic is
the degree of $B c_2(Y')-B^2 c_1(Y')+B^3$. Each point changes
this degree from the unblown value by $2t^2-t^3$,
since $D_j^3=1$, $c_1(Y')|_{D_j}=2h_j$ with $h_j$ the
plane hyperplane class, and $c_2(Y')|_{D_j}=0$. Thus each
point changes $s$ by an odd integer congruent to $-1$ modulo
$\ell$. Before blowup $s$ is even. The two odd choices differ
by $-2$ modulo $\ell$, and $s$ grows cubically with $n$.

Extend $\lambda$ by zero on the exceptional classes and lift
it to $x\in T$. For $y\in L$ with $\lambda(y)=1$, the image
of $y$ in $N^\vee$ is divisible by $\ell^2$. Thus there is
$u\in T$ with
\[
           b=y-\ell^2 u\in M,\qquad
           (b,M)\subset\ell^2O,\qquad (x,b)\equiv1\pmod\ell .
\]
Geometric monodromy fixes $N$ pointwise, so it fixes $b$
modulo $\ell^2 T$. Arithmetic monodromy preserves $N,M$ and
fixes $x$ modulo $M$.

\subsection{The geometric group on the residual lattice}

Let $G$ be the compact geometric monodromy group on $T$ over
the smooth locus of this pencil. We record why its vanishing
cycles $\delta$ span $M$ and are conjugate up to sign.
Picard--Lefschetz gives
\[
       (\delta,\delta)=-2,\qquad
       r_\delta z=z+(z,\delta)\delta .
\]
Around each singular member the image of inertia is generated
by this reflection, including the quadratic wild case in
characteristic two
\cite[Exp.~XV, 2.2.5 and 3.4]{sgap1a29}.
All paths are allowed. Inertia normally generates the
geometric group since the projective line has no nontrivial
connected finite \'etale cover. The conjugacy theorem of
Orgogozo and Gabber \cite[Theorem~5.2]{illp1a29} applies at
every finite coefficient level. Compactness gives conjugacy
of the integral vanishing lines. All roots belong to $M$
since $N$ is fixed.

For spanning, let $f$ be the pencil map from the blowup of
$\overline{Y'}$ along the smooth base curve $C_0$ to the
geometric projective line, and $j$ the inclusion of the
smooth locus in that line. Use coefficients $F$ and suppress
twists geometrically. Specialization at one node identifies
the second cohomology of the singular fibre with the
orthogonal complement of $\bar\delta$, by the vanishing
cycle sequence and the unit square $-2$. Thus
$R^2 f_*F=j_*j^* R^2 f_*F$. The first direct image is
constant by weak Lefschetz and specialization.
In the Leray spectral sequence the only possible outgoing
differential from $(0,2)$ has target $(2,1)$. That target
survives. Indeed restriction to the exceptional divisor
$C_0\times\mathbb P^1$ is injective on this term by
$H^1(\overline{Y'},F)\hookrightarrow H^1(C_0,F)$, and the
product spectral sequence has zero differentials. Consequently
all fixed vectors in $\bar T$ come from the total space.
By the blowup formula its extra class restricts to $[C_0]$
on $S$, already ambient. Hence $\bar T^G=\bar N$. Taking
orthogonal complements and using Nakayama proves spanning.

Let $J$ be the image on $V$. The projected roots have nonzero
square, span $V$, and their lines form a single orbit.
Consequently $V$ is absolutely irreducible. A nonzero stable
subspace over any extension field pairs nontrivially with some
root and contains that root by subtraction of its reflected
image. It then contains all roots.

We need $H^1(J,V)=0$. For clarity, the finite group argument
is the odd case of \cite[Proposition~3.2]{fer22:chen}.
An orthogonal group in odd characteristic has no
transvections. Indeed a unipotent rank-one modification of
the identity would have isotropic image line $Fv$, and norm
preservation for $z\mapsto z+\alpha(z)v$ would give
$\alpha(z)(z,v)=0$ identically. Apply the reflection group
classification \cite[pp.~478--480, table and \S\S0.3--0.8]{zsp1a29}.
In odd dimension $s\ge11$ all exceptional rows disappear.
The deleted permutation representation on $s+2$ letters
requires $\ell\mid s+2$ and was excluded. In the monomial
rows a diagonal pair $c,c^{-1}$ with $c^2\ne1$ would force
the first basis vector to pair to zero with every vector,
by moving the reciprocal entry. Only the signed permutation
rows remain among the monomial possibilities. For these, the
ordinary augmentation representation on $s+1$ letters, and
the orthogonal rows, the table and \S0.8 give $s$ generating
reflections $r_i$. This number of generators suffices over
the original field since reflection rank is unchanged by
scalar extension. The map
\[
       V\longrightarrow \bigoplus_{i=1}^s (r_i-1)V,
       \qquad v\longmapsto ((r_i-1)v)_i
\]
is an isomorphism by injectivity and dimensions.
Every cocycle takes $r_i$ into $(r_i-1)V$ since $r_i^2=1$,
so one coboundary agrees with it on all generators.

The kernel of the action on $V$ acts on $\bar M$ by the full
additive group $\operatorname{Hom}_F(V,D)$. To see this, its
image is a $J$-submodule since $D$ is pointwise fixed.
Absolute irreducibility and the invariant form identify that
submodule with $D'\otimes V$ for some $D'\subseteq D$.
If $D'$ is proper, push the extension of $V$ by $D$ out along
a nonzero form on $D$ vanishing on $D'$. The resulting
extension of $V$ by $F$ factors through $J$ and splits by
the vanishing just proved. This is impossible, since the
images of $r_\delta-1$ span $\bar M$ and therefore span any
quotient, whereas on a split extension they miss the trivial
factor.

\subsection{Congruence corrections in the surface lattice}
We now correct the isometry to the required precision without moving the invariant part of the lattice. The following operators make each correction explicit.

For $v\in M$ define endomorphisms of $T$ by
\[
      A_v(z)=(z,v)b-(z,b)v,\qquad U_v=1+A_v+A_v^2/2 .
\]
Modulo $\ell^2$ one has $A_v^2(z)=-(v,v)(z,b)b$,
$A_v^3=0$ and $U_v U_w=U_{v+w}$. For each root $\delta$,
the full translation group just obtained carries
$\bar\delta$ to $\bar\delta+\bar b$. The product of the
reflection in $\delta$ with the conjugated reflection, in that
order, acts modulo $\ell$ on all $T$ as $U_\delta$ by direct
multiplication. Since the roots span $M$, for every $v\in M$
an even reflection word $g_v$ acts as $U_v$ modulo $\ell$.

Here the stronger divisibility of $(b,M)$ provides a short
lifting calculation. Write $g_v=U_v+\ell X_0$. Both $g_v$ and $U_v$
induce the identity modulo $M$ and fix $b$ modulo
$\ell^2T$. Saturation gives $X_0 T\subseteq M$, and
$X_0 b\equiv0\pmod\ell$.
Writing $A=A_v$ and $U=U_v$ gives
\[
 A^2X_0=X_0A^2=AX_0A=0\pmod\ell .
\]
To check the last identity, observe that $X_0A(z)$ is
congruent to $-(z,b)X_0 v$, so its image under $A$ is
$-(z,b)(X_0v,v)b$ modulo $\ell$. The last coefficient is
zero. Indeed $U$ is an isometry modulo $\ell^2$, and
$g_v$ is an isometry, so $(Uv,X_0v)=0$ modulo $\ell$.
As $Uv-v$ is a multiple of $b$ modulo $\ell$ and $X_0v$
belongs to $M$, this gives $(v,X_0v)=0$ modulo $\ell$.
It follows that
\[
 \sum_{i=0}^{\ell-1} U^i X_0 U^{\ell-1-i}
 \equiv\ell X_0+\binom{\ell}{2}(AX_0+X_0 A)
 \equiv0\pmod\ell .
\]
Consequently $g_v^\ell\equiv U^\ell\equiv1+\ell A_v$
modulo $\ell^2$. Repeated powering gives
\begin{equation}\label{p1correction29}
       g_v^{\ell^j}\equiv1+\ell^j A_v
                   \pmod{\ell^{j+1}},\qquad j\ge1 .
\end{equation}
This includes the first lift at $\ell=3$.

Put $W=M\otimes\mathbb Q_\ell$ and $r=\dim W$.
The image of $G$ on $W$ contains an open subgroup of
$\operatorname{SO}(W)$. First it is infinite. Take $v,w\in M$
with $(v,w)$ a unit, possible since $V$ is nondegenerate and
nonzero. The displacement of $w$ in \eqref{p1correction29}
has valuation exactly $j$, as $\bar b\ne0$. Deligne's
reflection lemma \cite[\S4.4, Lemma~4.4.2]{delp1a29} now
gives Zariski closure $\operatorname{O}(W)$, since the group
is topologically generated by reflections in a single orbit
of lines spanning the nondegenerate space. The span of
logarithms of elements sufficiently near the identity is
nonzero and stable under conjugation by this closure. It
is an ideal of the simple orthogonal Lie algebra since
$r\ge11$, hence the whole Lie algebra. Choose a basis of
these logarithms. Multiplying the associated one-parameter
subgroups for parameters in $\mathbb Z_\ell$ gives an open
neighbourhood by the inverse function theorem. Their values
lie in the compact group by continuity of integral powers.

\subsection{A Frobenius lift with an open fixed-vector condition}

Write $x=y_0+z_0$ in the rational orthogonal decomposition
$W\oplus N_{\mathbb Q_\ell}$. Arithmetic monodromy fixes $z_0$
since it preserves both summands and fixes $x$ modulo $M$.
We can arrange $(y_0,y_0)\ne0$ by adding a multiple of a
root to $x$, since its square is a quadratic polynomial with
nonzero quadratic term. The congruence $(x,b)\equiv1$
persists.

Choose an arithmetic Frobenius lift $h$ acting on $T$,
multiplying on the left by one geometric reflection if
necessary to obtain $\det(h|W)=(-1)^{r-1}$. Put $v=hx-x\in M$.
Then $(x,v)=-(v,v)/2$, $(hx,b)\equiv1\pmod\ell$ and
$U_v(hx)\equiv x\pmod\ell$. Replacing $h$ by $g_vh$
therefore makes $hx-x\in\ell M$ by saturation. At stage $j\ge1$
write $hx-x=\ell^j v$. Now $(x,v)=-\ell^j(v,v)/2$, so
$A_v(hx)\equiv -v\pmod\ell$. Multiplication on the left by
$g_v^{\ell^j}$ improves the congruence by one power of $\ell$.
Compactness gives an element $h_0$ of the same geometric
coset fixing $x$ and having the prescribed determinant.

To pass to a finite field point we need an open condition.
The element $h_0$ fixes $y_0$. On the nondegenerate space
$W_0=W\cap y_0^\perp$ the determinant of its restriction
is $(-1)^{r-1}$. We may multiply by a geometric element acting
trivially on $y_0$ so that the restriction acquires no eigenvalue
one. Indeed the available multipliers contain an open subgroup
of $\operatorname{SO}(W_0)$ by openness on $W$, hence are
Zariski dense there. The desired open is nonempty since
$-(h_0|_{W_0})^{-1}$ belongs to this special orthogonal group.
Denote the new element by $h_1$. It still fixes $x$ because
geometric monodromy fixes $N$ pointwise.

Near $h_1$ in arithmetic monodromy the determinant on $W$ stays
$(-1)^{r-1}$. Orthogonality pairs eigenvalues with their
reciprocals, so one is necessarily an eigenvalue. It stays
simple on a neighbourhood. A nonzero minor of rank $r-1$
allows continuous choice of a fixed vector $y_h$ with
$y_{h_1}=y_0$. Shrink the neighbourhood so that $y_h-y_0\in M$.
Then $y_h+z_0\in x+M$ is an integral fixed lift of $\lambda$.

Pass to a finite monodromy quotient determining a neighbourhood
contained in this open, and retain also the degree modulo
$\ell$. The finite-field Chebotarev theorem on the smooth
pencil locus realizes the conjugacy class of the image of $h_1$
at a closed point. The degree is $1$ modulo $\ell$ because
$h_1$ is in the coset of arithmetic Frobenius. We use arithmetic
Frobenius consistently here, and inversion does not change
fixed vectors. The lift condition is invariant under conjugation
since $x+M$ is stable. The resulting surface therefore has
a fixed integral class inducing $\lambda$ by restriction
duality. By the projection formula its pushforward to $X$
is the desired class over this extension. Divide the class
on the surface by the total extension degree, a unit in $O$,
before tracing to $k$, and restore any removed power of
$\ell$. This proves Theorem~\ref{p1appthm29}.

In particular $A_K^2$ satisfies the freeness assumptions by
the exterior algebra description. The proof gives generation
by surface cohomology without using the divisor theorem.
Turning the fixed surface class into a cycle still uses the
divisor input for the resulting surface, as in
Corollary~\ref{p1input29}. The argument does not give
a corresponding production of codimension-three cycles.

\section{A smooth-source formulation of the outstanding test}
\label{smooth30sec}
There is no need to search singular sixfolds separately. We give
a precise version since changing the field by a multiple of three
would erase the test.

\begin{cor}[Smooth witnesses and irregularity]\label{smooth30}
Assume \textup{(P1)} over the normalized field $K$. Condition
\textup{(P2)} is equivalent to the existence, over a finite
extension $L/K$ of degree prime to three, of a smooth projective
geometrically integral sixfold $Y$ and a morphism
$a:Y\to A_L^3$ with $\rho(a_*[Y])\ne0$.
Every such $Y$ has
\[
 \dim\operatorname{Alb}(Y)\ge12,\qquad
 \dim H^1(\bar Y,\mathbb Q_3)\ge24 .
\]
If the Albanese admits a polarization of degree prime to three
over $L$, replace the bounds by $16$ and $32$.
\end{cor}
\begin{proof}
Use Theorem~\ref{p2cube29} and take an integral component $Z$
of a witnessing cycle with nonzero residue. Apply Gabber's
prime-to-$\ell$ alteration theorem over a field
\cite[global resolution over a field]{Gab30} with $\ell=3$.
The coefficient prime is invertible and $Z$ is projective
over the perfect field $K$. The resulting proper alteration
of degree prime to three has smooth quasi-projective source
over a finite extension of degree prime to three. It is
projective by properness. If necessary retain a dominant
component with degree prime to three and pass to its field
of constants. The latter degree divides the generic degree
over the constant field of $Z$, and the degree of the constants
of $Z$ over $K$ itself must be prime to three. Indeed otherwise
the cycle class would be an additive transfer from the cubic
extension, by summing the geometric components over their
fields of definition. The same divisibility argument can be
applied directly to the dominant component over $K$ using
the tower of function fields. Over its full field of constants
it is geometrically integral, by perfectness and normality.
The pushforward to $A_K^3$ is a multiple of $[Z]$ by a unit at
three. Transfer on the invariant lattice from $L$ is multiplication
by $[L:K]$, since $s^{[L:K]}$ generates the same group as $s$.
This proves nonvanishing over $L$ and proves the converse by
the same transfer. Here the residue over $L$ is computed using
the original maps on the common invariant lattice.
Corollary~\ref{p2alb30} and Theorem~\ref{p2transport30} give
the bounds, using the alternating form from a prime-to-three
polarization and the first cohomology of the Albanese.
\end{proof}

\section{Propagation of the integral defect}\label{propagate31}

The indecomposable dimensions in Theorem~\ref{p2allgen30}
allow products of arbitrary invariants. We now keep the
image of actual cycles throughout. In particular, a missing class
on the cube would force missing classes on every higher power
with a precisely constrained multiplicity. Our method separates
two layers of the invariant space using the radical of a trace
pairing. All spaces in this section are over $k_0=\mathbb F_3$
unless an integral lattice is specified.

\subsection{The two layers of a tensor word}

Use the relative category of Section~\ref{fusion28sec} and
put $M_q=\operatorname{Hom}_r(\mathbf1,E^{\otimes q})$ for $q\ge1$.
The number $q$ here counts tensor positions. Equip $M_q$ with
the symmetric pairing induced by $P^{\otimes q}$.
Write $N_q$ for its radical and $B_q=M_q/N_q$.
The quotient by negligible morphisms goes back to Barrett and
Westbury \cite[Theorem~2.9]{BW31}. We recall the partial trace argument of
\cite[Lemma~2.3]{EO31} directly over $k_0$. A map is negligible
if its composite with every map in the reverse direction has
trace zero. Composition preserves this condition by cyclicity
of trace. Tensoring with an identity also preserves it, since
one can first trace the reverse map over the added factor.
On maps out of $\mathbf1$ the condition is precisely membership
in $N_q$ by duality. In particular the tensor product, projection
and contraction operations below descend to the spaces $B_q$.

Recall the radical generator $a$ of
Theorem~\ref{p2defect29}, and let $a_i$ denote its action in
position $i$. Put $Q=S_+-C_PP/8$ as in
Theorem~\ref{fusion28four}. For distinct indices $i,j$ write
$Q_{ij}$ for this projection on the indicated pair and set
$T_{ij}=2Q_{ij}-1$. We use ordinary permutations, absorbing
cohomological signs into coefficients.

\begin{lem}[A binary decomposition]\label{binary31}
For every $q\ge1$ each $a_i$ induces an isomorphism
$B_q\to N_q$. On both spaces the involutions $T_{ij}$
are simultaneously diagonalizable. The lines in either
decomposition are indexed by
\[
 \left\{\epsilon\in\{1,-1\}^{q}:
                \sum_i\epsilon_i\equiv0\pmod3\right\}
                  /\{\epsilon\sim-\epsilon\}.
\]
The eigenvalue of $T_{ij}$ is $\epsilon_i\epsilon_j$.
On $B_q$ the lines are mutually orthogonal and nondegenerate.
On a line of $B_q$ the maps to $N_q$ satisfy
$a_j=(\epsilon_i\epsilon_j)a_i$.
\end{lem}

\begin{proof}
The relative ring of endomorphisms of $E$ is
$k_0[a]/(a^2)$ and its trace on $x+ya$ is $8x$.
Isolate the $i$th position to identify $M_q$ with
$\operatorname{Hom}_r(E,E^{\otimes(q-1)})$.
By Lemma~\ref{fusion28table}, only the summands $E$ of the
target contribute. If their number is $m_q$, this is a free
module of rank $m_q$ over the displayed ring. Pairing with
all maps in the reverse direction tests precisely the scalar
part of each component, by the trace formula. Its radical
is therefore the kernel and image of multiplication by $a$.
The adjoint on the isolated leg merely changes the sign of
$a$. This proves the isomorphism and shows that
$\dim B_q=m_q$. The multiplicities of $\mathbf1,U$ in
$E^{\otimes j}$ are equal for $j\ge1$, and both equal the
multiplicity of $E$ in $E^{\otimes(j-1)}$. The tensor rule
therefore gives $m_1=0$, $m_2=1$ and
$m_{q+2}=m_{q+1}+2m_q$, whence
\[
                    m_q=(2^q+2(-1)^q)/6 .
\]

Each $a_i$ commutes with all $Q_{jl}$ in the relative category.
For a common position this uses the absence of maps between
the summands $E$ and $\mathbf1\oplus U$ of $E^{\otimes2}$.
On the $E$ summand we have $a_i=a_j$ since the swap acts
as the identity there. On the complement $a_i+a_j$ preserves
the symmetric and alternating parts separately. Both
restrictions vanish since they are skew-adjoint on orthogonal
summands with scalar endomorphism rings. Thus
\[
                       a_i T_{ij}=a_j.
\]
On $B_q$ this implies $T_{ij}T_{jl}=T_{il}$ for distinct
indices by cancellation of the isomorphism $a_i$. Symmetry
and involutivity imply commutation for pairs sharing an
index, and disjoint pairs commute already on tensor powers.
Taking $\epsilon_1=1$ and diagonalizing $T_{1j}$ gives the stated
sign convention. The isomorphisms $a_i$ intertwine all these
operators, so the same convention works on $N_q$.

We verify that every listed sign pattern occurs. The pair
$C_P$ has opposite signs and squared norm $8$. The triple
$t$ has equal signs and nonzero squared norm by
Theorem~\ref{p2defect29}. Indeed the complement of $Q$ in two
positions gives no invariant on adding the third position,
since $(\mathbf1\oplus U)\otimes E\simeq_r E\oplus E$.
A pattern with sum divisible by three splits into opposite
pairs and equal triples by removing opposite signs first.

To join two nonzero vectors $v,w$ of nonzero squared norm
on disjoint sign patterns, prescribe the relative sign of
one position from each. Project their tensor product by
$Q_{ij}$ or $1-Q_{ij}$ accordingly. Both choices have nonzero
norm. In fact the partial trace of $vv^*$ retaining only the
marked leg is self-adjoint on $E$, hence scalar, and its value
is $\langle v,v\rangle/8$ times the identity. The corresponding
formula holds for $w$. Consequently for either projection $J$
the new squared norm is
\[
     \langle v,v\rangle\langle w,w\rangle
                \operatorname{tr}(J)/8^2 .
\]
The traces of the two projections are $8$ and $56$ in $k_0$,
both units. Internal signs are preserved on $B_q$ by commutation.
This realizes every listed pattern. Their count equals $m_q$,
by filtering $(x+x^{-1})^q$ for powers divisible by three
using the three complex cube roots of unity and dividing by
two. Hence these exhaust the space and each has multiplicity
one. The involutions are self-adjoint, giving orthogonality.
\end{proof}

For example, at even length $q=2r$ the pair matchings span
exactly the balanced part of $B_q$, of dimension
$\binom{2r}{r}/2$. Each matching imposes opposite signs on
its edges. Conversely choose a matching of the two sign sets
of a balanced pattern and apply the joining projections in
the proof. They preserve the span of pair matchings, since
they are combinations of permutations, insertion of $C_P$
and contraction by $P$. This gives a second count of the
ten balanced lines at length six.

\subsection{Algebraic classes and the two sets of imbalances}

For the remainder of this section assume \textup{(P1)} and
work over the normalized field $K$. For positive even $q$
let $C_q\subset M_q$ be the image of pure algebraic classes
in the $q$ degree-one positions on $A_K^q$. Projection to
these positions is algebraic by Theorem~\ref{fusion28powers}.
The operations $a_i$, insertion of $C_P$, contraction by $P$,
permutation and $Q_{ij}$ preserve algebraicity, by Tate's
homomorphism theorem, the divisor theorem and \textup{(P1)}.
Consequently the image of $C_q$ in $B_q$ and its intersection
with $N_q$ are direct sums of the lines in
Lemma~\ref{binary31}. Indeed the joint eigenprojections on
each layer are products of the projections $Q_{ij}$ and
$1-Q_{ij}$. We do not assume that they commute on $M_q$.

For a sign pattern at even length call
$j=\sum_i\epsilon_i/6$ its signed imbalance, using either
representative. It is an integer. Let $\mathcal D$ be the set
of signed imbalances occurring in the image layer, and
$\mathcal L$ those occurring in the intersection layer, as
$q$ varies. Include both signs in these sets.

\begin{prop}[Propagation of the two layers]\label{layers31}
Membership in either layer depends only on the signed
imbalance. Moreover
\[
 \mathcal D\le\mathbb Z,\qquad
 \mathcal D\subseteq\mathcal L=-\mathcal L,\qquad
 \mathcal D+\mathcal L=\mathcal L .
\]
\end{prop}
\begin{proof}
Permutations allow all placements of a sign pattern. Adjoining
an opposite pair preserves occurrence in the image layer by
the joining argument. Conversely, to remove an opposite pair
leaving at least two positions, contract the pair by $P$.
This has nonzero value on the chosen line in $B_q$. In fact
its pairing with a generator of the shortened line equals
the original pairing against that generator tensored with
$C_P$. The relevant component of this last tensor is nonzero
by the joining argument. The other components are orthogonal.
The contraction lands in the shortened line since projections
on the remaining positions commute with contraction. These
arguments work also in the intersection layer by writing a
generator as $a_i$ applied to a lift of the corresponding
line in $B_q$, using a marked position $i$ retained throughout.
The isomorphism $a_i:B_q\to N_q$ commutes with adjoining
and contracting a disjoint pair and with the joining
projections. Thus one can remove all opposite pairs except
the final pair when the imbalance is zero. This proves the
first assertion. Both layers contain zero imbalance by
$C_P$ and $a_1C_P$. More generally $a_i$ gives the inclusion
$\mathcal D\subseteq\mathcal L$.

For two lines in the image layer multiply algebraic lifts
on disjoint positions. Applying a joining projection realizes
the sum of any two chosen signed imbalances, by the same norm
calculation. For one line in the intersection layer write it
as $a_i v$ where $v$ lifts the corresponding generator in
$B_q$. The lift $v$ need not be algebraic. The product of
$a_i v$ with an algebraic lift of the other line is algebraic,
and its projection is nonzero because $a_i$ commutes with
the projection and is injective on the image layer.
This proves the two addition assertions, and sign reversal
gives the subgroup property.
\end{proof}

\subsection{The full cokernel in every degree}

Write $d_{n,c}$ for the dimension of the cokernel of the
integral cycle map in codimension $c$ on $A_K^n$ at three.
These cokernels are killed by three since cubic transfers
are algebraic. Set
\[
 \gamma_j=\mathbf1_{\{j\notin\mathcal D\}}+
           \mathbf1_{\{j\notin\mathcal L\}}\qquad(j\ge1).
\]
Use coefficient extraction in formal variables $x,z$.

\begin{thm}[The defect polynomial]\label{defect31}
Under \textup{(P1)} the full cokernel dimensions satisfy
\[
 d_{n,c}=\sum_{j=1}^{\lfloor n/3\rfloor}\gamma_j
 [x^{2c}z^{6j}]
 \Big((1+xz)(1+x/z)(1+x^3z)(1+x^3/z)\Big)^n .
\]
In particular, with $d_n=\sum_{c=0}^{4n}d_{n,c}$,
\[
              d_n=\sum_{j=1}^{\lfloor n/3\rfloor}
                    \gamma_j\binom{4n}{2n-6j}.
\]
Here $\gamma_1=e$ of Corollary~\ref{p2alg30}.
Condition \textup{(P2)} holds if and only if $\mathcal D=\mathbb Z$.
\end{thm}

\begin{proof}
At length $2r$ the dimension missing from $C_{2r}$ in $M_{2r}$
is the sum of the missing dimensions in the two layers by
the exact sequence for $N_{2r}\subset M_{2r}$. For $j>0$
there are $\binom{2r}{r-3j}$ lines of absolute imbalance $j$
in each layer, counted using the representative of positive
sum. The balanced part is fully realized in both layers.
Thus the dimension missing is
$\sum_{j\ge1}\gamma_j\binom{2r}{r-3j}$, with out-of-range
coefficients zero.

We justify that each exterior multidegree $\mathbf d$
of even total degree contributes exactly the same defect as
the word of length $b(\mathbf d)$ of
Theorem~\ref{p2range29}. We must be able to select the
multidegree starting with an arbitrary algebraic class.
Here are the required maps in both directions, modulo
transfers. In degrees zero and eight use the origin and
integration. In degree one use its projector, in degree two
use $\Delta_{1,1}$ followed by the two first-degree projectors
and exterior multiplication divided by two in the reverse
direction, and in degree three use $R_3,L$. In degree four
use $D,F$ of Lemma~\ref{p2store29}. Each decoding operation
kills all other degrees. In particular the integral defining
$R_3$ requires degree three.

For clarity, the complementary degrees $8-d$ for $0\le d\le3$
can also be treated by transposing these maps. The transpose
of a forward map into degree $d$ is evaluated by cup product
and integration and therefore selects exactly degree $8-d$.
On its word positions use $P$ and $C_P$ for duality, and
the self-adjoint antisymmetrizer for a degree-two block.
These transposes are algebraic operations on pure inputs.
Indeed the forward map from a word is represented by the
tensor obtained by feeding the first halves of copies of
$C_P$ into the map. Cup the exterior output against the
given input and integrate, keeping the other halves.
Conversely the transpose of a decoder is obtained by applying
that decoder to the first output of the diagonal class of
$A_K$ and retaining the second output. Pair its word positions
with the new input using \textup{(P1)}. The diagonal realizes
the inverse Poincar\'e pairing with the corresponding order
of factors. These two transposes are inverse in the relative
category by duality. Any sign from reordering odd positions
is included in the order of contraction.

This leaves $b(\mathbf d)$ copies of $E$ and possibly some
copies of $U_2=\bigwedge^2E$. Cancel two copies of $U_2$ at a
time by $U_2^{\otimes2}\simeq_r\mathbf1$, then, if necessary,
use $U_2\otimes E\simeq_r E$. Both directions of each
isomorphism are realized by invariant tensors on four legs
using Theorem~\ref{fusion28four} and \textup{(P1)}.
When no $E$ remains, either the unit or the invariant of one
$U_2$ is realized, giving zero defect. The decoders kill every
other multidegree and the forward maps land in a pure one.
Since all discarded transfers are algebraic, the cokernel
therefore splits as the sum of the indicated word cokernels.

At a single position of degree $d$ the contribution to the
generating polynomial is $x^d(z+z^{-1})^{b((d))}$, with
$b((d))$ the same counting rule applied to one entry.
Summing this expression for $0\le d\le8$ gives precisely the
four factors in the theorem. An exponent $6j$ of $z$ forces
even total degree. Set $x=1$ and use
$(1+z)^{2n}(1+z^{-1})^{2n}=z^{-2n}(1+z)^{4n}$
to get the total dimension. At $n=3$ only $\gamma_1$
contributes, and the cube criterion gives the last assertions
since a subgroup containing one equals $\mathbb Z$.
\end{proof}

The first coefficient detects failure on the cube. The subgroup condition forces that failure to persist as the exponent grows.

\begin{cor}[A gap in the growth of the cokernels]\label{gap31}
Assume \textup{(P1)}. Either \textup{(P2)} holds, or
$e\in\{1,2\}$ and
\[
 d_n\ \ge\ e\binom{4n}{2n-6}\quad(n\ge3),\qquad
 \liminf_{n\to\infty}\frac{d_n}{16^n}\ \ge\ \frac e{24}.
\]
In particular even a subsequence with $d_n=o(16^n)$ suffices
to prove \textup{(P2)}. For $3\le n\le5$ equality holds in
the finite bound, giving $e,120e,4845e$.
\end{cor}
\begin{proof}
The finite estimate follows by retaining the first summand.
For a fixed positive integer $h$ put
$S_h(n)=\sum_{j\ge1}\binom{4n}{2n-6hj}$. Then
$S_h(n)/16^n\to1/(12h)$. Indeed summing over all integer $j$
is the roots-of-unity filter on $(1+z)^{4n}$ at order $6h$
for the residue $2n$. Only $z=1$ has $|1+z|=2$. The middle
term is $o(16^n)$ by Stirling's formula, and the two tails
are equal.

If $\mathcal D=\{0\}$, the first indicator contributes
$S_1(n)$, which suffices. Otherwise write
$\mathcal D=h\mathbb Z$ with $h\ge2$. The first indicator
contributes $S_1(n)-S_h(n)$, giving a limiting ratio at least
$1/24$. For $e=2$ the set $\mathcal L$ also misses $1$ and
hence the full residue class $1$ modulo $h$. By sign symmetry
it misses $-1$ modulo $h$ as well. The sum over both tails
for these missing residues contains the entire progression
of indices $2n-6$ modulo $6h$. Its ratio to $16^n$ tends to
$1/(6h)$ by the same filter. Halving gives at least $1/(12h)$
in the positive tail. Adding to $(1-1/h)/12$ gives $1/12$
as required.
\end{proof}

If $\mathcal D=h\mathbb Z$ for $h\ge1$, the same filter
even gives a limit. If $u$ is the number of residue classes
in $\mathcal L$ modulo $h$, the first indicator counts $h-1$
missing classes and the second counts $h-u$. Each class in the
two-sided sum contributes $1/(6h)$ in the limit, and each
missing set is stable under sign reversal. Hence
\[
             \lim_{n\to\infty}16^{-n}d_n
                         =(2h-1-u)/(12h).
\]
This gap concerns cycle classes over the normalized field.
It does not force the smaller alternative without an upper
bound on the actual cokernels.

There is another way to use the subgroup condition. On six
times $j$ distinct degree-one positions one can test the
all-equal line by applying the projections $Q_{1i}$ for
$2\le i\le 6j$ and pairing the resulting tensor with itself
by $P^{\otimes 6j}$. By Lemma~\ref{binary31} a nonzero value
in $k_0$ on an algebraic tensor puts $j$ in $\mathcal D$.
Thus successful tests for any finite list of positive indices
of greatest common divisor one imply \textup{(P2)}. The
algebraic tensors at the different indices may be unrelated.

\subsection{An intersection test using products alone}

One can eliminate the auxiliary tensor $t$ and the functional
$\rho$ from the statement of the geometric problem. On the
cube let $I$ be the integral invariant lattice in codimension
six with its intersection pairing, and let $I_{\rm prod}$ be
the span of products of invariant classes of strictly positive
codimensions adding to six. All these products are algebraic
under \textup{(P1)}. The rank of a pairing modulo three means
the rank over $k_0$ of its reduction.

\begin{thm}[An intersection matrix of order ninety-five]\label{gram31}
The pairings on $I$ and $I_{\rm prod}$ have ranks $95$ and
$94$ modulo three. Fix any $94$ products $B_1,\ldots,B_{94}$
whose Gram matrix $G$ is nonsingular modulo three. Assume
\textup{(P1)}. Then \textup{(P2)} is equivalent to each of
the following conditions.
\begin{enumerate}
\item A six-dimensional cycle with integral coefficients has
self-intersection prime to three and is orthogonal modulo
three to every product in $I_{\rm prod}$.
\item There is a reduced irreducible six-dimensional subvariety
$Z\subset A_K^3$ for which, writing $b_i=\deg(Z\cdot B_i)$,
\[
             \deg(Z^2)- b^{\rm tr}G^{-1}b\ne0\pmod3.
\]
\end{enumerate}
The second expression is the ratio of the enlarged Gram
determinant to $\det G$. The subtraction is necessary to
remove the contribution already supplied by products.
\end{thm}

\begin{proof}
Cubic transfers pair to multiples of three with every
invariant by the projection formula. On the relative category
Poincar\'e duality identifies each multidegree with the dual
of the complementary one. The radical on invariant spaces
therefore consists exactly of the negligible maps from
$\mathbf1$. For a word of positive length $b$ the rank
contributed by a multidegree is $m_b$ by Lemma~\ref{binary31}.
In the six multidegrees of length zero, the permutations
of $(0,6,6)$ and $(2,2,8)$, the word reduces to
$U^{\otimes2}\simeq_r\mathbf1$, of rank one. The full count
is
\[
\begin{array}{c|rrrr}
 b &0&2&4&6\\ \hline
 \text{number of multidegrees}&6&42&12&1\\
 \text{rank per multidegree}&1&1&3&11 .
\end{array}
\]
For example the first row is obtained by taking the
coefficient of $x^{12}$ in
$(1+x^2+x^6+x^8+y(x+x^3+x^5+x^7)+y^2x^4)^3$
and reading the powers of $y$. This gives total rank $95$.

By Theorem~\ref{p2allgen30} the only possible loss for products
is at $(4,4,4)$, where decoding gives the pair matchings.
Their image in $B_6$ consists of the ten balanced lines.
The remaining line has all signs equal. We verify that it
is orthogonal to the ten for the actual intersection form.
Transport the perfect pairing on $\bigwedge^4E$ along $F$
in Lemma~\ref{p2store29}. Relative to $P^{\otimes2}$ this
pairing differs by an invertible relative endomorphism of
$E^{\otimes2}$. Such an endomorphism preserves the summand
$Q$ and acts on it by a nonzero scalar modulo negligible
maps, by Theorem~\ref{fusion28four}. On the all-equal line
each of the three disjoint $Q$'s acts as the identity.
Thus the tensor product of the three changes multiplies
this line by a unit on $B_6$. The assertion follows from
orthogonality in Lemma~\ref{binary31}. The product pairing
has rank $94$. Selecting a basis from the spanning products
after passing to the nondegenerate quotient gives the
required $B_i$.

Modulo the radical of $I/3I$, the orthogonal complement of
the products is consequently a single nondegenerate line.
The functional $\rho$ vanishes on that radical by its trace
definition on $M_6$. It kills products and is nonzero on
$I$ by Theorem~\ref{p2defect29} and Lemma~\ref{p2store29}.
It detects exactly the projection to this line. Subtracting
$\sum_i (G^{-1}b)_i B_i$ from $Z$ modulo three realizes
this projection. Its square is the displayed expression,
also obtained by eliminating the last column and row of
the enlarged matrix. A nonzero projection has nonzero
square on a nondegenerate line. By Theorem~\ref{p2cube29}
a reduced irreducible witness exists exactly under
\textup{(P2)}. The corrected cycle can be taken with
integral coefficients by lifting the finitely many cycle
coefficients modulo three to integers. Conversely any
orthogonal cycle of unit square has nonzero projection,
which proves both equivalences.
\end{proof}

The test needs no representatives of conjectural classes for
its first $94$ rows. Producing the last row by an actual
subvariety remains the geometric problem.

\section{Which integral Hodge classes reach the two residues?}
\label{hodgeimage32}

The specialization test at the end of Section~\ref{p2all30}
excluded products. A sum of products can become divisible by three
as a cohomology class without being visibly divisible in the product
algebra. We now allow the full saturated Hodge lattice. We first
test six ordered positions, where no surface is needed, and then
return to the middle degree of the cube.

\subsection{A test on six tensor positions}

Let $B$ be a complex abelian fourfold with an automorphism
inducing $s$ on $H^1$ of order nine and of lattice type $E$
at three. Identify its $3$-adic Betti lattice with $E$.
A Hodge tensor in six positions means an element of the rational
type-$(3,3)$ subspace of $H^1(B,\Q)^{\otimes6}$, or its scalar
extension to $\Q_3$. In particular we extend the rational Hodge
\emph{subspace} before intersecting with the integral lattice.
Use $\Gamma=\langle s\rangle$, and write $\mathcal H_6(B)$
for this intersection with $(E^{\otimes6})^\Gamma$.
It is the scalar extension of the integral invariant Hodge
lattice to $\mathbb Z_3$. Indeed it is a kernel on a finite
free lattice, obtained by mapping to the rational quotient
by the Hodge subspace and adjoining the operator $s-1$.
Tensoring that kernel with $\mathbb Z_3$ preserves exactness
by flatness, and $\mathbb Q\otimes_{\mathbb Z}\mathbb Z_3
=\mathbb Q_3$. Recall the quotient $\mathcal M$
by cubic transfers and its matching space $\mathcal B$ from
Section~\ref{scalar29}.

\begin{thm}[The integral image on six positions]\label{sixh32}
The image of $\mathcal H_6(B)$ in $\mathcal M$ is precisely
$\mathcal B$. Its dimension is $20$, leaving both dimensions
of $\mathcal M/\mathcal B$ outside the image. This also holds
for the sum of the images as the complex structure and the
equivariant identification with $E$ vary.
\end{thm}

\begin{proof}
The eigenvalues of $s$ are the eight nontrivial ninth roots,
each once. Each opposite pair of eigenlines has complementary
Hodge types. An invariant pair tensor uses only opposite pairs,
so all matchings belong to the stated image. For the other
inclusion we give the weight reduction and a finite integral
calculation. We include the elimination procedure since reduction
of an arbitrary rational spanning set can give a smaller image.

\paragraph{The possible words.}
Fix a primitive ninth root $\xi$. Use the four pairs of exponents
$\pm h_i$ with $h=(1,4,7,6)$. For a word of length six let
$r_i$ count the occurrences of $h_i$ minus those of $-h_i$.
Let $\nu_i=1$ if the line for $h_i$ has type $(1,0)$, and
$\nu_i=-1$ otherwise. The Galois weight test for CM types
goes back to Pohlmann \cite{Pohl32}. Here it follows
directly. Each eigenline is defined over $\Q(\xi)$ and is of
a single Hodge type because $s$ preserves the Hodge decomposition.
A word occurring in a rational Hodge tensor must satisfy
$\sum_i\nu_i r_i=0$ together with all its Galois conjugates.
Conversely the span of the words satisfying these tests is Galois
stable and descends to a rational subspace of the required type.
For invariance under $s$ we additionally require
$\sum_i h_i r_i=0\bmod 9$.

Multiplication of exponents by four cycles the first three
pairs, preserving their signs, and fixes the last pair.
Together with negation this gives the full Galois action.
If the first three $\nu_i$ are not all equal, subtracting the
three cyclic equations gives $r_1=r_2=r_3$. Then $r_4=\pm r_1$.
In the negative case invariance forces $3\mid r_1$ and the
length bound $4|r_1|\le6$ forces $r_1=0$. Thus the
negative case gives a subspace of the first row below. It is
enough to prove vanishing for that larger row. The positive
case gives exactly the first row. If the signs agree on the first
three positions we obtain the other two rows. In each row impose
the congruence for invariance as well. Write $D_0$ for the
group of order sixteen generated by interchanging the members
of each of three successive pairs of positions and by
exchanging the first two pairs.
\[
\begin{array}{c|l|r|r}
\text{family}&\text{weight condition}&\text{words}&
                   \text{orbits under }D_0\\\hline
0 & r_1=r_2=r_3=r_4&8000&616\\
+ & r_1+r_2+r_3+r_4=0&10640&910\\
- & r_1+r_2+r_3-r_4=0&10640&910
\end{array}
\]
These are ordinary tensor
permutations. The counts result by running through the $8^6$
words, sorting each pair and then sorting the first two pairs.
By Theorem~\ref{p2defect29} the action on $\mathcal M/\mathcal B$
is trivial. Averaging a tensor over $D_0$ therefore preserves
its image in this quotient. The denominator sixteen is a unit. In particular, if $W$
is any of the rational word spaces in the table over $\mathbb Q_3$
and $L=E^{\otimes6}$, the averaged integral lattice equals
$W^{D_0}\cap L$. Averaging takes $W\cap L$ into this intersection
and fixes every element of the intersection. It is therefore
enough to saturate inside the lattice of orbit sums.

\paragraph{Two rows detecting the quotient.}
Use the ordered basis $e_0,\ldots,e_7$ of $E$ in the five-lattice
presentation, with the last two basis vectors $u,su$.
We give the choices of the pair and triple tensors for the
finite calculation. Take saturated invariant bases in tensor
degrees two and three as in \path{calculos/primitives29.py}.
Denote their reductions modulo three by
$c_0,\ldots,c_7$ and $v_0,\ldots,v_{55}$. Use
$C_P=c_7+c_7^{\rm tr}$, $P=C_P^{-1}$ in matrix coordinates,
and $t=v_{55}$. These choices lift integrally by the same
formulas on the invariant columns, inverting the symmetric
matrix over $\Z_3$. The squared norm of $t$ is $2\bmod3$. To see that this
choice also gives the required split inclusion, let $i_t$ be
the unique map $E\to E^{\otimes2}$ with
$t=(i_t\otimes1)C_P$, obtained by contracting the third slot
with $P$. Denote the adjoint for $P$ and $P^{\otimes2}$
by a star. The trace of $i_t^*i_t$ is the squared norm of $t$.
The local endomorphism ring of $E$ in
Theorem~\ref{aux28:universal} has trace modulo three equal
to eight times the residue. Thus $i_t^*i_t$ is a unit, and
$(i_t^*i_t)^{-1}i_t^*$ is an integral equivariant retraction.

Here is the calculation of the two tests in these coordinates.
Let $d=P^{\otimes3}t$ denote the lowered triple, viewed as a
functional. The first row is $\delta$ computed with these
choices. For the second let $\lambda$ be extraction of coordinate
$(0,7)$ on $E^{\otimes2}$ modulo three. Define a functional $m$
on triples by
\[
 m(e_i\otimes e_j\otimes e_k)
     =\sum_{a,b,c}\lambda(e_i\otimes e_a)t_{abc}P_{jb}P_{kc}.
\]
Use the row $\eta=m\otimes d+d\otimes m$. To check that it
descends, take the fixed columns of $(s^3)^{\otimes2}$,
saturate them at three and apply
$1+s^{\otimes2}+(s^2)^{\otimes2}$. Their $(0,7)$ entries
are zero modulo three. Thus $\lambda$ kills relative transfers
of pairs. The operations producing the pair before applying
$\lambda$ are equivariant, so $\eta$ kills transfers as well.

For clarity, the fixed columns in these tests are obtained by
applying left-to-right elimination to the images of the ordered
coordinate vectors under the indicated matrix minus the identity,
keeping track of the same operations on the vectors. Clear
denominators in every relation obtained. Reduce each relation
against earlier pivots modulo three and divide it by three
whenever all entries are divisible, repeating until it has a
new pivot. Each reduction uses the first available unit coordinate
in the sparse column order of \path{calculos/glued27.py}. The
resulting independent reductions give a saturated basis. The
following checks with these choices also specify how to verify
the two rows independently of any choice of basis for the
Hodge subspace.
\[
\begin{array}{c|rr}
 &\delta&\eta\\\hline
 \text{all }15\cdot8^3\text{ labelled matchings}&0&0\\
 t\otimes t&2&0\\
 ((c_6P\otimes1\otimes1)t)\otimes t& *&2
\end{array}
\]
The first line uses the fifteen partitions into pairs with one
of the eight columns $c_i$ at each edge. The last line needs
only the second entry. These contractions, including the
transfer check on $\lambda$, are performed in
\path{calculos/h_tate32.py}. Since the quotient has dimension
two, vanishing of both rows suffices.

\paragraph{Generating the integral lattice.}
Set
\[
 b_j=\sum_{a=0}^8 \xi^{-ja}s^a u,\qquad
                  j\in\{1,-1,4,-4,7,-7,6,-6\}.
\]
These vectors span the respective eigenlines. Indeed
$(s^2+s+1)u=(s-1)e_0$ and the orbit of $u$ spans $E$ over
$\Q_3$, by the presentation of $E$ and invertibility of $s-1$
over $\Q_3$. For each word $w$ allowed by the row being tested
write $b_w$ for the corresponding simple tensor. Use one sorted
word per Galois orbit of sorted words, of orbit size $l$. Take
the integral columns
\[
 \frac{1}{3}\operatorname{Tr}_{\Q(\xi)/\Q}
      \left(\xi^f\sum_{\pi\in D_0}\pi b_w\right),
 \qquad
 f\in
 \begin{cases}
 \{0,3\}&l=2,\\
 \{0,\ldots,l-1\}&l=1,3,6 .
 \end{cases}
\]
Integrality follows because the trace of $\xi^a$ divided by
three is $2,-1,0$ according as $9\mid a$, $3\mid a$ but
$9\nmid a$, or $3\nmid a$. The displayed generators belong
to the required space. For an elementary bound on intermediate
integers, all coordinates of $s^a u$ for $0\le a<9$ have
absolute value at most two by the presentation. The sum of
absolute coefficients in any coordinate polynomial before
taking the trace is therefore at most $16\cdot18^6$. The trace
rule multiplies this bound by at most two. Their number equals its dimension, and
the elimination below also verifies independence. More
precisely, the eigentensors indexed by words are a basis after
adjoining $\xi$, since the single-position matrix is invertible.
The orbit sums of allowed words therefore form a basis of
the $D_0$-fixed subspace after that extension. Averaging commutes
with extension of scalars, so the dimension before extension
is the orbit count in the table. Each Galois orbit of length
$l$ supplies exactly $l$ of the displayed trace vectors. The
full pivot count below suffices without any assumption on a
normal integral basis in the ramified field. Coordinates
are entries at sorted basis words. Each pair has $36$ possibilities,
so the total number is $\binom{37}2\cdot36=23\,976$. To evaluate
a row on these coordinates, sum its coefficients over each
orbit of distinct basis words. Equivalently sum over the
sixteen permutations and divide by the stabilizer order.

\paragraph{Saturation and result.}
Arrange the generators as rows and work modulo $3^{18}$.
At each stage retain previously chosen pivots. Among the
remaining rows choose one with a unit entry, normalize it at
that entry, and eliminate this coordinate from all other
remaining rows. Repeat until no unit entry remains. Divide
the remaining rows by three and start the next stage. The
cumulative pivot counts at stages zero through nine are
\[
\begin{array}{c|rrrrrrrrrr|cc}
 &0&1&2&3&4&5&6&7&8&9&
  \delta\ne0&\eta\ne0\\\hline
0&0&0&5&37&160&371&542&608&612&616&0&0\\
+&0&0&5&34&145&388&689&886&906&910&0&0\\
-&0&0&5&34&145&388&689&886&906&910&0&0
\end{array}
\]
The final two columns count the resulting pivot rows with a
nonzero evaluation. For an exact implementation, multiply
polynomials cyclically modulo $X^9-1$ before applying the trace
rule. During elimination a division at stage $k$ leaves at
least $17-k$ accurate ternary digits. One may fill unknown
higher digits arbitrarily since future operations only use
units as divisors until the next simultaneous division.
For the finite-precision induction, two lifts congruent modulo
$3^m$ have the same reduction at any pivot when $m>0$.
Inverting a unit preserves the congruence, as does subtracting
a multiple of one row from another. On a nonpivot row divisible
by three the two quotients agree modulo $3^{m-1}$. Starting
with eighteen digits and dividing no more than nine times
therefore determines every displayed reduction.
The pivot coordinates of the reduced rows form a triangular
matrix with diagonal one. All rows lift to integral elements of
the given rational space, since the exact row operations and
the divisions by three can be performed in $\Z_3$. Independence
modulo three and the full dimension show that they span the
intersection with the ambient lattice. Explicitly, the
unit minor makes projection onto the pivot coordinates an
isomorphism on the span of the lifted rows over $\mathbb Z_3$.
For any integral vector in their rational span its coefficients
are therefore integral, by inversion of that minor. This proves vanishing
on the saturation and proves the theorem.
\end{proof}

\subsection{The cube and transport from arbitrary powers}

The six-position calculation can be applied before looking
for algebraic cycles. The additional input needed to decode
degree four is a Hodge class with unit square. The surface
used earlier supplies that input for the complex model.

\begin{cor}[An obstruction to specialization]\label{fullh32}
Suppose $B$ as above admits an invariant integral Hodge class
$w$ in degree four with square prime to three. On the cube,
the image of the invariant integral Hodge lattice of degree
twelve under $D^{\otimes3}$ modulo transfers is precisely
$\mathcal B$. In particular its residue $\rho$ vanishes.
For the fourfold $J$ of Section~\ref{main28sec} every integral
Hodge class is invariant under the simultaneous order-nine
action. The same vanishing holds for classes transported from
any power of $J$ to its cube by integral equivariant linear
maps on first cohomology, using the induced pullbacks or
their Poincar\'e adjoints.
\end{cor}
\begin{proof}
Use the formula for $D$ in Lemma~\ref{p2store29} with this
$w$. Both $P$ and $C_P$ pair opposite exponents. Thus contraction
with them, and multiplication by $w$, preserve Hodge type up to
the indicated Tate degrees. More explicitly, $L$ carries types
$(a,b)$ to $(a+1,b+1)$ and $R_3$ reverses that shift. Consequently
$D^{\otimes3}$ takes the $(4,4,4)$ part of type $(6,6)$ to
type $(3,3)$ in the six positions. It annihilates the other
multidegrees. All operations are integral at three and preserve
the rational Hodge subspaces after extending scalars. The
relative inverse $F^{\otimes3}$ carries the matching tensors
back to Hodge classes. This uses the tensor identities in
Lemma~\ref{p2store29}, independent of the geometric realization
of the one-cycle in (P1). Indeed, the formula for $R_3L$
uses only the unit $\int_B w^2$. Thus $L$ splits off $E$,
and the decomposition of $\bigwedge^3 E$ in
Lemma~\ref{fusion28table} makes its complement induced.
The identities $FD=DF=1$ in the relative category follow
as in that lemma on the two-position maps. Here $F$ denotes the exterior multiplication map
of Lemma~\ref{p2store29}. We continue to denote normalized
Frobenius by $s$. Theorem~\ref{sixh32} proves the
image assertion.

For $J$ the equality $r_1=r_2=r_3=r_4$ holds in every degree
by the Hodge computation in \cite[\S5]{Alb30}. Hence the total
exponent is a multiple of $18$. The surface class supplies $w$.
An equivariant matrix on first cohomology has its entries
in $\Q_3[s]$ after inverting three, since $s$ has eight distinct
eigenvalues. Every entry therefore preserves the Hodge decomposition
in the sense of scalar extension. Exterior powers and adjoints
for the volume pairings preserve Hodge classes as well.
This proves the transport assertion. Changing the chosen
generator permutes the first three pairs cyclically or reverses
all signs, or does both, and preserves the same weight equations.

The finite-field definition of $\rho$ may use another
unit-square class $w'$ in its decoder $D'$. After transporting
the Hodge calculation, the change on a pair of positions
is $D'F$ by Lemma~\ref{p2store29}. This is an invertible
four-leg operation modulo transfers. It and its inverse
are linear combinations of matchings by
Theorem~\ref{fusion28four}. Composition with a matching
reconnects edges and evaluates closed loops, so both maps
preserve the matching space. Thus the vanishing is independent
of this choice.
\end{proof}

Thus even a solution of the integral Hodge problem for every
power of this complex model would leave the two six-position
residues inaccessible by this equivariant comparison. This is
a statement about the source of classes. It places no such
restriction on cycles obtained directly over the finite field
or by other comparison maps.

\subsection{Algebraicity of the transported classes through five copies}

At greater lengths the two layers of Section~\ref{propagate31}
separate the first obstruction from possible higher ones. An
absence statement at length six propagates in both layers.
This gives an application over the finite field without assuming
that the corresponding integral Hodge classes over $\C$ are
algebraic.

\begin{thm}[A range for the entire Hodge image]\label{rangeh32}
Identify the $3$-adic Betti lattice of $J$ with the normalized
lattice of $A_K$ equivariantly as in Corollary~\ref{fullh32}.
Assume \textup{(P1)}. Every transported integral Hodge class of
codimension $c$ on $J^n$ is algebraic over $K$ at three whenever
\[
                 \min(n,c,4n-c)\le5 .
\]
More generally it suffices that each multidegree $\mathbf d$
occurring in the class satisfy $b(\mathbf d)\le10$ in the notation
of Theorem~\ref{p2range29}. For any $B$ satisfying the hypotheses
of Corollary~\ref{fullh32} the same assertions hold for the
subgroup of integral Hodge classes fixed by the simultaneous action.
\end{thm}
\begin{proof}
Let $I_q$ denote the image in $M_q$ of the invariant integral
Hodge tensors on $B$ for any positive even $q$. For $J$
the exponent sum in Corollary~\ref{fullh32} makes the
invariance condition automatic. All the operations in the first paragraph
of the proof of Proposition~\ref{layers31} preserve the Hodge
subspaces with their respective twists. In fact $a$ is induced
by a polynomial in $s$ over $\Q_3$, and both $P$ and $C_P$
use opposite exponents. The projections are made from these
tensors and permutations. Hence the image of $I_q$ in $B_q$
and the intersection $I_q\cap N_q$ are sums of sign lines.
They contain all balanced lines, by matching tensors and the
operators $a_i$.

Neither layer contains a line of absolute imbalance one.
Indeed contraction of an opposite pair by $P$ has nonzero
image on the shortened line, by the pairing argument of
Proposition~\ref{layers31}. In the radical layer retain
one marked position outside each pair and use the intertwining
isomorphism $a_i$ of Lemma~\ref{binary31}. Repetition would
give a line with six equal signs at length six. But by
Theorem~\ref{sixh32} the space $I_6$ consists of matchings,
which supply exactly the ten balanced lines in each layer.
If $q\le10$, the only remaining possibility is zero imbalance.
The matching span realizes every balanced line in the two
layers and is contained in $I_q$. Equality follows by adding
the two layer dimensions.

Use now the decoding maps of Theorem~\ref{defect31} on each
multidegree. Use the given $w$ on the Hodge side and
its transport on the finite-field side. Its transported
class is algebraic by Theorems~\ref{glued27main}
and~\ref{finish28}. The maps in
degrees one through four preserve Hodge type up to twists by
the formulas of Corollary~\ref{fullh32}, and the complementary
degrees use the adjoint maps. The remaining cancellations of
the alternating pairs can be implemented by matching tensors.
Indeed the necessary four-leg maps modulo transfers are spanned
by matchings by Theorem~\ref{fusion28four}. Choose these linear
combinations as representatives in both directions, so the maps
also respect the Hodge subspaces. In length zero use directly
the unit or a divisor, as in Theorem~\ref{defect31}. Otherwise
the resulting Hodge tensor has length $q=b(\mathbf d)\le10$.
Its relative class is a sum of matchings, all algebraic over
$K$. Applying the inverse operations and adding the algebraic
transfers recovers the required class. Finally each degree
$d$ contributes at most $\min(2,d,8-d)$ to $b(\mathbf d)$.
Summing gives $b(\mathbf d)\le 2\min(n,c,4n-c)$ as claimed.
\end{proof}

This comparison concerns the image of the integral Hodge lattice.
The full target over the finite field can have additional
directions, already on the cube. The argument leaves open the
occurrence of absolute imbalance two in the Hodge image at
length twelve.

\section{Limitations and open problems}\label{s:open}
The conclusion in dimension at most four concerns the variety
itself. Corollary~\ref{p1input29} supplies \textup{(P1)} with
the stated literature inputs. Neither failure of norm generation
nor failure of generation by pair products implies a counterexample
to algebraicity. The coefficient prime is always invertible.

\paragraph{Question on the cube.}
For the normalized fourfold of type $E$, does a six-dimensional
integral subvariety $Z\subset A_K^3$ with $\rho(Z)\ne0$ exist?
Under \textup{(P1)} this is equivalent to \textup{(P2)}.
Which subgroup $\mathcal D$ and set $\mathcal L$ of
Proposition~\ref{layers31} occur? The growth alternative of
Corollary~\ref{gap31} leaves both possibilities open.

\paragraph{Question on transport.}
At length twelve can an integral invariant Hodge tensor have
an image with absolute imbalance two in either layer?
The obstruction in Theorem~\ref{sixh32} rules out imbalance
one but does not settle this question.

\paragraph{Question on higher orders.}
Are the test maps of Theorem~\ref{bridge27:main} surjective
in general? For split lattices of larger order, which of the
remaining mixed classes in Theorem~\ref{mix25:main} can be
realized over the specified field?

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
All bare file names below are relative to \path{calculos}. The CPU driver \path{check32.py} compares the device counts with an independent enumeration and reruns the three integral saturation tests.

The supplementary programs \path{calculos/extension26/mix26.py}, \path{calculos/glued27.py} and \path{calculos/trim27.py} use Python integer and rational arithmetic. The first checks the three weighted-surface arrays and four lattice models. The second gives all five lattice tables and the shear. The third computes the Jordan blocks for the independent degree-nine argument. Run them with assertions enabled. The additional check \path{calculos/through27.py} computes both transport ranks and the Pontryagin products. The archive contains the outputs.

For type $E$, \path{calculos/gpuinputs.py} computes the two coordinate maps, the Gram matrix and the distribution by counting lifts from the residual plane. With Windows CUDA 12.9, \path{calculos/pair_gpu27.py} enumerates $3^{16}=43\,046\,721$ ordered pairs of reductions in the eight-dimensional fixed lattice. It records their two squares, pairing and joint residual rank. The 81 counts agreed with the independent quotient count. This checks the pairing on the given lattice. It supplies no geometric representative.

The new computations use the same directory. The scripts
\path{surf28.py} and \path{geom28.py} check the Pfaffian,
cup rank, integral change of basis and the split cover.
The script \path{aux28cert.py} uses SymPy to check the
equations of the forty nodes and the Lefschetz trace.
The scripts \path{geom28twist.py} and \path{fusion28.py}
verify the three Gram ranks, the tensor decompositions
and the multiplication ranks. The program \path{exterior_gpu28.py}
on an NVIDIA RTX 3050 with Windows CUDA 12.9 counts all
$9^8$ coefficient vectors modulo nine by their square modulo
nine and projected Pfaffian modulo twenty-seven. Its 81
counts agree with the independent lifting calculation
\path{valuation28.py}. Exactly $28\,697\,814$ vectors have
unit square. These are residue classes of tensors. The
geometric proof uses no inference from their frequency.

The program \path{exact28.py} checks the signs and the
determinants of the cup blocks in \cite[Theorem A]{Alb30}
and all $384$ ordered bases of totally isotropic planes
for the dot product on $\mathbb F_3^4$.
As an independent check of Proposition~\ref{aux28:forty},
\path{nodes_gpu28.py} scans the $24\,221\,380$ points of
the smooth quadric over $\mathbb F_{17^2}$ in disjoint
projective charts and tests the full Jacobian.
All forty singular points agree individually with the
identifiers computed from the factored equations by
\path{nodes_cpu28.py}. This finite check is supplementary
to the proof by elimination.
Run \path{calculos/comprobar28.py} to replay the exact checks
and compare the saved device output.

For Theorem~\ref{p2defect29}, \path{primitives29.py} forms
saturated bases of the pair and triple lattices. It takes $C_P$
to be the sum of the last pair and its transpose and $t$ the
last triple. The norm $2$ modulo three makes the associated
inclusion split, since its adjoint composite on $E$ has trace
equal to the norm, hence is a unit. The program compares the
trace difference on all $15\cdot8^3$ labelled matchings and
on $t\otimes t$ with the device sums from
\path{primitive_gpu29.py}. The latter evaluates the functional
coordinate by coordinate over all $8^6$ tuples. The computations
test the formula independently of the dimension proof.
For the permutation assertion, \path{orbit_gpu30.py} evaluates
the functional on the ordinary permutations of $t\otimes t$.
The $720$ batches of $8^6$ integer entries on an NVIDIA RTX 3050
all give residue two. The check in \path{orbit_cpu30.py} rebuilds
the tensors from the lattice and recovers the same sum
$145123092$ and weighted sum $52314894492$. This checks a
cohomological witness only.
The supplementary test \path{auditoria_p2_30.py} checks the
four-slot transfer ranks, the nine exterior shuffle factors
and the dimensions of the functions of minors for $3\le n\le6$.

The independent count in \path{calculos/defect_p231.py}
enumerates sign representatives up to length sixteen, counts
the multidegrees entering the two intersection ranks in
Theorem~\ref{gram31} and compares the coefficient formulas of
Theorem~\ref{defect31} through twelve copies. It checks the
combinatorial counts, leaving the algebraic image undetermined.

For the balanced signs following Lemma~\ref{binary31},
\path{calculos/balanced_gpu31.py} enumerates the unoriented
balanced words compatible with each perfect matching, fixing
the first bit to zero. On the RTX 3050 with NVRTC 12.9 it
generated $8\,997\,300$ nonzero incidence entries at lengths
$6,8,10,12,14$. The recursive CPU enumeration in
\path{calculos/balanced_cpu31.py} reproduces the five digests
in \path{calculos/balanced_gpu31.json}. Elimination over
$\mathbb F_3$ gives incidence ranks $10,35,126,462,1716$.
This separate binary calculation checks the combinatorial model.
Neither the trace decomposition nor the occurrence of a cycle
is inferred from this computation.

For Section~\ref{hodgeimage32}, \path{calculos/weights_gpu32.py}
enumerates all $2^{24}$ subsets of the three copies of the
eight eigenlines. In total degree twelve the ambient, invariant
and Hodge dimensions for $J^3$ are $2\,704\,156$, $300\,478$
and $79\,712$. In multidegree $(4,4,4)$ the corresponding
dimensions are $343\,000$, $38\,110$ and $8\,792$.
The independent Laurent polynomial computation in
\path{calculos/weights_cpu32.py} checks all $729$ multidegrees
and the counts $8000$ and $616$ in the tensor test against
\path{calculos/weights_gpu32.json}. These rational dimensions
alone do not determine the integral image.

Run \path{calculos/h_tate32.py} with Python, NumPy, SymPy and
a C++17 compiler on Linux for the three saturation calculations.
It imports the pair and triple data from
\path{calculos/primitives29.py}, forms the orbit columns and
the two testing rows and compiles \path{calculos/sat_tate32.cpp}
in a temporary directory. In this routine the product of two
residues modulo $3^{18}$ plus one residue fits in an unsigned
64-bit integer. The assertions check the pivot minors modulo
three. The counts are recorded in \path{calculos/h_tate32.log}.

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}